\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\usepackage{booktabs}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{theoremA}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\eps}{\varepsilon}
\newcommand{\Hoo}{\mathrm{H}}
\newcommand{\Li}{\operatorname{Li}}

\title{Hooley's twisted cancellation below level $4/15$ does not force primes}
\author{Wren Aquila}
\date{21 November 2026}

\begin{document}
\begin{abstract}
We work in Ford and Maynard's framework for sieve problems with Type I and Type II information. To Type I information at level $1/2$ and
Type II information for factors up to $x^\nu$, we add Hooley's condition: the parity bias of the sequence in arithmetic progressions is
small on average over moduli up to $x^\alpha$. We construct prime-free sequences that satisfy all three for every Type II range
$\nu < 1/30$ and every twisted level $\alpha < 4/15$, and strictly below each of four further corners $(\eta, \alpha')$ of a staircase in
the $(\nu, \alpha)$-plane, from $(1/11, 1/10)$ to $(1/20, 1/5)$, that is, for every $\nu < \eta$ and every $\alpha < \alpha'$. The
constructions add to Ford and Maynard's continuum model one function of the total size of the small prime factors for each number of them;
these functions solve the twisted conditions exactly. Each case rests on a computer-assisted certificate in exact or directed-rounding
integer arithmetic. Independent audits read the certificates' code for every case except $(1/11, 1/10)$ and $(1/14, 1/8)$, whose
certificates had an independent review of their formulas and inputs but not of their code. The cases $(1/11, 1/10)$, $(1/14, 1/8)$ and
$(1/30, 4/15)$ each rest on a single implementation. Conversely, the term $d = 1$ of Hooley's condition, global parity balance, already forces a positive proportion of primes
once $\nu \ge 0.116$. For $\alpha > 1/3$ we exhibit twisted rows that the added functions cannot enter, and we conjecture, on floating-point
evidence, that constructions of exactly this form cannot pass $\alpha = 1/3$ (Conjecture~\ref{conj:wall}). We also record what the
constructions imply for sieve approaches to Goldbach's problem.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Type I, Type II and parity}
Let $(a_n)$ be a nonnegative sequence supported on $(x/2, x]$, compared with a sequence $(b_n)$ whose prime sum is understood. A
sieve method bounds $\sum_p a_p$ in terms of $\sum_p b_p$, using only how well $w = a - b$ is distributed: in arithmetic progressions
(Type I information) and against bilinear forms (Type II information). Ford and Maynard \cite{FM} recently set this up as a general
framework. Type I information (I) holds up to level $x^\gamma$, and Type II information (II) holds for one factor in
$((x/2)^\theta, x^{\theta + \nu}]$. They define the best constants $C^-(\gamma, \theta, \nu) \le C^+(\gamma, \theta, \nu)$ with
$(C^- + o(1)) \sum_p b_p \le \sum_p a_p \le (C^+ + o(1)) \sum_p b_p$ \cite[Definition~4.8]{FM}; \S\ref{sec:setting} recalls the
definitions.

Type II information is indispensable. With $\nu = 0$, Selberg's sequence $a_n = 1 + \lambda(n)$, with $b_n = 1$ and $\lambda$ the
Liouville function, satisfies (I) for every $\gamma < 1$ and has no primes \cite{Selberg}, \cite[\S1]{FM}. This is the parity
phenomenon. Ford and Maynard show that a small Type II range does not suffice either: for every $\gamma < 1$ there is $\nu_0(\gamma) > 0$
such that $C^-(\gamma, \theta, \nu) = 0$ for $\nu \le \nu_0(\gamma)$, which they describe as ``the first examples (at least with
$\gamma \geqslant 1/2$ and $\nu > 0$)'' of prime-free sequences with nontrivial Type I and Type II information
\cite[Theorem~2.1 and \S2.1]{FM}. In the classical case $\gamma = 1/2$, $\theta = 0$, Ford and Maynard state that primes are forced at
$\nu = 0.16623$ and for every $\nu \ge 1/5$, and show $C^-(1/2, 0, 0.1616) = 0$ \cite[Theorems~2.2 and 2.7, the proofs
of 2.7(b), (c), and the case $\nu \ge 1 - \gamma$ of \S10.1]{FM} (for $\nu \ge 1/3$ see also \S\ref{ssec:large-nu}). Ford has since reported a prime-free example at $\nu = 0.163$ \cite[p.~2728]{Ford25}.

\subsection{Hooley's condition}
Selberg's example is extremely biased in its parity: $\sum_n \mu(n) a_n$ is of the order of $x$. Under the density, growth and squarefree-support hypotheses of their
Theorem~1, Friedlander and Iwaniec combine Type~I information at a level $x^{2/3} < D < x$ with their M\"obius bilinear condition to
obtain the prime-sum formula with relative error $O(\log\delta/\log\Delta)$. It is an asymptotic when their bilinear-range parameters
satisfy $\log\delta = o(\log\Delta)$ \cite[Theorem~1]{FI98}. Ford asked whether, for each Type I level $\vartheta < 1$, there are sequences with
Type I information at level $\vartheta$ and no global parity bias, $\sum_{n \le x} \mu(n) a_n \ll_B x(\log x)^{-B}$, for which Bombieri's
asymptotic formulas $\sum_{n \le x} a_n \Lambda_k(n) \sim k x (\log x)^{k-1}$, with $\Lambda_k = \mu \ast \log^k$, fail. He constructed
such sequences for which they fail for every $k \ge 2$ and hold for $k = 1$, the case of primes \cite[p.~1665 and Theorem~2]{Ford05}. He
called it an interesting problem to replace global parity balance by a stronger condition, but one weaker than Friedlander and Iwaniec's,
and as one possibility recorded Hooley's suggestion ``that the parity bias in arithmetic progressions is small on average'', in the form
\[
\sum_{d \le x^\alpha} \Bigl| \sum_{\substack{n \le x\\ d \mid n}} \mu(n) a_n \Bigr| \ll_B \frac{x}{(\log x)^B}
\]
\cite[p.~1665]{Ford05}. We write $(\Hoo_\alpha)$ for this condition, imposed on $w = a - b$ over $(x/2, x]$, and
$C^-(\gamma, \theta, \nu \mid \Hoo_\alpha)$ for Ford and Maynard's constant over the sequences that also satisfy it
(\S\ref{sec:setting}). The term $d = 1$ alone is the global parity condition $(\mathrm{Par})$, a dyadic form of Ford's condition.
Ford's question involves no Type II information; this paper studies what $(\mathrm{Par})$ and $(\Hoo_\alpha)$ do when Type II
information is added. Ford and Maynard also ask for ``a theory which can incorporate such additional arithmetic information'' (their
examples are trilinear estimates, density assumptions and estimates for special coefficients), and add that they ``have not attempted
such a generalization'' \cite[\S4.6]{FM}.

Twisted information of related kinds is known to break the parity barrier. For Goldbach's problem, Huang and Li
fix $A > 0$ and $0 < \theta < 1$, and assume the Elliott--Halberstam conjecture for the primes at level $N^\theta(\log N)^{2A+8}$ together
with its variant twisted by the Möbius function at level $N^{1-\theta}$: for every $B > 0$,
\[
\sum_{q \le N^{1-\theta}}\, \max_{y < N}\, \max_{(a, q) = 1} \biggl| \sum_{\substack{n \le y\\ n \equiv a \bmod q}} \Lambda(n)\mu(N - n)
- \frac{1}{\varphi(q)} \sum_{n \le y} \Lambda(n)\mu(N - n) \biggr| \ll_B \frac{N}{(\log N)^B}.
\]
Under these hypotheses $\sum_{n < N} \Lambda(n)\Lambda(N - n) \ge \mathfrak S(N)(1 - \mathcal A(N))N + O(N(\log N)^{-A})$ for every even
$N$, where $\mathfrak S(N)$ is the singular series and $\mathcal A(N) = \prod_{p \nmid N,\, p > 2}\bigl(1 - \frac{1}{p(p-1)}\bigr)$
\cite[Theorem~1]{HL}. They deduce Goldbach's conjecture for all large even $N$ from the same hypotheses with the first at level
$N^\theta(\log N)^{12+\epsilon}$, and, since the Bombieri--Vinogradov theorem supplies that hypothesis for every $\theta < 1/2$, from the
twisted hypothesis at some level above $1/2$ alone \cite[Corollary~1]{HL}. Moya \cite{Moya} reports that the divisor switch in
\cite[(18)]{HL} drops a moving endpoint, $n < N - \alpha k$ with $\alpha$ their divisor cut-off, and states that the conclusion holds under
the original hypotheses with the endpoint restored; this is one reason the interval maximum matters. For a fixed nonzero even integer $h$, Murty and
Vatwani assume $EH_\Lambda(x^\theta(\log x)^C)$ and $EH_{\mu_h}(x^{1-\theta})$ for a fixed $\theta < 1$ and a sufficiently large fixed $C$,
where the second hypothesis is their centred progression estimate for $\Lambda(n)\mu(n + h)$. They prove
$\sum_{n \le x} \Lambda(n)\Lambda(n + h) \ge (1 - o(1))\mathfrak S(h)(1 - \mathcal A(h))x$, with
$\mathcal A(h) = \prod_{p \nmid h,\ p > 2}(1 - 1/(p(p-1)))$ \cite[Theorem~1.1]{MV}; only positive arguments of the arithmetic functions are
included. These hypotheses concern particular sequences. They subtract the full initial-interval sum divided by $\varphi(q)$ and take
maxima over reduced residue classes and initial intervals. They are not the condition $(\Hoo_\alpha)$ for a general sequence. For general sequences, Iwaniec's sieve for primes
and Friedlander and Iwaniec's inequality combine Type I information at level $x^{1-\delta}$ with a bilinear form in which the Möbius
function weights a factor in $(x^\delta, x^{2\delta}]$ \cite[\S6, Proposition, p.~296]{Iw06}, \cite[Proposition~6.1]{FI22} (a variant
of \cite[Theorem~18.5]{FIOpera}); Vatwani treats twin primes under an Elliott--Halberstam-type conjecture for the primes $p$ with
$p + 2$ squarefree, at every level below $1$, together with a Chowla--Elliott-type bound
$\sum_{d < x^\theta} |\sum_{p \le x,\ d \mid p + 2} \mu(p + 2)| \ll x(\log x)^{-2}$ for every $\theta < 1/2$, which has the shape of
$(\Hoo_\theta)$ for that particular sequence \cite[Chapter~7]{Vatwani}. Whether $(\Hoo_\alpha)$ at a level $\alpha > 1/2$ forces primes for
general sequences in Ford and Maynard's framework is not addressed in this paper beyond Theorem~\ref{thm:B}, by which, with
$\gamma = 1/2$ and $\theta = 0$, the term $d = 1$ of $(\Hoo_\alpha)$ alone already forces primes once $\nu \ge 0.116$. In the plane of the Type II range $\nu$ and the twisted
level $\alpha$, with Type I information at level $1/2$, Ford and Maynard state results that force primes at every $\alpha$ for $\nu = 0.16623$
and for every $\nu \ge 1/5$ \cite[Theorems~2.2 and 2.7(a), the proof of 2.7(b), and the case $\nu \ge 1 - \gamma$ of \S10.1]{FM} (for $\nu \ge 1/3$ see also \S\ref{ssec:large-nu}). This paper asks how far into the rest of this plane prime-free sequences reach.

\subsection{Results}
Our first theorem gives prime-free sequences with Type I information at level $1/2$, a positive Type II range, and Hooley's condition at
every twisted level below $4/15$.

\begin{theoremA}[The ladder]\label{thm:A}
Let $(\eta, \alpha')$ be one of
\[
(1/11,\ 1/10), \quad (1/14,\ 1/8), \quad (1/18,\ 1/6), \quad (1/20,\ 1/5), \quad (1/30,\ 4/15).
\]
Fix $0 < \nu < \eta$ and $0 \le \alpha < \alpha'$. There is a uniformly bounded family of sequences $a_n = a^{(x)}_n \ge 0$ supported on
$(x/2, x]$ with the following property. For every $B > 0$ and every sufficiently large $x$, the sequence $w_n = a_n - 1$ satisfies (I)
with $\gamma = 1/2$, (II) with $\theta = 0$ on $1 < \ell \le x^\nu$, and $(\Hoo_\alpha)$. Moreover, $a_p = 0$ for every prime
$p \in (x/2, x]$. In particular, $C^-(1/2, 0, \nu \mid \Hoo_\alpha) = 0$.
\end{theoremA}

The five cases are the corners of a staircase in the $(\nu, \alpha)$-plane. In our constructions a larger twisted level came at the cost
of a shorter Type II range; we do not know whether this trade-off is forced. The case $(1/30, 1/4)$, contained in $(1/30, 4/15)$, is
proved on the way; it is the input of one of the Goldbach consequences in \S\ref{sec:goldbach}. The simplest construction,
$(\eta, \alpha') = (1/11, 1/11)$, is implied by the case $(1/11, 1/10)$ and is described in Remark~\ref{rem:base} for illustration.

Our second theorem says that the term $d = 1$ alone, global parity balance, already forces primes once $\nu \ge 0.116$. Without it, Ford and
Maynard's examples give $C^-(1/2, 0, \nu) = 0$ for every $\nu \le 0.1616$ \cite[Theorem~2.7(c)]{FM}: their
construction at $\nu = 0.16169$ satisfies (I) and (II) there, hence at every smaller $\nu$, where the Type~II range only shrinks,
and its $b_n = 1$ and bounded $a_n$ give the remaining conditions \cite[Theorem~6.3(b) and Lemma~4.6]{FM}. So on $[0.116, 0.1616]$
the parity condition changes the answer.

\begin{theoremA}[Parity forces primes from $\nu = 0.116$]\label{thm:B}
\begin{enumerate}
\item[(a)] For $0.116 \le \nu < 1/3$,
\[
C^-(1/2, 0, \nu \mid \mathrm{Par}) \;\ge\; 1 - 2I_4(\nu) - 4I_5(\nu) - \tfrac{20}{3} I_6(\nu) - \tfrac{25}{3} I_7(\nu) - \tfrac{35}{3} I_8(\nu) \;>\; 0,
\]
where $I_k(\nu) = \frac{1}{k!}\int \frac{dx_1 \cdots dx_{k-1}}{x_1 \cdots x_k}$ over $x_i \in (\nu, 1 - \nu)$ with
$x_1 + \dots + x_k = 1$, and $I_k = 0$ if $k\nu \ge 1$; in particular $I_8 = 0$ for $\nu \ge 1/8$. The bound is at least $0.0350$
throughout the range, at least $0.2892$ for $\nu \ge 1/8$, at least $0.6198$ for
$\nu \ge 1/7$, and at least $0.7072$ for $\nu \ge 3/20$.
\item[(b)] For $1/4<\nu<1/3$, (w), (I), (II) and $(\mathrm{Par})$ give $\sum_{x/2<p\le x}(a_p-b_p)\ll_Ax(\log x)^{-A}$ once $B$ is
large enough in terms of $A$, $\varpi$ and $\nu$; in particular $C^-(1/2,0,\nu\mid\mathrm{Par})=1$.
\end{enumerate}
Moreover, $C^-(1/2, 0, \nu \mid \Hoo_\alpha) > 0$ for every $0 \le \alpha < 1$ and every $0.116 \le \nu \le 1$: for $\nu < 1/3$ this
follows from (a), since the term $d = 1$ of $(\Hoo_\alpha)$ is $(\mathrm{Par})$; for $1/3 \le \nu \le 1$, (w), (I) and (II) with
$\gamma = 1/2$ and $\theta = 0$ already give $\sum_{x/2<p\le x}(a_p-b_p)\ll_A x(\log x)^{-A}$ once $B$ is large enough
(\S\ref{ssec:large-nu}; for $1/3 \le \nu \le 1/2$ Ford and Maynard state this asymptotic in \cite[Theorem~2.2(a)]{FM}), so that
$C^-(1/2, 0, \nu) \ge 1$ by (b.1), and hence $C^-(1/2, 0, \nu \mid \Hoo_\alpha) \ge 1$ (\S\ref{sec:setting}).
\end{theoremA}

So the region where twisted information at Type I level $1/2$ might force primes lies, as far as we know, between the staircase of
Theorem~\ref{thm:A} and the line $\nu = 0.116$. Neither theorem says anything about it. The line $\nu = 0.116$ is where the computation reported here
stops; at $\nu = 0.116$ the right-hand side of Theorem~\ref{thm:B}(a) is still at least $0.0350$. In floating point,
that right-hand side changes sign between $\nu = 0.114$ and $0.115$.

The proofs of Theorem~\ref{thm:B}(a) and~(b) use Ford and Maynard's arithmetic estimate \cite[(7.15)]{FM}, which we prove in full for $\gamma \ge 1/2$
(Lemma~\ref{lem:arith715}), with corrections to its printed proof, one of them at repeated prime factors: their identification of the
ordinary-divisor weight with a vector convolution \cite[Lemma~7.18(a)]{FM} can fail at non-squarefree $n$, and we keep the two
weights apart (\S\ref{sec:converse}). The final assertion of Theorem~\ref{thm:B} for $\nu \ge 1/3$ does not use \cite[(7.15)]{FM};
\S\ref{ssec:large-nu} proves it directly.

\subsection{How the results are established}
Every case of Theorem~\ref{thm:A} rests on a computer-assisted certificate: a rigorous enclosure, in exact integer or directed-rounding
arithmetic, showing that an explicit finite-dimensional function satisfies strict inequalities with a positive margin
(\S\ref{sec:certificates}). For $(1/18, 1/6)$ and $(1/20, 1/5)$, independent audits read the code bodies and reran the computations in
full at reduced resolution; the second-order runs of these two cases were also rerun at their own resolution, where they pass, and the
separate $(1/20, 1/5)$ implementation was replayed by an audit only at $M = 36{,}000$, where it does not pass. For $(1/30, 1/4)$ the audit read the
code bodies and reran the computation in full at $M = 1920$, where the margin is negative: the rerun checks the code path and that its
enclosures contain those of the stored $M = 7680$ output, not the certified margin; the run of record was not rerun
(\S\ref{ssec:audits}). For $(1/30, 4/15)$ the audits read the code bodies and reran parts of the computation: the forcing chain, the parity solve,
$f(1)$, the free bound and the adaptively refined extended class at $M = 960$, and the diagonals and the parity data at the full resolution
$M = 23{,}040$. No audit reran the full computation at any resolution, and none recomputed the extended class that binds its margin
(\S\ref{sec:certificates}). For $(1/11, 1/10)$ and $(1/14, 1/8)$ the certificates' code was not audited: an independent review checked
their formulas, inputs, signs, normalisations and selected parts of the exact arithmetic against the text, and recomputed in exact
arithmetic the least-margin cell of $(1/11, 1/10)$, using that certificate's enclosures of $h$ and $f(1)$. Neither certificate was rerun.
The cases differ in how many independent certificates exist.
\begin{itemize}
\item $(1/18, 1/6)$ and $(1/20, 1/5)$: certificates from two separate implementations each, in the sense of \S\ref{ssec:status}.
  For $(1/18, 1/6)$ these are its first-order exact-integer certificate and the separate implementation's; its third certificate is a run
  of the second-order engine, which was developed from the first-order code and is not counted as separate.
\item $(1/14, 1/8)$ and $(1/11, 1/10)$: one exact-integer certificate each. A second computation, in floating point with outward rounding,
  agrees, but its error control rests on an a~priori round-off bound for library FFT convolutions, which we do not count as rigorous.
\item $(1/30, 4/15)$, and the contained case $(1/30, 1/4)$: one implementation each, with independent audits of its code
  (\S\ref{ssec:audits} states what they checked). No second certificate exists. For $(1/30, 1/4)$ a second, independent first-order
  certificate was implemented; measured at small resolution on its own code, it was projected to need $M$ of 4 to 13 million for a positive
  margin, and the full run was not attempted. On that projection a second first-order certificate is out of reach at affordable cost.
  A separately written higher-order implementation is the natural route to a second certificate; none exists. For $(1/30, 4/15)$ no
  second certificate was attempted.
\end{itemize}
The numerical bounds of Theorem~\ref{thm:B} rest on exact-integer certificates computed by a separately written program during the
audit of that theorem and, below $\nu = 1/8$, by a copy of that program that adds the term in $I_8$ to the bound and leaves its
enclosure arithmetic unchanged; the copy was run after the audit, and with that term set to zero it reproduces the audit's stored exact
outputs at $\nu = 3/20$, $1/7$ and $1/8$ byte for byte. At $\nu = 0.116$ a second, separately written program, which applies the same cell-convolution scheme in exact integer
arithmetic on a mesh of step $1/1{,}024{,}000$, gives a lower bound of at least $0.0354$; it was also written and run after the
original audit, which covered neither new program. No exact computation of the bounds at $\nu = 3/20$, $1/7$ and $1/8$ by a second,
separately written program is reported here. These three programs and their outputs are in the supplement's
\texttt{thmB/} directory.

\subsection{Method}
The sequences are Ford and Maynard's: $a_n = 1 + F(v(n))$ on squarefree $\eta$-rough $n$, where $v(n)$ is the vector of
$\log p/\log n$ over the prime factors $p$ of $n$, and $F$ is a function on such vectors that satisfies their fragmentation relation (6.3),
so that (I) at level $1/2$ holds automatically \cite[\S6]{FM}. Type II information on $1 < \ell \le x^\nu$ is automatic for $\nu < \eta$:
such an $\ell$ has a prime factor at most $x^\nu$, which is less than $(x/2)^\eta$ for large $x$, so $\ell$ divides no element of the
support of the perturbation $a_n - 1$, whose prime factors are all at least $n^\eta > (x/2)^\eta$. Ford and Maynard's examples for their
Theorem~2.1 are built from their modified Liouville functions, products over the components of a one-variable function
\cite[\S\S9.1--9.2]{FM}. The main term is $(-1)^k$ on vectors whose $k$ components all lie below $1 - \gamma$; a correction term also
depends on the sizes of the components. These examples are built for Type~I and Type~II information and have no reason to satisfy
twisted conditions. We add, for each number $j$ of ``small'' components (those in $[\eta, \alpha']$), a function $h_j$ of their
total size. The twisted rows at moduli $p_1 \cdots p_t$ are then linear in $h_t$ with a nonvanishing diagonal coefficient, so they can be
solved exactly, top-down in $t$ (\S\ref{sec:construction}). A linear program chooses the remaining constants, and a rigorous enclosure
certifies, with a margin, the inequalities that make $a_n \ge 0$ once $f$ is normalised so that $a_p = 0$. Ford and Maynard's construction
procedure (the proof of \cite[Theorem~6.3]{FM}), with their mask, which makes the function vanish on every vector with a subsum near
$1/2$ or just above $\nu$ (the vector $E = (1/2, 1/2)$, where the certificate asserts no bound, among them), followed by a re-solve of
the forced functions and a normalisation, then turns the continuum function into sequences with $a_p = 0$ exactly (\S\ref{sec:lift}).

\subsection{Limits}
The construction meets an obstruction past $1/3$. For $\alpha > 1/3$, some twisted rows involve moduli that no vector of the support can
complete with rough components alone, and we prove that the forced functions $h_j$ do not enter these rows (Lemma~\ref{rem:dead}).
Floating-point experiments (for the profile $w_k = 1$ at $\eta = 1/36$, on a grid of step $1/72$) suggest that the method cannot pass $1/3$, but that part is a conjecture about this family of constructions
(Conjecture~\ref{conj:wall}), not a statement about Hooley's condition: on three of the four grids we could compute, a discretised version of the problem with fully free data, capped at $4$ times the
baseline and with Type~I information that includes moduli of size exactly $x^{1/2}$, does get past $1/3$ (with exact certificates on
two of them). How close to $1/3$ the family can get is not known: the certified cases reach $4/15$, and in
floating point, on one grid, the family's values just past $1/3$ stay far above $-1$ for every box and bin choice we tried, while
for $\eta \le 1/36$ richer data that also see the largest small component come within $0.05$ of $-1$ at the least level computed at
or past $1/3$ on each grid (below it on two of the four grids under both boundary conventions tested, with the other two
unresolved under the tested conventions and boxes), from which we draw no conclusion.

\subsection{Consequences for Goldbach}
The constructions reflect to Goldbach's problem (\S\ref{sec:goldbach}). For each case of Table~\ref{tab:goldbach} and every large even
$N$ there is a nonnegative sequence on $[1, N)$ that vanishes on every prime $m \ge N/(\log N)^C$, and that agrees with a presieved local
model of $\Lambda(N - m)$ in five respects: Type~I sums at the Bombieri--Vinogradov level, small-factor Type~II sums (exactly), Hooley's
twisted condition at level $\alpha$, parity sums over every interval, and roughness comparisons up to $(N/(2(\log N)^C))^\eta$. So these inputs do not by themselves force a Goldbach-scale
count, even with Hooley's condition granted up to any fixed level $\alpha < 4/15$ (with Type~II below $N^{1/30}$). The Type~II identity,
the twisted condition and the parity sums at the precision $N(\log N)^{-A}$ are properties of the reflected sequence. In the
arbitrary-coefficient form the reflection uses, the true sequence fails the first, as it fails the exact roughness identity, and it is
not known to have the other two. For it, even
$\sum_{p < N} \mu(N - p) = o(\pi(N))$ has been obtained only recently and conditionally \cite{Guo}, building on L\"u, Wang and Wu's work
on $\sum_{p \le x} \mu(p + 2)$ \cite{LWW}. \S\ref{sec:goldbach} says what the audits of the reflection checked, and
each case carries the certification status of its construction (\S\ref{ssec:status}).

\subsection{Prior work and credit}
The continuum model, of vectors of prime factors and Type I-compatible functions \cite[Definitions~5.1 and~6.2]{FM}, the
fragmentation relation \cite[(6.3), Theorem~6.4]{FM}, the mask and the construction theorem \cite[Theorem~6.3 and its proof in
\S6.2]{FM} are Ford and Maynard's. Ford's constructions for Bombieri's asymptotic sieve \cite{Bombieri76} rest on a related observation: his perturbations
$a_n - 1$ are supported on integers whose prime factors lie in windows near $x^{i/M}$, and moduli outside these windows see only the
baseline \cite[(3.2) and p.~1669; p.~1673]{Ford05}.
Ford remarks that the sequences constructed for his Theorem~1 satisfy Hooley's condition for every fixed $0 \le \alpha < 1-\vartheta$,
where $\vartheta$ (his $\nu$) is the Type~I level \cite[pp.~1663, 1665--1666]{Ford05}. This does not hold as printed, and we do not use it:
for those sequences, $\bigl|\sum_{n\le x}\mu(n)a_n\bigr| \gg x/\log x$ for arbitrarily large $x$, so the $d=1$ term already violates
the condition \cite[p.~1667; (3.9)--(3.10), pp.~1671--1672; p.~1673]{Ford05}; Ford notes at his (1.5) that these sequences ``all exhibit a `global parity bias'\,'' \cite[p.~1665]{Ford05}.
The lower bound in Theorem~\ref{thm:B}(a)
follows the proof of Ford and Maynard's sieve bound \cite[Theorem~7.3]{FM}, with one additional parity term and a separate sign
condition at non-squarefree integers. We are not aware of an earlier prime-free construction satisfying the twisted condition,
including its $d = 1$ term.

\subsection{Organisation}
\S\ref{sec:setting} sets up the framework and the continuum model. \S\ref{sec:construction} gives the construction and
\S\ref{sec:lift} the passage to sequences. \S\ref{sec:certificates} describes the certificates and their audits, and
\S\ref{sec:rungs} the individual cases. \S\ref{sec:converse} proves Theorem~\ref{thm:B}. \S\ref{sec:limits} discusses the obstruction
past $1/3$ and Conjecture~\ref{conj:wall}, and \S\ref{sec:goldbach} the consequences for Goldbach. \S\ref{sec:computations} and the
supplement describe how to reproduce the computations.

\section{Setting}\label{sec:setting}

\subsection{Type I, Type II and Hooley's condition}
We follow Ford and Maynard \cite{FM}. Let $(a_n)$ and $(b_n)$ be real sequences supported on $(x/2, x]$, with $a_n \ge 0$, and put
$w_n = a_n - b_n$. For parameters $0 < \gamma < 1$, $0 \le \theta < 1/2$ and $0 < \nu \le 1 - \theta$, a constant $\varpi > 1$ and a large
constant $B$, the hypotheses are:
\begin{itemize}
\item[(I)] (Type I range $[0, 1 - \gamma]$) $\displaystyle\sum_{m \le x^\gamma} \tau^B(m) \max_{I} \Bigl|\sum_{\substack{x/2 < mn \le x\\ n \in I}} w_{mn}\Bigr| \le \frac{x}{\log^B x}$, the maximum over intervals $I$;
\item[(II)] (Type II range $[\theta, \theta + \nu]$) $\displaystyle\Bigl|\sum_{\substack{(x/2)^\theta < \ell \le x^{\theta+\nu}\\ x/2 < \ell n \le x}} \xi_\ell \kappa_n w_{\ell n}\Bigr| \le \frac{x}{\log^B x}$ for all $|\xi_\ell| \le \tau^B(\ell)$, $|\kappa_n| \le \tau^B(n)$;
\item[(w)] (Ford and Maynard's mild growth condition \cite[\S2]{FM}) $\displaystyle\sum_n |w_n|\tau(n) \le x(\log x)^{\varpi}$ and $w_n \ge -x^{\nu/10}$ for $x/2 < n \le x$.
\end{itemize}
FM also require $b_n \ge 0$ and two conditions on the comparison sequence: a lower
bound $\sum_p b_p \ge x/(\log x)^{\varpi}$, their (b.1), and a prime number theorem for products of primes weighted by $b_n$, their (b.2)
\cite[\S4.2]{FM}. For given $\varpi > 1$ and $B$, the pairs $((a_n), (b_n))$ with all these properties form their class $\Psi$
\cite[Definition~4.7]{FM}. $C^-(\gamma, \theta, \nu)$ is the supremum of the constants $C$ such that for every $\varpi > 1$ there is $B$
with $\sum_p a_p \ge C \sum_p b_p$ for every pair in $\Psi$ and every sufficiently large $x$, and $C^+(\gamma, \theta, \nu)$ is defined
symmetrically \cite[Definition~4.8]{FM}.

For $0 \le \alpha < 1$ we add \emph{Hooley's condition at level $\alpha$}. Hooley suggested postulating ``that the parity bias in
arithmetic progressions is small on average'', and Ford records it in the form
$\sum_{d\le x^\alpha} |\sum_{n\le x,\, d\mid n} \mu(n)a_n| \ll_B x(\log x)^{-B}$ \cite[p.~1665]{Ford05}. Since FM's comparison sequence $b_n$
is general, we impose the condition on $w = a - b$:
\[
(\Hoo_\alpha)\qquad \sum_{d \le x^\alpha} \Bigl| \sum_{\substack{x/2 < n \le x\\ d \mid n}} \mu(n)\, w_n \Bigr| \le \frac{x}{\log^B x}.
\]
The term $d = 1$ is the global parity condition
\[
(\mathrm{Par})\qquad \Bigl|\sum_{x/2 < n \le x} \mu(n)\, w_n\Bigr| \le \frac{x}{\log^B x},
\]
so $(\Hoo_0)$ is $(\mathrm{Par})$. We write $C^\pm(\gamma, \theta, \nu \mid \Hoo_\alpha)$ for the constants of \cite[Definitions~4.7 and~4.8]{FM}
with $(\Hoo_\alpha)$ adjoined to (I) and (II), with FM's order of quantifiers ($B$ large, then $x$ large). Adjoining a condition can only
shrink the class of sequences, so $C^-(\gamma, \theta, \nu \mid \Hoo_\alpha) \ge C^-(\gamma, \theta, \nu \mid \mathrm{Par}) \ge C^-(\gamma, \theta, \nu)$ for every
$0 \le \alpha < 1$. All our results have $\gamma=1/2$ and $\theta=0$. Our prime-free constructions use $b_n=1$ on $(x/2,x]$: we give a
family $a_n=a_n^{(x)}\ge0$, bounded uniformly in $x$ and independent of $B$, that for every $B>0$ and every sufficiently large $x$
satisfies (I), (II) on $1<\ell\le x^\nu$, and $(\Hoo_\alpha)$, with $a_p=0$ at every prime in $(x/2,x]$. Condition (w) holds
automatically for these bounded families, and (b.1) and (b.2) hold for $b_n=1$ by \cite[Lemma~4.6]{FM}, with $q=1$, $y=x/2$. Thus
$C^-(1/2,0,\nu\mid\Hoo_\alpha)=0$ for the parameters of these constructions. Theorem~\ref{thm:B} instead applies to general comparison
sequences satisfying (b.1) and (b.2), and for $\nu < 1/3$ uses a sieve argument with an additional parity term.

With $b_n = 1$, Hooley's form for $a_n$ and $(\Hoo_\alpha)$ for $w_n$ are equivalent for every fixed $\alpha < 1$, because the baseline
sums are small. Write $n = dm$. The inner sum for $b$ is $\mu(d)$ times a difference of two sums
$\sum_{m \le y,\,(m,d)=1}\mu(m) = \sum_{k \le y,\ k \mid d^\infty} M(y/k)$, with $M$ Mertens' function and $y = x/d$, $x/(2d)$. Split at
$k = \sqrt y$; use $|M(y)| \ll y\,e^{-c\sqrt{\log y}}$ below the split and Rankin's trick above it. The total over $d \le x^\alpha$ is
$\ll x \log x \log\log x\; e^{-c\sqrt{\log x}} + x^{3/4 + \alpha/4 + o(1)}$.

\subsection{The continuum model}
Let $0 < \eta < 1/2$. A squarefree integer $n$ is \emph{$\eta$-rough} if every prime factor of $n$ is at least $n^\eta$. For a modulus
$d \le x^\alpha$ we use the scale $x$ instead: $d$ is $\eta$-rough if every prime factor of $d$ is at least $(x/2)^\eta$. Such an $n$ with prime
factors $p_1 < \dots < p_k$ has the \emph{vector} $v(n) = (\log p_1/\log n, \dots, \log p_k/\log n)$, which lies on
\[
\Delta_k(\eta) = \{u \in \mathbb R^k : \eta \le u_1 \le \dots \le u_k,\ u_1 + \dots + u_k = 1\}.
\]
A \emph{continuum function} is a family $f = (f_k)_{k \ge 1}$ of bounded functions on these simplices; we write $f(u)$ for the value at a
vector $u$ of any length, and $f(1)$ for its value at the vector $(1)$ of a prime. The perturbations we construct have the form
$w_n = F(v(n))$ on $\eta$-rough squarefree $n$, and $w_n = 0$ otherwise (\S\ref{sec:lift}).

FM translate Type I information at level $\gamma$ into integral relations, their (6.2), and show that these are equivalent to a
\emph{fragmentation relation}, their (6.3) \cite[Theorem~6.4]{FM}: the values of $f$ on \emph{free} vectors, those with every component in
$[\eta, 1 - \gamma)$, may be prescribed arbitrarily, and (6.3) then determines $f$ on every other vector. We always take $\gamma = 1/2$. A
vector that is not free has exactly one component $\ge 1/2$, except the vector $E = (1/2, 1/2)$, which has two. For a vector $(a, \beta)$ with
one large component $a \ge 1/2$, (6.3) expresses $f(a, \beta)$ through the free values on all fragmentations of $a$ into components below
$1/2$, weighted by FM's truncated Linnik kernel $L_{1/2}$:
\[
f(\beta, a) = a \sum_{k \ge 2} \int_{\substack{u_1 < \dots < u_k,\ u_1 \ge \eta\\ u_1 + \dots + u_k = a}} L_{1/2}(u)\, f(\beta, u)\,
\frac{du}{u_1 \cdots u_k},
\]
with FM's projection measure. In the twisted functionals below, the factor $a$ cancels the weight $1/a$ of the large component, so the
kernels of Appendix~\ref{app:kernels} carry no factor $a$; values at vectors with a large component do. We use the following closed form
of $L_{1/2}$.

\begin{lemma}[The truncated Linnik kernel]\label{lem:K}
Let $k \ge 1$, let $0 < u_i < 1/2$ for $1 \le i \le k$, let $a = u_1 + \dots + u_k \le 1$, and let $N_{1/2}(u)$ be the number of unordered
partitions of $\{1, \dots, k\}$ into two blocks each of $u$-sum $1/2$. Then
\[
L_{1/2}(u) = \mathbf 1_{k = 1} + (-1)^{k+1} \sum_{\substack{B \subseteq \{1, \dots, k\}\\ u_B \ge 1/2}} (-1)^{|B|} - \mathbf 1_{a = 1}\, N_{1/2}(u),
\qquad u_B := \sum_{i \in B} u_i .
\]
\end{lemma}

This is the case $c = 1/2$ of the generating-function identity (5.3) of \cite[\S5]{FM}: expand $\log V(z)$ with
$V(z) = \prod_i (1 + z_i) - \sum_{u_A \ge 1/2} z^A$ and compare the coefficients of $z_1 \cdots z_k$. We give the direct count.

\begin{proof}
An unordered partition into $r$ blocks has weight $(-1)^{r-1}(r-1)!$ in FM's (5.1), and the weights of all partitions sum to
$\mathbf 1_{k = 1}$. For a prescribed block $B$ with $u_B \ge 1/2$, summing over the partitions of its complement gives $(-1)^{k - |B|}$
(a partition containing $B$ with $r'$ further blocks has weight $(-1)^{r'} r'!$, and $\sum_{r'} (-1)^{r'} r'!\, S(n, r') = (-1)^n$ for
the Stirling numbers $S(n, r')$, since $\sum_r (-1)^r (e^z - 1)^r = e^{-z}$);
subtract these contributions. Two blocks of sum at least $1/2$ occur only when $a = 1$, where each has sum exactly $1/2$; inclusion and
exclusion adds back their weight $-1$ once for each unordered pair. Three such blocks are impossible.
\end{proof}

\subsection{The twisted functionals}
For a continuum function $F$ and a tuple $s = (s_1, \dots, s_t)$ with $t \ge 1$, $s_i \ge \eta$ and $|s| := s_1 + \dots + s_t < 1$, put
\begin{align*}
T_t(F)(s) &:= \sum_{k > t} (-1)^k \int_{\substack{z_{t+1} < \dots < z_k\\ z_{t+1} + \dots + z_k = 1 - |s|}} F(s, z)\,
\frac{dz}{z_{t+1} \cdots z_k},\\
T_0(F) &:= \sum_{k \ge 1} (-1)^k \int_{\substack{z_1 < \dots < z_k\\ z_1 + \dots + z_k = 1}} F(z)\, \frac{dz}{z_1 \cdots z_k},
\end{align*}
with FM's projection measure on the hyperplanes, and $F(s, z)$ the value at the vector with the components of $s$ and $z$. The term $k = 1$ of
$T_0$ is $-F(1)$. These are the continuum forms of the twisted sums in $(\Hoo_\alpha)$. For $d = p_1 \cdots p_t$ with every
$p_i \ge (x/2)^\eta$, put $\lambda_i = \log p_i/\log x$ and $\lambda = \lambda_1 + \dots + \lambda_t$. The main term of
$\sum_{d \mid n} \mu(n) w_n$ is then
\[
\int_{1 - \lambda + \log(1/2)/\log x}^{1 - \lambda} x^w\, q^{-1}\, T_t(F)\bigl(\lambda_1/q, \dots, \lambda_t/q\bigr)\, dw, \qquad q = \lambda + w
\]
(Lemma~\ref{lem:L3} below), and $T_0$ is the case $d = 1$. The \emph{untwisted} functionals are the same sums
without the sign $(-1)^k$. For every $F$ satisfying (6.2) at level $1/2$, the untwisted $T_0$ vanishes, and the untwisted
$T_t(F)(s)$ vanishes for $t\ge1$ and $|s|\le1/2$. This is the Type I condition, and the
certificates check it as a control, to the extent stated in \S\ref{sec:certificates}.

For $\eta$-rough moduli up to $x^\alpha$, the tuples that occur have $|s| = \lambda/q \le \alpha/(1 - \log 2/\log x)$, since
$q \ge 1 - \log 2/\log x$, and tuples with some $s_i < \eta$ contribute nothing. So it suffices that $T_0(F) = 0$ and $T_t(F)(s) = 0$ for
every $t \ge 1$ and every tuple with $s_i \ge \eta$ and $|s| \le \alpha''$, for some fixed $\alpha'' > \alpha$; the constructions of
\S\ref{sec:construction} give this with $\alpha'' = \alpha'$. A tuple of $t$ components $\ge \eta$ has $|s| \ge t\eta$, so only
$t \le \alpha''/\eta$ occurs.

\section{The construction}\label{sec:construction}

\subsection{Classes and free data}
Fix $0 < \eta < \alpha' < 1/2$. A component $u$ of a vector is \emph{small} if $\eta \le u \le \alpha'$, \emph{rough} if $\alpha' < u < 1/2$, and
\emph{large} if $u \ge 1/2$. Fix a partition of $(\alpha', 1/2)$ into finitely many intervals, the \emph{bins}. A free vector $u$ has a
\emph{class} $(j, k, b)$: $j$ small components, $k$ rough components, and $b$ the bin of its largest rough component ($b = 0$ if $k = 0$). Its
\emph{small total} is the sum $\tau$ of its small components. The free data have the form
\begin{equation}\label{eq:free}
f(u) = c[j, k, b] + \mathbf 1[1 \le j \le m^*,\ \tau \le \alpha']\; w_k\, h_j(\tau),
\end{equation}
with finitely many constants $c[j, k, b]$, a \emph{profile} of weights $w_k$, and one function $h_j$ on $[j\eta, \alpha']$ for each level
$1 \le j \le m^*$. The rungs use these profiles:
\begin{center}
\begin{tabular}{lll}
\toprule
rung & levels & profile \\
\midrule
P3 & $m^* = 1$ & $w_k = 1$ for every $k$ \\
P4 & $m^* = 2$ & $w_k = 1$ for every $k$ \\
P5 & $m^* = 3$ & $w_3 = 1$, $w_k = 0$ for $k \ne 3$ \\
P6, P7 & $m^* = 7$ & $w_2 = 1$, $w_3 = -1$, $w_k = 0$ otherwise \\
\bottomrule
\end{tabular}
\end{center}
The values on all other vectors are given by FM's extension (6.3). (For P4 the level-$2$ function is a function of the pair's total, as
written; the masked functions of \S\ref{sec:lift} depend on the pair itself.)

\subsection{The census}
An $\eta$-rough squarefree modulus $d \le x^\alpha$ with $\alpha < \alpha'$ is $1$ or a product of $t$ primes, each at least $(x/2)^\eta$.
Then $(x/2)^{t\eta} \le d \le x^\alpha$, so $t\eta \le \alpha/(1 - \log 2/\log x)$, which is less than $\alpha'$ for large $x$. We take
$m^* = \max\{j : j\eta < \alpha'\}$. Then a modulus with $m^* + 1$ or more prime factors has
$d \ge (x/2)^{(m^* + 1)\eta} \ge (x/2)^{\alpha'} > x^\alpha$ for large $x$, so only $t \le m^*$ occurs. When $(m^* + 1)\eta = \alpha'$ exactly
(P4: $3 \cdot \tfrac1{18} = \tfrac16$; P5: $4 \cdot \tfrac1{20} = \tfrac15$; P7: $8 \cdot \tfrac1{30} = \tfrac4{15}$), a function $h_{m^*+1}$ could live only at the single point
$\tau = \alpha'$, and we set it to zero: the \emph{null level}. The census then has no slack and uses $\alpha < \alpha'$ strictly.

\subsection{The rows and the forcing}
Unmasked, the free data \eqref{eq:free} see the small part of a vector only through $j$ and $\tau$. So the twisted functional at a tuple of
$j$ small components with total $\sigma$ depends only on $\sigma$, and it has the form
\begin{equation}\label{eq:row}
T_j(\sigma) = A_j(\sigma)\cdot c + B_j(\sigma)\, h_j(\sigma) + \sum_{i \ge 1,\ j + i \le m^*} C_{j,i}[h_{j+i}](\sigma), \qquad \sigma \in [j\eta, \alpha'],
\end{equation}
where $A_j(\sigma)\cdot c$ collects the constants, the \emph{diagonal} $B_j(\sigma)$ collects the completions of the tuple that add no small
component, weighted by $w_k$, and $C_{j,i}$ collects those that add exactly $i$ small components. No $h_J$ with $J < j$ enters, since the
row's vectors have at least $j$ small components. If $B_j$ does not vanish on $[j\eta, \alpha']$, then
\[
h_j := -\bigl(A_j \cdot c + \textstyle\sum_{i} C_{j,i}[h_{j+i}]\bigr)/B_j, \qquad j = m^*, m^* - 1, \dots, 1,
\]
defines the functions top-down and makes every row $T_j \equiv 0$ hold \emph{exactly}; each $h_j$ is linear in $c$. This is the
\emph{forcing}. What remains to choose are the finitely many constants. The kernels and the rows in full are in Appendix~\ref{app:kernels}.

For the profiles above the diagonal has a sign. For P5, $B_j$ uses only completions with exactly three rough parts, and the kernels of
Appendix~\ref{app:kernels} give $B_j(\sigma) = 2(-1)^{j+1}(R_1 * R_2\mathbf 1_{[1/2,1]})(1-\sigma)$, which is nonzero exactly when
$1-\sigma > 1/2 + \alpha'$, hence on all of $[j\eta,\alpha']$ when $\alpha' < 1/4$; at $\alpha' = 1/5$ its minimum is at $\sigma = \alpha'$
(value $0.8250801\ldots$), and the certificate's computation, as recorded by the audit's replay of it (\S\ref{sec:computations}), gives
$\min_j|B_j| \ge 0.825079$. For the weighted profile there is also a closed form.

\begin{lemma}[The weighted diagonal]\label{lem:Beff}
Let $\alpha' \ge 1/4$, and let $R_k = r^{*k}/k!$, where $r(u) = u^{-1}$ on $(\alpha', 1/2)$ and $r(u) = 0$ elsewhere. For the profile $w_2 = 1$, $w_3 = -1$,
\[
B_j(\sigma) = (-1)^j\bigl[2R_2(t) + 6R_3(t)\bigr], \qquad t = 1 - \sigma .
\]
In particular $(-1)^j B_j \ge 0$. If $\alpha' < 1/3$, then $B_j$ has the sign $(-1)^j$ and does not vanish on $[j\eta, \alpha']$; if
$\alpha' \ge 1/3$, then $B_j \equiv 0$ on the nonempty interval $[\max(j\eta, 1 - 2\alpha'), \alpha']$.
\end{lemma}

\begin{proof}
A completion of the tuple that adds no small component either is free, with $k$ rough parts, or has one large part that fragments into rough
parts. Rough parts exceed $\alpha' \ge 1/4$, so $R_2$ and $R_3$ vanish on $[0, 1/2)$, and $R_1\mathbf 1_{[1/2, \infty)} = 0$. Hence the
Lemma~\ref{lem:K} kernels of a large part fragmenting into $k_y$ rough parts are $\Lambda^0_2 = -R_2$ and $\Lambda^0_3 = 2R_3$.
With the row sign $(-1)^{\dim}$, the contributions are, for $k = 2$, $(-1)^j R_2 + (-1)^{1+j}\Lambda^0_2 = 2(-1)^j R_2$, and for $k = 3$,
$(-1)^{j+1}R_3 + (-1)^{1+j}\Lambda^0_3 + (-1)^{j}(R_1 * \Lambda^0_2) = (-1)^{j+1}(1 + 2 + 3)R_3$, using $R_1 * R_2 = 3R_3$. Weighting by
$w_2 = 1$ and $w_3 = -1$ gives the claim. Since $R_2(t) > 0$ for $t \in (2\alpha', 1)$, which contains
$1 - \sigma$ for every $\sigma \le \alpha'$ when $\alpha' < 1/3$, the diagonal then does not vanish. If $\alpha' \ge 1/3$, then
$R_3(t) = 0$ for $t < 1 \le 3\alpha'$, and $R_2(t) = 0$ for $t \le 2\alpha'$, that is, for $\sigma \ge 1 - 2\alpha'$; for
$\alpha' \ge 1/3$ these are the rows of Lemma~\ref{rem:dead}.
\end{proof}

\subsection{The parity solve and the target inequalities}
The row $T_0$ is linear in $c$, with the $h_j$ entering through $c$. Choose a direction $g$ supported on classes with $j = 0$ (no small
component). Then $A_j \cdot g = 0$ for every $j \ge 1$, since rows with a small prime meet only classes with $j \ge 1$, so moving along
$c + t g$ leaves every $h_j$ unchanged, and the solve $T_0(c + t g) = 0$ is affine in $t$. The directions used are listed in
Table~\ref{tab:rungs}: in the cases with $m^* \le 3$, $g$ is the unit vector of one class with no small and three rough components, and $g = e_{(0,3,2)} + e_{(0,3,3)}$ in the
two cases with the weighted profile.

With $c^* = c + t^* g$, the certificate (\S\ref{sec:certificates}) proves:
\begin{equation}\label{eq:target}
f(1) < 0 \qquad\text{and}\qquad f(u) \ge (1 - m)\, f(1)\ \text{ for every non-prime } \eta\text{-rough vector } u \ne E,
\end{equation}
for an explicit $m > 0$, including the vectors with one large component, whose values come from (6.3). In the two cases with $m^* = 1$
the certified statement is narrower: it covers every such vector with no subsum equal to $1/2$. No lower bound is asserted at $E$, nor in
those two cases on the other vectors with a subsum equal to $1/2$; the mask of \S\ref{sec:lift} makes the masked extension vanish
there; Theorem~\ref{thm:lift} uses \eqref{eq:target} only at vectors with no subsum equal to $1/2$.

\subsection{The constants}
The constants are found by a linear programme: minimise $\sum|c|$ subject to an upper bound on $f(1)$, to the positivity rows at grid points,
to $T_0 = 0$ and to box constraints, on an exact oracle at a moderate mesh. This is provenance only. The certificate takes the constants as
exact rationals, the binary64 values of the stored solution, and does not use the programme.

\section{From a certified continuum function to sequences}\label{sec:lift}

This section proves that the continuum statement of hypothesis (2) below, together with the non-vanishing of the diagonals and of $T_0(g)$, gives
the theorem. The argument is FM's construction procedure, the proof of \cite[Theorem~6.3]{FM}, with their mask, extended by a re-solve of the forced
functions after masking and by a reduction of the twisted sums to the rows of \S\ref{sec:construction}.

\begin{theorem}\label{thm:lift}
Let $0 < \eta < \alpha' < 1/3$ with $\eta \le 1/4$, let $m^* = \max\{j : j\eta < \alpha'\}$, and let free data of the form \eqref{eq:free} be given, with the $h_j$
forced as in \S\ref{sec:construction} and the constants $c^* = c + t^* g$ solving $T_0 = 0$. Suppose:
\begin{enumerate}
\item $|B_j(\sigma)| \ge \beta_0 > 0$ for $1 \le j \le m^*$ and $\sigma \in [j\eta, \alpha']$, and $|T_0(g)| \ge \tau_0 > 0$;
\item $f(1) < 0$, and for some $m > 0$ the inequality $f(u) \ge (1 - m) f(1)$ of \eqref{eq:target} holds at every non-prime $\eta$-rough vector $u$ with no subsum equal to $1/2$ (such $u$ differ from $E$); and $|f| \le C$ on all vectors.
\end{enumerate}
Then for every $0 < \nu < \eta$ and every $0 \le \alpha < \alpha'$ there are $\eps > 0$ and a bounded function $F_\eps$ on $\eta$-rough
vectors, both independent of $B$ and $x$, with $F_\eps(1) = -1$ and $F_\eps \ge -1$, such that the following holds. For $x \ge 2$ let
$a_n = a^{(x)}_n := 1 + F_\eps(v(n))$ for squarefree $n \in (x/2, x]$ whose prime factors are all at least $n^\eta$, $a_n := 1$ for the
other $n \in (x/2, x]$ and $a_n := 0$ for $n \notin (x/2, x]$, and let $b_n := \mathbf 1_{(x/2, x]}(n)$. Then
$0 \le a_n \le 1 + \sup|F_\eps|$ for every $x$, and $a_p = 0$ for every prime $p \in (x/2, x]$. For every $B > 0$ there is $x_0$, depending
on $B$ and on the data above, such that for every $x \ge x_0$ the sequence $w_n = a_n - b_n$ satisfies (I) at $\gamma = 1/2$, (II) on
$1 < \ell \le x^\nu$, (w) and $(\Hoo_\alpha)$. In particular $C^-(1/2, 0, \nu \mid \Hoo_\alpha) = 0$.
\end{theorem}

\subsection{Setup and the mask}
Fix $\alpha < \alpha'$ and $0 < \nu < \eta$. Fix $\eps > 0$ with $\nu + \eps < \eta$ and $\eps < 1/2 - \alpha'$, and so small that the
$O(\eps)$ bounds of Steps~1--3 give $|B_{j,\eps}| \ge \beta_0/2$ at every level, $|T_{0,\eps}(g)| \ge \tau_0/2$, $f_\eps(1) < 0$ and the
margin inequality of Step~3. These thresholds depend only on $\eta$, $\alpha'$, the free data, $g$, $C$, $\beta_0$, $\tau_0$, $m$ and
$f(1)$, not on $x$; $\eps$ is fixed before $x \to \infty$. Put $I_\eps = [\nu, \nu + \eps] \cup [1/2 - \eps, 1/2 + \eps]$ and
$\chi_\eps(u) = \mathbf 1[u$ has no subsum in $I_\eps]$. In Lemma~\ref{lem:L1} implied constants depend only on $\eta$ and $\sup|g_0|$
\cite[(6.6)]{FM}; in Steps~1--3 they depend on $\eta$, $\alpha'$, $C$, the free data ($c^*$, the weights $w_k$, the $h_j$), $g$,
$\beta_0$ and $\tau_0$, but not on $\eps$, $x$ or the tuple; in Step~4 and Lemma~\ref{lem:L3} they also depend on $\eps$, through the bound
and the Lipschitz data of $F_\eps$.

\begin{lemma}[Masking costs $O(\eps)$, uniformly]\label{lem:L1}
Let $g_0$ be bounded free data, piecewise Lipschitz on finitely many polytopes, let $g$ be its extension by (6.3), and let $g_\eps$ be the
extension of $g_0 \chi_\eps$. Then:
\begin{enumerate}
\item[(a)] $g_\eps$ satisfies (6.2), the continuum Type I relation at level $1/2$ \cite[Theorem~6.4]{FM};
\item[(b)] $g_\eps(u) = 0$ whenever $u$ has a subsum in $I_\eps$, and $|g(u) - g_\eps(u)| \ll \eps$ otherwise \cite[(6.6)]{FM};
\item[(c)] for every row functional $R$ (the functional $T_0$, and the twisted and untwisted functionals at every tuple $s$ of $t \le m^*$
small components with $|s| \le \alpha'$), $|R(g) - R(g_\eps)| \ll \eps$, uniformly in the tuple.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is \cite[Theorem~6.4]{FM}; (b) is \cite[(6.6)]{FM} and the remark preceding it in \cite[\S6.2]{FM}. For (c), each row is a finite sum over $\eta$-rough ordered completions $z$
of the tuple $s$ to total $1$, with uniformly bounded densities and total masses. The half $[\nu, \nu + \eps]$ of $I_\eps$ is vacuous, since
the subsums of an $\eta$-rough vector are $0$ or at least $\eta > \nu + \eps$. A subsum that contains no completion coordinate is at most
$|s| \le \alpha'$, and one that contains all of them is at least $1 - |s| \ge 1 - \alpha'$. Since $\alpha' < 1/2 - \eps$, neither meets
$[1/2 - \eps, 1/2 + \eps]$. Every other subsum contains some, but not all, completion
coordinates. Holding the other coordinates fixed, vary one included and one excluded completion coordinate with their sum fixed: the subsum
moves with slope $1$, so the set of such variations on which it lies in $I_\eps$ has length $O(\eps)$. Summing over the finitely many index
sets, the set $U_\eps$ of completions with a subsum in $I_\eps$ has measure $O(\eps)$, uniformly in the tuple. For completions with one
component, $U_\eps$ is empty; this includes the prime vector in $T_0$. On $U_\eps$ the masked extension vanishes and the unmasked one is
bounded, and off $U_\eps$ part (b) applies. This proves (c).
\end{proof}

\subsection{Step 1: the masked forced functions}
Unmasked, the rows see the small part only through $(j, \tau)$. The mask sees subsums such as $s_i + r$ separately, so the masked rows
depend on the tuple. FM allow free data that are bounded and Lipschitz on finitely many polytopes (Lemma~\ref{lem:L2}), so we let the forced
functions depend on the tuple:
\[
f_{0,\eps}(u) := c^*[j, k, b]\,\chi_\eps(u) + \mathbf 1\bigl[1 \le j \le m^*,\ s_1 + \dots + s_j \le \alpha'\bigr]\, w_k\, h_{j,\eps}(s_1, \dots, s_j)\,\chi_\eps(u),
\]
where $s_1, \dots, s_j$ are the small components of $u$. The masked coefficients are the actual tuple rows of the (6.3) extensions of the
masked basis data, with the mask kept inside every fragmentation integral. They are invariant under permutations of the tuple, so
$h_{j,\eps}$ is symmetric and the free data are well defined on multisets.

Solve for $j = m^*, m^* - 1, \dots, 1$ in turn. In the masked row $T_{j,\eps}(s_1, \dots, s_j)$, the function $h_{j,\eps}$ enters only through
free data whose small part is exactly the tuple, and whose rough part, counted after fully fragmenting any large component, has $k$ parts with
$w_k \ne 0$; its coefficient is the masked diagonal $B_{j,\eps}(s) := \sum_k w_k B^{(k)}_{j,\eps}(s)$, where $B^{(k)}_{j,\eps}(s)$ is the
contribution of the completions whose rough part has $k$ parts. The functions $h_{J,\eps}$ with $J > j$ enter through completions adding
exactly $J - j$ small components, with the total of all $J$ small components at most $\alpha'$ (as free components, inside the remaining
free part, or as fragments of the large part), and they are already defined. The functions with $J < j$ do not enter. A vector with $m^* + 1$ or
more small components carries no $h$. So
\[
T_{j,\eps} = A_{j,\eps}\cdot c^* + B_{j,\eps}\, h_{j,\eps} + W^{(j)}_\eps[h_{j+1,\eps}, \dots, h_{m^*,\eps}].
\]
By Lemma~\ref{lem:L1}(c) and induction on the solved levels, $|B_{j,\eps}(s) - B_j(|s|)| \ll \eps$, $|A_{j,\eps} - A_j| \ll \eps$ and
$|W^{(j)}_\eps[h_{j+1,\eps}, \dots, h_{m^*,\eps}](s) - W^{(j)}[h_{j+1}, \dots, h_{m^*}](|s|)| \ll \eps$, uniformly in the tuple. Since $|B_j| \ge \beta_0$, for small $\eps$
\[
h_{j,\eps} := -\bigl(A_{j,\eps}\cdot c^* + W^{(j)}_\eps\bigr)/B_{j,\eps}
\]
is well defined, $|h_{j,\eps}(s) - h_j(|s|)| \ll \eps$ uniformly, and $T_{j,\eps} \equiv 0$ at every $j$-tuple with total $\le \alpha'$. Because the masked data are
defined with the same weights $w_k$, each masked row has a single unknown, whose coefficient is a fixed combination of masked diagonals;
no consistency condition between the parts with different $k$ arises.

\subsection{Step 2: parity}
The direction $g$ has no small component, so $A_j \cdot g = 0$ for $j \ge 1$, masked or not, and moving along $c^* + t g$ leaves every
$T_{j,\eps}$ unchanged. Now $T_{0,\eps}(c^*) = O(\eps)$ and $T_{0,\eps}(g) = T_0(g) + O(\eps)$ with $|T_0(g)| \ge \tau_0$. So
$t_\eps := -T_{0,\eps}(c^*)/T_{0,\eps}(g) = O(\eps)$, and $c_\eps := c^* + t_\eps g$ gives $T_{0,\eps} = 0$ and $T_{j,\eps} \equiv 0$ for every
$1 \le j \le m^*$. Let $f_\eps$ be the resulting masked extension.

\subsection{Step 3: positivity and normalisation}
On vectors with a subsum in $I_\eps$ the masked extension is zero. This includes $E$, since every fragmentation of $E$ has a subsum equal
to $1/2$, and $E$ is the only vector with two components $\ge 1/2$. On every other vector, the boundedness of (6.3), Lemma~\ref{lem:L1}(b) and
the $O(\eps)$ bounds above give $f_\eps = f + O(\eps)$ uniformly. The prime vector $(1)$ is unmasked, so $f_\eps(1) = f(1) + O(\eps) < 0$, and
every unmasked non-prime vector has no subsum in $[1/2 - \eps, 1/2 + \eps]$, in particular none equal to $1/2$, so it differs from $E$ and has the margin of hypothesis (2). We may assume $m \le 1$, since
\eqref{eq:target} for $m$ implies it for every smaller $m > 0$. So for small $\eps$, $f_\eps(u) \ge (1 - m/2)f_\eps(1)$ on every non-prime
vector: on the unmasked ones by that margin, and on the masked ones because there $f_\eps = 0$ while $(1 - m/2)f_\eps(1) < 0$. Put $F_\eps := f_\eps/|f_\eps(1)|$. Then $F_\eps(1) = -1$,
$F_\eps \ge -1 + m/2$ on every other vector, $|F_\eps| \le C'$, $T_0(F_\eps) = 0$, and $T_t(F_\eps)(s) = 0$ at every tuple of $t \le m^*$ small
components with $|s| \le \alpha'$; and $F_\eps$ satisfies (6.2) by Lemma~\ref{lem:L1}(a), whose appeal to \cite[Theorem~6.4]{FM} uses
axiom (b) of \cite[Definition~6.2]{FM}, supplied by Lemma~\ref{lem:L2}.

\begin{lemma}[Regularity]\label{lem:L2}
$F_\eps$ is symmetric and satisfies FM's Definition~6.2(a, b): in each dimension it is a finite sum of functions supported and Lipschitz on
convex polytopes.
\end{lemma}

\begin{proof}
Dimensions are bounded by $1/\eta$. The class, bin and profile conditions (the number of rough parts, the bin of the largest one), the
ordering conditions, the mask and the partition inequalities defining $L_{1/2}$ are finitely many affine conditions. For each level in
turn, expand the finite fragmentation and Lemma~\ref{lem:K} subset sums that define $A_{j,\eps}$, $B_{j,\eps}$ and $W^{(j)}_\eps$, keeping
$\chi_\eps$. The domains are polytopes with fixed normals and affine dependence on the tuple, every coordinate that appears in a
denominator is at least $\eta$, and the integrals of bounded integrands over polytopes with fixed normals moving affinely with the tuple
are Lipschitz, with chambers created only by point evaluations and by the affine walls of the integrand. $B_{j,\eps}$ is bounded away from zero, so $h_{j,\eps}$ is piecewise Lipschitz;
refine the chambers before the next level. The extension (6.3) and the normalisation preserve this.
\end{proof}

\subsection{Step 4: the sequences}
Put $w_n := F_\eps(v(n))$ for squarefree $n \in (x/2, x]$ whose prime factors are all at least $n^\eta$ and $w_n := 0$ for the other
$n \in (x/2, x]$, and let $a_n := 1 + w_n \ge 0$ and $b_n := 1$ on $(x/2, x]$, with $a_n = b_n = 0$ elsewhere, as in
Theorem~\ref{thm:lift}. Then $a_p = 1 + F_\eps(1) = 0$ for every prime $p \in (x/2, x]$. (I) at $\gamma = 1/2$ follows from the argument for
\cite[(6.7)--(6.9)]{FM} in the proof of \cite[Theorem~6.3]{FM}, applied to the already masked $F_\eps$ (Lemma~\ref{lem:L2}); the strip
$[1/2 - \eps, 1/2 + \eps]$ supplies their case $m > x^{\gamma - \eps}$, and no second mask is applied. (II) on $1 < \ell \le x^\nu$
holds because every perturbation term vanishes: such an $\ell$ has a prime factor at most $x^\nu$, and $x^\nu < (x/2)^\eta$ for large
$x$, so $\ell$ divides no element of the support of $w$. (w) holds since $a_n$ is bounded uniformly in $x$.

For $(\Hoo_\alpha)$, which is imposed on $w = a - b$, we bound $\sum_{d \mid n} \mu(n) w_n$ for $d \le x^\alpha$ (by
\S\ref{sec:setting}, Hooley's form for $a_n$ then follows as well).
A non-squarefree $d$ contributes $0$. If $d$ has a prime factor below $(x/2)^\eta$, the sum is $0$. If $d$ has $m^* + 1$ or more prime factors
$\ge (x/2)^\eta$, then $d \ge (x/2)^{(m^*+1)\eta} > x^\alpha$ for large $x$, since $(m^* + 1)\eta \ge \alpha' > \alpha$. For $d = 1$, the proof of Lemma~\ref{lem:L3} with $t = 0$ ($\lambda = 0$, $q = w$ and
$\int_{1 - \log 2/\log x}^{1} x^w\,dw/w = \Li(x) - \Li(x/2)$) gives
$\sum \mu(n) w_n = (\Li(x) - \Li(x/2))\, T_0(F_\eps) + O(x e^{-(\log x)^{1/5}}) = O(x e^{-(\log x)^{1/5}})$. For $d = p_1 \cdots p_t$ with
$1 \le t \le m^*$, every $p_i \ge (x/2)^\eta$ and $d \le x^\alpha$, Lemma~\ref{lem:L3} gives $\ll (x/d)e^{-(\log x)^{1/5}}$. Summing,
\[
\sum_{d \le x^\alpha} \Bigl|\sum_{d \mid n} \mu(n) w_n\Bigr| \ll x e^{-(\log x)^{1/5}} \sum_{t=0}^{m^*} \Bigl(\sum_{p \le x} \frac1p\Bigr)^t
\ll x e^{-(\log x)^{1/5}} (\log\log x)^{m^*} \ll_B x (\log x)^{-B}.
\]

\begin{lemma}[Twisted sums at products of $t$ primes]\label{lem:L3}
Let $1 \le t \le m^*$. Uniformly over primes $p_1 < \dots < p_t$ with $p_1 \ge (x/2)^\eta$ and $d = p_1 \cdots p_t \le x^\alpha$,
\[
S^\mu_d := \sum_{\substack{x/2 < n \le x\\ d \mid n}} \mu(n) w_n \ll_\eps \frac{x}{d}\, e^{-(\log x)^{1/5}} .
\]
\end{lemma}

\begin{proof}
We have $S^\mu_d = \mu(d) \sum_r \mu(r) w_{dr} = (-1)^t \sum_r \mu(r) w_{dr}$, over squarefree $r$ coprime to $d$ with $x/(2d) < r \le x/d$.
This is FM's sum $S_m(c, d')$ of \cite[(6.8)]{FM} with their $m$ equal to our $d$, $\lambda_i = \log p_i/\log x$,
$\lambda = \sum \lambda_i \le \alpha < 1/2 - \eps$ and $(c, d') = (1/2, 1)$, except for the factor $(-1)^t\mu(r)$; FM's (6.8) holds for every $m \le x^{1/2 - \eps}$, whatever its number of prime
factors. FM's pieces fix $k = \omega(dr)$, the polytope piece of $F_\eps$ and the meshing; in each piece $\omega(r) = k - t$, so
$\mu(r) = (-1)^{k-t}$. FM's Lemma~5.11, applied to each piece (normalised by a constant $K_\eps \ge 1$ controlling the sup norm and the
Lipschitz constant, then multiplied back; its hypotheses hold, since $\eta \le 1/4$ and $d$ is squarefree with
$d \le x^\alpha < x^{1-\eta}$), gives
\[
S^\mu_d = \sum_{k \ge t + 1} (-1)^k\, \mathrm{main}_k + O_\eps\bigl((x/d)\, e^{-(\log x)^{1/5}}\bigr),
\]
where $\mathrm{main}_k$ is FM's untwisted main term in total dimension $k$ and the sign includes $\mu(d) = (-1)^t$. Their sum is the integral
\[
\int_{1 - \lambda + \log(1/2)/\log x}^{1 - \lambda} x^w \sum_{k \ge t+1} (-1)^k
\int_{\substack{u_{t+1} + \dots + u_k = w\\ u_{t+1} < \dots < u_k}}
\frac{F_\eps\bigl(\lambda_1/q, \dots, \lambda_t/q, u_{t+1}/q, \dots, u_k/q\bigr)}{u_{t+1} \cdots u_k}\, d\boldsymbol u\, dw,
\]
with $q = \lambda + w$.
Rescale $u_i = q z_i$: the projection measure contributes $q^{k-t-1}$ and the denominator $q^{-(k-t)}$, so the inner sum is exactly
$q^{-1}\, T_t(F_\eps)(\lambda_1/q, \dots, \lambda_t/q)$, with no factorial or logarithmic factor. If some $\lambda_i/q < \eta$, the integrand
vanishes, since $F_\eps$ is supported on $\eta$-rough vectors. Otherwise $\sum_i \lambda_i/q = \lambda/(\lambda + w) \le \alpha(1 + o(1)) <
\alpha'$ for large $x$, and $T_t(F_\eps) = 0$ at that tuple by Step~3. Uniformity in $(p_1, \dots, p_t)$ is that of Lemma~5.11.
\end{proof}

This proves Theorem~\ref{thm:lift}. \qed

\section{The certificates}\label{sec:certificates}

\subsection{What a certificate establishes}
Fix a case: the parameters $(\eta, \alpha')$, the profile weights $w_k$, the bins, and the class constants $c$, which are binary64 numbers
used at their exact values. The forced functions $h_j$ and the parity correction are then determined
(\S\ref{sec:construction}). A certificate is a computation in exact integer arithmetic, in integer arithmetic with directed rounding, or,
in the separate implementation of \S\ref{ssec:firstorder}, in binary64 interval arithmetic with exact integer convolutions, that encloses
every quantity below and checks the following strict inequalities.
\begin{enumerate}
\item[(C1)] The weighted diagonals do not vanish: $|B_j(\sigma)| \ge \beta_0 > 0$ for $1 \le j \le m^*$ on the forcing range, with the
  signs stated in Lemma~\ref{lem:Beff} where it applies.
\item[(C2)] The parity direction is effective: $|T_0(g)| \ge \tau_0 > 0$. The solution $t^*$ of $T_0(c + t g) = 0$ is then enclosed in an
  interval.
\item[(C3)] Uniformly over $t$ in that interval, $f(1) \le U < 0$, and $f(u) \ge L$ for every non-prime $\eta$-rough vector $u \ne E$, free
  or with one component of size at least $1/2$; in the two cases with $m^* = 1$, for every such vector with no subsum equal to $1/2$, as stated after
  \eqref{eq:target}. On a vector with a large component $a$ and remaining part $\beta$, the value bounded is $f(\beta, a)$ of
  \S\ref{sec:setting}, including its factor $a$.
\end{enumerate}
The \emph{margin} is $1 - L/U$, and the lift (Theorem~\ref{thm:lift}) is applied with any fixed $m$ below it. Indeed, if
$0 < m \le 1 - L/U$, then $f(u) \ge L = (1 - (1 - L/U))\,U \ge (1 - m)\,U \ge (1 - m) f(1)$, since $U < 0$, $U \ge f(1)$ and
$m \le 1 - L/U < 1$, every certified $L$ being negative. The second-order engine and the exact certificate of $(1/18, 1/6)$
also enclose, for the function of record, the parts of each untwisted row $T_j$, $j \ge 1$ (its constant part, its diagonal coefficient,
and each coupling applied to the forced $h_{j+i}$), and the untwisted $T_0$. All of these vanish identically by construction, and each
enclosure is checked to contain $0$. The engine makes this part of its verdict; the exact certificate records it. The exact certificate
of $(1/11, 1/10)$ and $(1/14, 1/8)$ does the same for the constant part and the $h_1$-coefficient of the untwisted row $T_1$, but does not
compute the untwisted $T_0$. The separate implementation checks the untwisted rows only in a separate mode, on random data; its
certificate runs do not include that mode, and the outputs of that mode are not in the supplement. These checks test the machinery and are not used
in the proofs.

The enclosed quantities are built from the kernels $1/u$ on $[\eta, \alpha']$ and on $(\alpha', 1/2)$ by convolution, restriction to bins,
Lemma~\ref{lem:K}'s fragmentation formula (over all subsets, those of small fragments alone included), and the pointwise forcing
$h_j = -(\cdots)/B_j$. Most of them are functions of one variable, the total size of a group of components. Two further variables are
handled in blocks: in the couplings and $\Omega$ terms, the subset sum $\varsigma$ of Appendix~\ref{app:kernels}, the total of those
small fragments of a large component that belong to the sub-collection $B$ of Lemma~\ref{lem:K} (the rough members of $B$ must then
total at least $1/2 - \varsigma$; in this section and in Lemma~\ref{lem:enc-blocks} this variable is written $\tau$ and called the
threshold); and, in the positivity bounds for vectors with a large component, the small total $\sigma_\beta$ of the part outside it. A certificate discretises the
variable on the grid $\{n/M\}$ and carries rigorous upper and lower enclosures through every operation; \S\ref{ssec:enclosures} states the
enclosure lemmas they rest on. Every enclosure is outward. Apart from terms bounded over blocks of fixed width, the first-order methods
lose $O(1/M)$ in width and the second-order engine $O(1/M^2)$. The block terms lose an amount of first order in the block width, which
does not shrink with $M$; which terms they are is stated for each implementation below.

\subsection{First-order certificates}\label{ssec:firstorder}
Each kernel is enclosed between first-order bound functions on the grid (step or piecewise linear), using the monotonicity of $1/u$.
Their convolutions are exact convolutions of integer vectors, and quotients and products are rounded outward after every operation.
Certificates of this kind were written from the mathematical text of each case, not from the code that produced its constants. They
certify $(1/14, 1/8)$ and $(1/11, 1/10)$ (the certificates of record for those cases) and $(1/18, 1/6)$.

In the certificate of $(1/18, 1/6)$, the couplings and $\Omega$ terms of $h_2$ (in $T_1$, $T_0$, $f(1)$ and the extended vectors) are
bounded at every $M$ over $50$ threshold blocks of width $(\alpha' - \eta)/50$, by their values at the block ends; the positivity bounds for
extended vectors whose $\beta$-part has one small and at least one rough component range over $50$ blocks of $\sigma_\beta$; and free
vectors with two small components are bounded below by the smaller of $c$ and $c$ plus the minimum of $h_2$ over $[2\eta, \alpha']$. Its
margins $0.0067$, $0.0179$, $0.0290$ at $M = 108{,}000$, $144{,}000$, $216{,}000$ fit $0.0515 - 4835/M$ to within $6 \cdot 10^{-5}$, so
they extrapolate to about $0.051$; the separate implementation's margins extrapolate to about $0.062$. That implementation encloses $T_0$
and $f(1)$ without blocks. Fixed groups of $\sigma_\beta$ and prefix ranges of $h_1$ and $h_2$ enter only its positivity bounds for
extended vectors whose $\beta$-part has one or two small components and at least one rough one, and these do not bind.

A separate implementation (\S\ref{ssec:status}), written from the mathematical text without sight of the code of these certificates or of
the second-order engine, certifies $(1/18, 1/6)$ and $(1/20, 1/5)$ again. It is a first-order certificate in validated binary64 arithmetic:
every convolution is an exact integer product of integer images of its operands, scaled by exact powers of two and rounded outward, and
every other operation is done in binary64 interval arithmetic, with the error control of Lemma~\ref{lem:enc-binary64}. The step $1/M$
enters only through division by the exact integer $M$. No library transform and no transcendental function enters any enclosure; in the
$(1/20, 1/5)$ code a library $\log_2$ is used only to choose indices in a range-extremum table, and its choices were checked against exact
integer bit lengths for every length that occurs. This is what separates the implementation from the float computations of \S\ref{ssec:status}, whose
convolutions are FFTs bounded a~priori. In its $(1/20, 1/5)$ run at $M = 432{,}000$, the extended vectors whose part $\beta$ has one or two
small and one or two rough components are bounded on the coarser grid $\{n/72{,}000\}$: the forced functions enter through unions of their
enclosures over the six fine cells of each coarse cell, and $\sigma_\beta$ ranges over $16$ blocks. These lower bounds are valid but
wider. Those classes carry no term in the parity direction. The least margin, $0.01609$, is set at the upper end of the parity segment by a
class computed on the full grid; one of the coarse classes, $(2,1,1)$, gives the least value at its lower end.
The separate implementation does not carry $t$ as an interval through (C3). It evaluates $f(1)$ and the lower bounds of $f(u)$ at the
two ends $t_-$, $t_+$ of its enclosure of $t^*$, obtains $U_\pm < 0$ and $L_\pm$ there, and reports
$\min(1 - L_-/U_-,\ 1 - L_+/U_+)$. This suffices. Since $g$ leaves every $h_j$ unchanged (\S\ref{sec:construction}), $f(1)$ and every
$f(u)$ are affine in $t$. Write $t^* = (1 - \theta)t_- + \theta t_+$ with $\theta \in [0, 1]$, and let $0 < m$ be at most the reported
value. Every certified $L_\pm$ is negative, so $m < 1$ and $L_\pm \ge (1 - m)U_\pm$. Hence at $t^*$,
$f(u) \ge (1 - \theta)L_- + \theta L_+ \ge (1 - m)\bigl((1 - \theta)U_- + \theta U_+\bigr) \ge (1 - m) f(1)$, and $f(1) < 0$ there. In the
three cited runs ($M = 144{,}000$, $288{,}000$ and $432{,}000$) the smaller $L$ and the larger $U$ occur at the same end, $t_+$, so the
reported value also equals $1 - L/U$ for the uniform bounds $L = \min L_\pm$, $U = \max U_\pm$ of (C3).

\subsection{The second-order engine}
To reach the margins at $(1/20, 1/5)$ and beyond at feasible resolution, a second-order engine was built.
\begin{itemize}
\item \textbf{Representation.} Each enclosure is a pair of functions that are affine on every grid cell and may jump at grid points. They
  are stored as integers scaled by $10^{18}$.
\item \textbf{Convolution.} The convolution of two such functions is a continuous piecewise cubic. Its values at the grid points are exact
  integer convolutions, three FLINT products per pair. On each cell it differs from its chord by at most $1/(8M^2)$ times a bound for its
  second derivative, which is itself a convolution of the derivatives, jumps included, and is enclosed exactly
  (Lemma~\ref{lem:enc-conv}). Signs are handled by splitting each operand into positive and negative parts. On the cells where an
  operand changes sign the loss is $O(1/M)$ on one cell, so $O(1/M^2)$ in any integral.
\item \textbf{Products and quotients} on a cell are enclosed through the four corner products and a second-derivative slack. For the
  forcing quotient $-N/B$ with $B$ of fixed sign on the cell, the slack is computed exactly in rationals (Lemma~\ref{lem:enc-cell}).
\item \textbf{First-order terms that remain.} For each number $b \ge 1$ of small fragments in the sub-collection, the
  threshold $\tau \in [b\eta, \alpha']$ ranges over at most $NB$ blocks of $\lceil(\alpha' - b\eta)M/NB\rceil$ cells; the last block may
  be shorter. In the
  couplings and $\Omega$ terms (the contributions of the forced functions inside a fragmented large component) whose chains carry no rough
  factor, the blocks are bounded by their narrow and wide ends; elsewhere the block start is exact and the remainder is bounded by the
  window ranges of Lemma~\ref{lem:enc-blocks}(b). In the positivity bounds of extended vectors, $\sigma_\beta$ ranges over blocks: at most
  $NBQ$ of them for $j_\beta \ge 3$ and $NBQLO$ for $j_\beta \le 2$, or $NBQJ$ set per level; in the runs of \texttt{cert2\_v2.py}, which has no
  separate counts, at most $NB$ ($40$ for $(1/20, 1/5)$ and $10$ for the second-order run of $(1/18, 1/6)$). Their widths are fixed by the block counts, not by $M$.
  The positivity blocks are local. The coupling blocks enter the forced $h_j$ and propagate down the forcing chain; for the cases certified
  here they are negligible. The positivity loop over $\sigma_\beta$ uses range queries over precomputed extremes of $h_j$ (a fast path whose
  outward enclosure was audited).
\end{itemize}
The engine evolved in steps. Each step was audited before a run on it was cited.
\begin{enumerate}
\item \emph{Weighted profiles.} $h_j$ enters the free data on vectors with $k$ rough components with weight $w_k$, and the diagonal is the
  weighted one of Lemma~\ref{lem:Beff}. Without weights the code reproduces the earlier unweighted runs exactly; with all weights equal to
  $1$ on their support the weighted formulas reduce to the unweighted ones.
\item \emph{Adjoint enclosures.} $T_0$ and $f(1)$ are linear functionals of the forced functions. Instead of integrating the interval widths
  of the forcing chain, which grow by a bounded factor per level, the engine also solves the adjoint recursion of
  Lemma~\ref{lem:enc-adjoint} and integrates each width once against the adjoint solution. Both enclosures are valid; the engine checks that
  they intersect and uses the intersection. The $(1/30, 1/4)$ run uses the adjoint for $T_0$ only; the $(1/30, 4/15)$ run uses it for $T_0$
  and $f(1)$.
\item \emph{Adaptive blocks.} At $(1/30, 4/15)$ one extended class had a floor independent of $M$, from the block over which the
  $\beta$-part's total $\sigma_\beta$ ranges (it enters $h_2$ and the shifted $h_{2+i}$ in the $\Omega$ terms). Finer blocks for the
  affected levels, and an adaptive partition with explicit targets, reduce the floor below what the margin needs. In the cited run the
  $\sigma_\beta$-range of that class is cut into $NBQLO = 64$ base blocks, $54$ of which meet the class's feasible range, and $7$ of these
  were split into $8$. The targets affect work and enclosure width, never the pass criterion.
\item \emph{Block-by-block evaluation.} The extended classes with $\sigma_\beta$ blocks are evaluated one block at a time, holding one
  block's $\Omega$ terms in memory instead of all of a class's blocks. For the same partition this gives the same bounds (only the
  reported minimiser can differ in exact ties), and it is what lets fine and adaptive partitions fit in memory.
\end{enumerate}
Steps 3 and 4, with the per-level block counts $NBQJ$, were audited together, as one engine step, before the $(1/30, 4/15)$ run was
cited.
From the start, the engine bounds each free class $(j, k, b)$ with $1 \le j \le m^*$ and $w_k \ne 0$ below by $c + w_k$ times the extreme
of $h_j$ (its minimum if $w_k > 0$, its maximum if $w_k < 0$) over the whole closed interval $[j\eta, \alpha']$, not over the class's
realisable range. For $j \ge 2$ it also takes $c$ itself as a candidate, the value on the vectors of the class with $\tau > \alpha'$, which
carry no $h_j$, and keeps the smaller of the two; it does this on every such class, whether or not the class has vectors on both sides of
$\alpha'$. For $j = 1$ no such candidate is needed, since a single small component never exceeds $\alpha'$. The other free classes
($j = 0$, $j > m^*$ or $w_k = 0$) are bounded by $c$. This is a valid, conservative enclosure: the margin stays valid (it can only be
smaller than a bound over realisable ranges would give), but the class reported as binding may be a label that no vector realises.

\subsection{The enclosure lemmas}\label{ssec:enclosures}
Let $x_n = n/M$ and $K_n = [x_n, x_{n+1}]$ for $0 \le n < M$. A function on $[0, 1)$ is \emph{cellwise affine} if it is affine on each open
cell; it may jump at grid points, and it is taken to vanish outside $[0, 1)$. An \emph{enclosure} of $f$ is a pair $F^- \le F^+$ of cellwise
affine functions with $F^- \le f \le F^+$ on every open cell.
The exact-integer and second-order implementations store their end values as
integers over $10^{18}$, rounded down for lower bounds and up for upper bounds.
The separate implementation stores binary64 interval endpoints and uses
outward integer images for its exact convolutions. Step and continuous
piecewise-linear bounds are special cases. The certificates combine exact
linear identities, restrictions, reflections, integrals and range hulls with
the enclosure operations below.
The proofs are in Appendix~\ref{app:enclosures}.

\begin{lemma}[Kernels]\label{lem:enc-kernel}
For $1 \le i < M$ and $u \in K_i$, $M/(i + 1) \le 1/u \le M/i$ and $\ell_i(u) - M/(4i^3) \le 1/u \le \ell_i(u)$, where $\ell_i$ is the chord of
$1/u$ on $K_i$.
\end{lemma}

\begin{lemma}[Convolutions and correlations]\label{lem:enc-conv}
Let $F$ and $G$ be cellwise affine, with end values $a_n = F(x_n+)$, $b_n = F(x_{n+1}-)$ and $c_m$, $d_m$ for $G$, increments
$\Delta a_n = b_n - a_n$, $\Delta c_m = d_m - c_m$, and jumps $J^F_n = a_n - b_{n-1}$, $J^G_m = c_m - d_{m-1}$ (with $b_{-1} = d_{-1} = 0$).
Then $s = F * G$ is continuous, and:
\begin{enumerate}
\item[(a)] $s(x_k) = \frac{1}{6M}\sum_{n + m = k - 1}\bigl(a_n c_m + b_n d_m + 2a_n d_m + 2b_n c_m\bigr)$;
\item[(b)] on each open cell $K_k^\circ$, $s''$ is affine, with one-sided end values $M X^-_k$ at $x_k$ and $M X^+_k$ at $x_{k+1}$, where
  \begin{align*}
  X^-_k &= \sum_{n + m = k - 1}\Delta a_n \Delta c_m + \sum_{n + m = k}\bigl(J^F_n\Delta c_m + \Delta a_n J^G_m\bigr),\\
  X^+_k &= \sum_{n + m = k}\bigl(\Delta a_n \Delta c_m + J^F_n\Delta c_m + \Delta a_n J^G_m\bigr);
  \end{align*}
\item[(c)] on $K_k$, with $s_k$ the chord of $s$,
  $s_k - \frac{1}{8M}\max(0, X^-_k, X^+_k) \le s \le s_k + \frac{1}{8M}\max(0, -X^-_k, -X^+_k)$.
\end{enumerate}
The correlation $x \mapsto \int F(u)\, G(u - x)\, du$ satisfies the same statements with the knot values
$\frac{1}{6M}\sum_{n - m = k}(2a_n c_m + 2b_n d_m + a_n d_m + b_n c_m)$ and second derivative $-\int F'(u)\, G'(u - x)\, du$, the jump of $F$
at $1$ included. Consequently, if $0 \le F^- \le f \le F^+$ and $0 \le G^- \le g \le G^+$ on open cells, then the lower bound of (c) for
$F^- * G^-$ and the upper bound of (c) for $F^+ * G^+$ enclose $f * g$, and likewise for correlations.
\end{lemma}

\begin{lemma}[Signs]\label{lem:enc-sign}
If $F^- \le f \le F^+$ on an open cell, then $f^+ = \max(f, 0)$ lies above the function equal to $F^-$ if both end values of $F^-$ are
nonnegative and to $0$ otherwise, and below the chord of $\max(F^+, 0)$; and $f^- = \max(-f, 0)$ satisfies the same with $-F^+$ and $-F^-$
in place of $F^-$ and $F^+$. Products and convolutions of signed functions are enclosed by splitting both operands in this way and
combining the four nonnegative terms with their signs.
\end{lemma}

\begin{lemma}[Products and quotients on a cell]\label{lem:enc-cell}
Let $p$ and $q$ be enclosed on a cell by affine bounds $p^\pm$ and $q^\pm$, written in the position $\tau \in [0, 1]$ in the cell, with
increments $\Delta p^\pm$, $\Delta q^\pm$ over the cell.
\begin{enumerate}
\item[(a)] For each of the four corner products $r = p^{\pm}q^{\pm}$ put $\sigma_r = |\Delta p^\pm \Delta q^\pm|/4$. Then $pq$ lies above the
  chord through $\min_r(r(0) - \sigma_r)$ and $\min_r(r(1) - \sigma_r)$, and below the chord through $\max_r(r(0) + \sigma_r)$ and
  $\max_r(r(1) + \sigma_r)$.
\item[(b)] If either $q^->0$ throughout the closed cell or $q^+<0$ throughout it, the same holds for $-p/q$, with the corners $r = -p^\pm/q^\pm$ and the slack
  $\sigma_r = \frac14|\Delta q|\,|\Delta p\, q_0 - p_0\,\Delta q|/\min(|q_0|, |q_1|)^3$, where $p_0, q_0$ and $p_1, q_1$ are the end values of
  the corner's bounds; the slack is computed in exact rationals and rounded outward.
\end{enumerate}
\end{lemma}

\begin{lemma}[The forcing chain and the adjoint functionals]\label{lem:enc-adjoint}
Let the rows be $T_j = A_j\cdot c + B_j h_j + \sum_{i \ge 1} C_{j,i}[h_{j+i}]$ for $1 \le j \le m^*$, where the couplings $C_{j,i}$ are
integral operators, and suppose the enclosure of each $B_j$ excludes zero on every closed cell of
$[j\eta,\alpha']$ (this is checked).
\begin{enumerate}
\item[(a)] Solving $T_j = 0$ for $j = m^*, \dots, 1$ with the operations of Lemmas~\ref{lem:enc-kernel}--\ref{lem:enc-cell}
  and~\ref{lem:enc-blocks} encloses the exact forced $h_j$ on every cell.
\item[(b)] Let a functional have $h$-part $\sum_m \langle \kappa_m, h_m\rangle$, with $\langle u, v\rangle = \int uv$ over the forcing range
  ($T_0$ and $f(1)$ are of this form), and let $\lambda_m = (\kappa_m - \sum_{j < m} C^*_{j,m-j}[\lambda_j])/B_m$ for $m = 1, \dots, m^*$,
  where $C^*_{j,i}$ is the transpose of $C_{j,i}$. Then $\sum_m \langle \kappa_m, h_m\rangle = -\sum_m \langle \lambda_m, A_m\cdot c\rangle$.
  Solving the recursion with the same operations encloses the exact $\lambda_m$, so both sides are enclosed, the right side without the
  widths of the forcing chain.
\end{enumerate}
No approximate solution, and so no residual, enters: each side is an enclosure of an exact quantity, and so is their intersection.
\end{lemma}

\begin{lemma}[Blocks]\label{lem:enc-blocks}
Let $[\tau_0, \tau_1]$ be a block of thresholds.
\begin{enumerate}
\item[(a)] If an integrand depends on $\tau$ only through an indicator $\mathbf 1_{[1/2 - \tau, 1/2)}$ times a nonnegative factor, its integral
  for $\tau$ in the block lies between its values at $\tau_0$ and at $\tau_1$.
\item[(b)] If $X_\tau(x) = X_{\tau_0}(x) + \int_{\tau_0}^{\tau} r(1/2 - t)\, g(x - 1/2 + t)\, dt$ with $r \ge 0$, then for $\tau$ in the block
  $X_\tau(x) - X_{\tau_0}(x)$ lies between $\rho(\tau)\min g$ and $\rho(\tau)\max g$, the extremes taken over any set containing the
  arguments $x - 1/2 + t$, $\tau_0 \le t \le \tau$ (the engine takes the cells meeting $[x + \tau - 1/2 - \Delta,\ x + \tau - 1/2]$, with
  $\Delta$ the largest block width), where $\rho(\tau) = \int_{\tau_0}^\tau r(1/2 - t)\, dt$. Integrated against a signed $H$, this bound is
  applied to $H^+$ and $H^-$ separately.
\item[(c)] A quantity depending on $\sigma_\beta$ is bounded, for $\sigma_\beta$ in a block, by its range over the block.
\end{enumerate}
The bounds above do not require a rate of continuity. Their additional
block losses are $O(\tau_1-\tau_0)$ in (a) when the integrated density is
uniformly bounded, and in (c) when the bounded quantity is uniformly
Lipschitz on the block. In (b), if $r$ is uniformly bounded and $g$ is
Lipschitz on the argument window, the window-range contribution is
$O((\tau_1-\tau_0)(\tau_1-\tau_0+1/M))$, in addition to the widths of
the input enclosures. A window crossing a jump is bounded by its full
range; the Lipschitz rate is not asserted there.
\end{lemma}

\begin{lemma}[Positivity on closed cells]\label{lem:enc-pos}
\begin{enumerate}
\item[(a)] If $\Phi \ge L$ on a cell $K_n$ of the large component $a$, with $L$ affine with end values $L_0$, $L_1$, then on $K_n$
  \[
  a\,\Phi(a) \ge \min(x_n L_0,\ x_{n+1} L_1) - \max(L_1 - L_0, 0)/(4M).
  \]
\item[(b)] Suppose $f=f_c+t f_g$, $t\in[t_-,t_+]$, and on the cell
$L_c\le f_c$ and $L_g\le f_g\le U_g$, where all three bounds are affine
in $a$. Then
$f\ge\min\{L_c+tG:t\in\{t_-,t_+\},\ G\in\{L_g,U_g\}\}$.
This minimum is concave in $a$ and lies above the chord through its end
values.
\item[(c)] An open-cell enclosure also bounds the one-sided limits of
the enclosed function at that cell's ends. It bounds the assigned value
at a grid point if that value is the corresponding one-sided limit.
When either adjacent limit can be selected by a class convention, both
must be covered. Values on collapsed feasible strata must be checked
separately; an almost-everywhere enclosure alone does not bound them.
\end{enumerate}
\end{lemma}
For the cases in Table~\ref{tab:rungs}, the omitted collapsed free strata
have components at extremes of the small interval or at closed upper
bin edges. Their constants, parity terms and forced terms are zero,
as is checked directly from the class lists and profiles. In the cases with $m^* \ge 2$ the
collapsed extended strata with $j_\beta\eta = 1/2$ (all components of $\beta$ equal to $\eta$, and $a = 1/2$; $j_\beta = 9, 10, 15, 15$)
also have zero value: every free vector met by the fragmentation of $a$ has at least $j_\beta$ small components, more than any class
with a nonzero constant ($6, 7, 12, 12$) and more than $m^*$. At $(1/14, 1/8)$ the stratum $\beta = (1/14, \dots, 1/14)$, $a = 1/2$ does
not have zero value (the constants on $(8,3,1)$, $(10,2,1)$, $(11,1,1)$, $(12,0,0)$, $(12,1,1)$, $(13,0,0)$ enter it); it has the
subsum $1/2$ and is not part of (C3). At $(1/11, 1/10)$ there is no such stratum. The other
relevant boundary values use the prescribed adjacent class or bin and
the continuous limits of the convolution kernels. The excluded
half-subsum vectors in the two $m^*=1$ cases are not part of (C3).

\begin{lemma}[Binary64 steps]\label{lem:enc-binary64}
\begin{enumerate}
\item[(a)] Let an IEEE~754 binary64 addition, subtraction, multiplication,
division or integer conversion have a finite, defined exact result and be
rounded to nearest, without overflow. If its returned value is $y$, its exact
result lies between the binary64 neighbours of $y$.
\item[(b)] Put $u=2^{-53}$ and $\gamma_j=ju/(1-ju)$, for $ju<1$.
If $k$ finite binary64 inputs are summed using $k-1$ additions in any order,
with no overflow and $(k-1)u<1$, the absolute error is at most
$\gamma_{k-1}\sum_i|x_i|$.
More generally, suppose each exact term $z_i$ is first formed from exact
binary64 inputs by a product or quotient with at most $r$ rounded operations
along its evaluation path. If each of those operations has relative error
at most $u$, and the subsequent sum has no overflow, then, provided
$(k-1+r)u<1$, the absolute error is at most
$\gamma_{k-1+r}\sum_i|z_i|$.
\item[(c)] Let $x$ be a finite binary64 number and $S \ge 0$ an integer with $|x|\,2^S < 2^{52}$. Then $x\,2^S$ is exact, and
  $\lfloor x2^S\rfloor$, $\lceil x2^S\rceil$ are exactly representable integers with $\lfloor x2^S\rfloor \le x2^S \le \lceil x2^S\rceil$.
\end{enumerate}
\end{lemma}
The separate implementation moves elementwise interval endpoints outward
using (a). Its window accumulators also use ordinary rounded divisions,
products and additions, followed by aggregate widening using the
product-and-sum form of (b), with a reserve for computing the error bound
and the final widened endpoints. It convolves the integer images of (c)
exactly. The audits checked, on the runs of record, that the scalings are
upward, the required values are finite, no operation overflows, the relevant
$ju$ are less than $1$, every product and quotient in these accumulators is normal, or is zero with a zero operand, or underflows to
zero and has as an operand a small integer multiple of $2^{-1074}$ that is the outward image of an endpoint equal to $0$ (a lower
endpoint of a nonnegative kernel in a lower accumulator, or an upper endpoint in an upper one, where the kernel vanishes), and the
implemented widening factors dominate the required bounds as exact rational inequalities for every length that occurs. A term of the
last kind is replaced by $0$. In a lower accumulator the true term is nonnegative, so this keeps a lower bound; in an upper accumulator
the true term is $0$, so the replacement is exact. (A quotient that underflows in this way removes its whole row of terms.) Part~(b)
is applied to the remaining terms, which are nonnegative. For \texttt{p5rig.py}, the preceding nonnegative-accumulator classification applies to the raw updates of \texttt{Win.G}. Their
operands are the cell enclosures of $R_1$ and $R_2$. Lower $R_2$ endpoints are clipped to zero. A subnormal upper $R_2$ endpoint in
these updates occurs only on a cell where $R_2$ vanishes; a quotient that rounds it to zero therefore removes a true-zero row. This is
a source-specific assertion, not a rule for arbitrary nonnegative inputs. Other interval operations may return nonzero subnormal
outward endpoints and are justified by part (a). The signed suffix sums in \texttt{kappa\_phi} use an absolute-sum error bound:
suffixes whose total absolute input sum is subnormal are exact, and otherwise the reserve in the computed error factor also covers
the absolute rounding error of a subnormal error-bound product. For \texttt{p4rig3.py}, this classification refers to the raw updates of \texttt{Win} at the resolutions of record, and to the initial products and suffix sums in \texttt{\_xi\_kappa}. The used window rows have normal positive endpoints of $\rho=R_1+R_2$, and their divisions by $M$ are normal. The other raw window operands are the stated nonnegative combinations $Q^\pm,U^\pm$ of the $R_k$. Outward additions and scalar multiplications can give negative subnormal lower endpoints; their products round to zero at these resolutions, which is safe because the true kernels are nonnegative. Subnormal upper endpoints in those updates occur where the true combined kernel vanishes, so discarding their underflowed products is also safe. These statements concern the actual kernel sources and resolutions, not arbitrary inputs. Individually widened interval operations may retain nonzero subnormal endpoints and are justified by part (a). Signed functional sums use their absolute-sum error bound and explicit underflow padding. At smaller meshes, signed zero-image artifacts may survive the raw products; the lower artifacts are nonpositive and the upper artifacts are nonnegative on true-zero terms, so retaining them is conservative by monotonicity, while part (b) applies to the remaining normal terms.

\subsection{Independent audits}\label{ssec:audits}
By an \emph{independent audit} we mean a review, separate from the implementation, that reads the code bodies against the mathematical
text of the case, and recomputes parts of the computation with separately written scripts. The audits did the following.
\begin{itemize}
\item $(1/20, 1/5)$, second-order engine: fresh runs at the full resolution $M = 7200$ and at $M = 3600$ reproduce every stored output
  field exactly. The separate implementation: replays at $M = 36{,}000$ reproduce every printed field; the audit did not rerun the full run.
  A later dedicated audit of its moving-window code at $1/2$ found that one window mask could omit the assigned value at the right
  end of a closed window. The consumers of that mask integrate over the endpoint, so the stored bounds remained valid; the audit
  established the defect and the corrected mask by exact rational checks, replayed $M = 36{,}000$, and bounded the effect on the full
  run without rerunning it. The author corrected that mask, and a second one in which a further check found a gap that no caller
  reaches, and reran $M = 36{,}000$ and the full run with the corrected program: every printed line agrees with the earlier outputs
  apart from timings, and the margin is unchanged. The rerun at $M = 432{,}000$ is the run of record.
\item $(1/18, 1/6)$: the exact first-order certificate was replayed at $M = 108{,}000$ and matched every stored field except the elapsed
  time; the separate implementation's replay at $M = 144{,}000$ reproduces every output byte except timings, and all its integer products
  at $M = 288{,}000$ were rerun; a later dedicated audit of its window code (see the end of this item) replayed both
  resolutions end to end with the program as it stood before the corrections described there, reproducing every printed line apart from timings; for the second-order run ($M = 1800$, $NB = 10$) the audit reran the state of the engine it reviewed at
  $M = 900$, $1800$ and $3600$, reproducing every field of that state's stored outputs, and the run of record, made by the engine as
  shipped, equals that $M = 1800$ output in every value field (\S\ref{sec:computations}). For the separate implementation, the earlier audit and reproduction did not include a complete
  code-body sweep of its moving windows at $1/2$. A later dedicated sweep checked the window operands, endpoint conventions,
  arithmetic and all their consumers. It found that the delta helper's contract, closed in the large component and almost everywhere
  in the integration parameter, is valid; it must not be read as a joint closed-rectangle bound. It also found a range statement for
  the stopped $U$ streams that is false outside their used domain, two arithmetic preconditions missing from the program's copy of
  \texttt{vconv.py}, and qualifications needed in the underflow description (now stated after Lemma~\ref{lem:enc-binary64}). None of
  these affects the domains that the shipped runs use. The author corrected the program accordingly (the range statement, new
  assertions, the two guards in \texttt{vconv.py} and the header comments; no numerical path changed) and reran both resolutions with
  it: every printed line agrees with the earlier outputs apart from timings, with margins $\ge 0.02921$ at $M = 144{,}000$ and
  $\ge 0.04587$ at $M = 288{,}000$. The rerun at $M = 288{,}000$ is the run of record.
\item $(1/30, 1/4)$: a replay at $M = 1920$ with the run's settings, compared field by field with the stored $M = 7680$ output. The fields
  recording the settings, inputs, constants and code hashes are identical. Each of the five interval enclosures (of $T_0(c)$, $T_0(g)$,
  $t^*$, $f(1)$ and the untwisted $T_0$ row) contains its $M = 7680$ counterpart. The two positivity bounds and the margin are better at
  $M = 7680$ (at $M = 1920$ the margin is negative, as expected). This checks consistency across resolutions; it does not reproduce the
  stored enclosures, and the full run was audited, not rerun. Separately, validated ball-arithmetic integrals that do not use the engine
  put $T_0(g)$ inside the certified interval and give $0.8705 \le |B_j| \le 1.8484$, with sign $(-1)^j$, on the whole forcing range.
\item $(1/30, 4/15)$: replays of the engine's components at $M = 960$ (the forcing chain, the parity solve, $f(1)$, the free bound and the
  adaptively refined extended class), a replay of the diagonals and the parity data at $M = 23{,}040$, and independent validated integrals;
  the inputs of the full run were checked against the manifest frozen before launch. The full computation was not rerun at any
  resolution; the extended class that binds the margin was checked by reading its code path.
\item Theorem~\ref{thm:B}: its exact-integer cell-convolution computations at $\nu = 3/20$, $1/7$ and $1/8$ (mesh $1/16{,}000$, $1/9800$ and $1/8000$) were made in the audit itself, with separately written scripts in exact
  integer arithmetic; no exact computation of these three bounds by a second, separately written program is reported here (at $\nu = 3/20$
  the same program was also run with mesh $1/8000$, giving a weaker bound). The one at $\nu = 0.116$ (mesh $1/32{,}000$) was made after
  the audit by a copy of the same program with the term in $I_8$ added; with that term set to zero
  the copy reproduces the stored exact outputs at $3/20$, $1/7$ and $1/8$ byte for byte. At $\nu = 0.116$ a second, separately written program, also written and run
  after the original audit, applies the same scheme with mesh $1/1{,}024{,}000$ and gives a lower bound of at least
  $0.0354$. The scripts and their outputs are in the supplement's \texttt{thmB/}.
\end{itemize}
For $(1/11, 1/10)$ and $(1/14, 1/8)$ there was no independent audit in this sense: the code bodies of the certificates were not
audited. A separate review checked their formulas, inputs, signs, normalisations and selected parts of the exact arithmetic against the
text, and recomputed in exact arithmetic the least-margin cell of $(1/11, 1/10)$, using that certificate's enclosures of $h$ and $f(1)$.
No cell of $(1/14, 1/8)$ was recomputed, and neither certificate was rerun.

The audits' findings (specification fixes, code fixes and wording fixes) were applied before the runs were cited. The audits' separately written
recomputations are in the supplement's \texttt{audit/} directory, and its README describes, for each case, what the audit or review did,
the hash of the certificate's code as run, and its conclusion. The scripts and outputs of the audit of Theorem~\ref{thm:B}, with the
computation behind Remark~\ref{rem:base}, are in its \texttt{thmB/} directory.

\subsection{Certification status of each case}\label{ssec:status}
We call two implementations \emph{separate} if neither was written from, or with sight of, the other's code. Separate implementations
here still share the mathematical text of the case, its input function and the FLINT library for exact integer products. The
second-order engine was developed from the code of the first-order exact-integer certificates (their kernel and row formulas,
re-implemented with second-order enclosures), so it is not separate from them. In Table~\ref{tab:status}, ``validated binary64'' is the
separate implementation of \S\ref{ssec:firstorder}, and the last column counts separate implementations among the rigorous certificates.
\begin{table}[ht]
\centering
\begin{tabular}{@{}lp{0.52\textwidth}c@{}}
\toprule
Case $(\eta, \alpha')$ & Rigorous certificates & Separate implementations \\
\midrule
$(1/11, 1/10)$ & exact integer, first order; a float computation agrees & 1 \\
$(1/14, 1/8)$ & exact integer, first order; a float computation agrees & 1 \\
$(1/18, 1/6)$ & exact integer, first order, and second-order engine (one implementation); validated binary64, first order & 2 \\
$(1/20, 1/5)$ & second-order engine; validated binary64, first order & 2 \\
$(1/30, 1/4)$ & second-order engine & 1 \\
$(1/30, 4/15)$ & second-order engine & 1 \\
\bottomrule
\end{tabular}
\caption{Certification status. The base case $(1/11, 1/11)$ of Remark~\ref{rem:base} is contained in the case $(1/11, 1/10)$ and has no
row.}\label{tab:status}
\end{table}

For the two cases marked ``a float computation agrees'', a second computation in binary64 with outward rounding passes. Its rounding
control for FFT convolutions rests on an a~priori round-off bound for a library routine. We do not treat that as rigorous, so these cases
rest on one certificate. For $(1/30, 1/4)$, a second, independent first-order certificate was attempted. Measured on its own code, it was
projected to need $M$ in the millions to reach a positive margin, so it was not run. The cost projection motivates a separately written higher-order
implementation; it does not rule out other approaches to a second
certificate. No second certificate exists for $(1/30,1/4)$ or
$(1/30,4/15)$.

\section{The cases}\label{sec:rungs}

Table~\ref{tab:rungs} lists the cases. For each one, the forcing depth $m^*$ is the largest $j$ with $j\eta < \alpha'$
(\S\ref{sec:construction}). The constants are the nonzero class constants of the frozen function, used at their exact binary64 values,
with $c = 0$ on every other class (Appendix~\ref{app:constants}). The margin is the certified value of $1 - L/U$
(\S\ref{sec:certificates}), rounded down, at the stated resolution. Theorem~\ref{thm:lift} is applied with $m$ at or below it. The decimal
values in this section are outward roundings of the exact enclosures stored with each certificate; each margin fraction is computed from
the exact values, not from the printed decimals, and Appendix~\ref{app:constants} gives the exact $U$ and $L$; the diagonal bounds of
the second-order cases are one unit below the logs' nearest-rounded four-decimal values or, for $(1/20, 1/5)$, rounded down from the
audit's replay (\S\ref{sec:computations}).

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}llcllrll@{}}
\toprule
Label & Case $(\eta, \alpha')$ & $m^*$ & profile & $g$ & $|c|$ & margin & method, $M$ \\
\midrule
P3a & $(1/11, 1/10)$ & 1 & all $k$ & $e_{(0,3,3)}$ & 11 & $0.08129$ & exact, $79{,}200$ \\
P3b & $(1/14, 1/8)$ & 1 & all $k$ & $e_{(0,3,1)}$ & 19 & $0.05763$ & exact, $107{,}520$ \\
P4 & $(1/18, 1/6)$ & 2 & all $k$ & $e_{(0,3,1)}$ & 13 & $0.02909$ & exact, $216{,}000$ \\
 & & & & & & $0.04587$ & separate, $288{,}000$ \\
P5 & $(1/20, 1/5)$ & 3 & $k = 3$ & $e_{(0,3,4)}$ & 32 & $0.03864$ & second order, $7200$ \\
 & & & & & & $0.01609$ & separate, $432{,}000^*$ \\
P6 & $(1/30, 1/4)$ & 7 & $w_2 = 1$, $w_3 = -1$ & $e_{(0,3,2)} + e_{(0,3,3)}$ & 45 & $0.013338$ & second order, $7680$ \\
P7 & $(1/30, 4/15)$ & 7 & $w_2 = 1$, $w_3 = -1$ & $e_{(0,3,2)} + e_{(0,3,3)}$ & 49 & $0.005347$ & second order, $23{,}040$ \\
\bottomrule
\end{tabular}
\caption{The cases: label (P3 of the computations' records is split into P3a and P3b), forcing depth $m^*$, profile, parity direction
$g$, number of nonzero class constants $|c|$, and the certified margin with the method and resolution. Classes are written $(j, k, b)$
throughout, with $b$ the bin of the largest rough component ($b = 0$ if $k = 0$); P3b and P4 have the single bin $(\alpha', 1/2)$,
index~$1$. ``Exact'' is the first-order certificate in exact integer arithmetic and ``second order'' the second-order engine, in integer
arithmetic with directed rounding (\S\ref{sec:certificates}); ``separate'' is a separately written first-order certificate in validated
binary64 arithmetic, with exact integer convolutions and validated rounding elsewhere (\S\ref{ssec:firstorder}). Where two margins are
given, they come from separate implementations, and both are certificates of record. $^*$Some extended classes on the coarser grid
$\{n/72{,}000\}$ (\S\ref{ssec:firstorder}).}\label{tab:rungs}
\end{table}

\subsection{One small prime per modulus: $(1/11, 1/10)$ and $(1/14, 1/8)$}
Since $\alpha' < 2\eta$, an $\eta$-rough modulus $d \le x^\alpha$ is $1$ or a prime, and the rows are $T_0$ and $T_1(\sigma)$ for
$\sigma \in [\eta, \alpha']$. The free data are $c[j, k, b] + [j = 1]\,h(s)$ with $h = h_1$. Each row $T_1(\sigma)$ is
$A(\sigma)\cdot c + B(\sigma) h(\sigma)$, so $h := -A\cdot c/B$ makes every row with $d = p$ hold exactly. The bins of the largest rough
component at $(1/11, 1/10)$ are $(\alpha', 1/4]$, $(1/4, 1/3]$ and $(1/3, 1/2)$; at $(1/14, 1/8)$ there is the single bin $(\alpha', 1/2)$,
index~$1$. The certificates of record give:
\begin{itemize}
\item at $(1/11, 1/10)$, $M = 79{,}200$: $B \ge 1.347612$, $T_0(g) \in [-3.600109, -3.599155]$, $t^* \in [-0.002270, 0.004304]$,
  $f(1) \le -1.095124$, free values at least $-1.002270$ and extended values at least $-1.006102$, so the margin is
  $89022913318324471/\allowbreak 1095124185823954082 > 0.08129$;
\item at $(1/14, 1/8)$, $M = 107{,}520$: $B \ge 2.091294$, $T_0(g) \in [-3.216895, -3.216306]$, $t^* \in [-0.015790, 0.009699]$,
  $f(1) \le -1.077374$, free values at least $-1.004527$ and extended values at least $-1.015275$, so the margin is
  $2822701203567884/\allowbreak 48971554457620103 > 0.05763$.
\end{itemize}

The certificates of record are exact-integer, first order, at the resolutions of Table~\ref{tab:rungs}. The same code also passes at lower
resolutions, with the margins increasing in $M$: at $(1/11, 1/10)$, with margins at least $0.0278$, $0.0611$ and $0.0772$ at
$M = 13{,}200$, $26{,}400$ and $52{,}800$; at $(1/14, 1/8)$, with margin at least $0.0167$ at $M = 53{,}760$. The function of record at
$(1/14, 1/8)$ has $19$ nonzero constants, seven of them on classes of total weight about $10^{-8}$ that the linear program did not see;
the variant with $c = 0$ on those seven classes is certified separately, with margins at least $0.0167$, $0.0442$ and $0.0576$ at
$M = 53{,}760$, $80{,}640$ and $107{,}520$. A second computation, in binary64 with outward rounding and FFT convolutions, passes both
cases, with the caveat of \S\ref{ssec:status}.

\begin{remark}[The base case $(1/11, 1/11)$]\label{rem:base}
The region $\nu < 1/11$, $\alpha < 1/11$ lies inside the case $(1/11, 1/10)$ of Theorem~\ref{thm:A}. It also has a simpler construction,
which we describe for illustration only: Theorem~\ref{thm:lift} assumes $\eta < \alpha'$, and nothing in this paper rests on the
construction. With $\eta = \alpha' = 1/11$ no forced function occurs, and every modulus $1 < d \le x^\alpha$ with $\alpha < 1/11$ has a
prime factor at most $x^\alpha < (x/2)^\eta$ for large $x$ (this uses $\alpha < 1/11$ strictly), so it divides no element of the support of
the perturbation; the only twisted row is $T_0$. The free data depend only on the number $k$ of components, $f = c_k$: the free values
$(-1)^k$ of Ford and Maynard's $\tilde\lambda^{(1/2,\eta)}$ \cite[\S9.1]{FM} (compare the multiplicative ansatz of \cite[(3.8)]{Ford05})
replaced by general coefficients. Lemma~\ref{lem:K} reduces the extension to the one-variable functions
$J_k(a) = a\int_{\eta \le u_1 < \dots < u_k,\ u_1 + \dots + u_k = a} L_{1/2}(u)\,\frac{du}{u_1\cdots u_k}$. The constants $c_3, c_4$
are solved from $f(1) = -1$ and $T_0 = 0$, with $c_5, \dots, c_{11}$ fixed; since $J_k(1) = 0$ for even $k$ ($L_{1/2}$ vanishes almost
everywhere on vectors of even length and sum $1$, by Lemma~\ref{lem:K}), $c_4$ does not enter $f(1)$.
At $\eta = 1/11$ an exact-integer computation made during the independent audit ($M = 4400$) gives $3.31449 < T_0(e_4) < 3.38132$, where
$e_4$ is the unit vector of $c_4$, encloses $(c_3, c_4)$ in a box, and shows over that box that $f \ge -0.87595$ on free and
$f \ge -0.89904$ on extended non-prime vectors $u \ne E$, with $f(1) = -1$; at $\eta = 1/12$ the bounds are $-0.75540$ and $-0.77919$.
\end{remark}

\subsection{Two small primes: $(1/18, 1/6)$}
Here $m^* = 2$, and $3\eta = \alpha'$: level $3$ is a null level, $h_3 \equiv 0$, and moduli with three small primes exceed $x^\alpha$
only because $\alpha < 1/6$ strictly. The free data are $c[j, k, b] + [j = 1]\,h_1(s) + [j = 2,\ s_1 + s_2 \le 1/6]\,h_2(s_1 + s_2)$, with
the single bin. The rows at $d = p_1 p_2$ force $h_2 = -A_2\cdot c/B_2$, with $B_2 < 0$; the rows at $d = p$ then force $h_1$. The
thirteen constants come from a linear program. The case has three audited certificates, from two separate implementations
(\S\ref{ssec:status}): exact first order ($\ge 0.0067$, $0.0179$, $0.0290$ at $M = 108{,}000$, $144{,}000$, $216{,}000$); the second-order
engine ($\ge 0.0546$ at $M = 1800$, $NB = 10$), developed from the first-order code and so not separate from it; and the separate implementation in
binary64 interval arithmetic with exact integer convolutions ($\ge 0.02921$ at $M = 144{,}000$ and $\ge 0.04587$ at $M = 288{,}000$). The
three enclose different conservative quantities: the first bounds the couplings of $h_2$ over fixed blocks (\S\ref{sec:certificates}). At
$M = 216{,}000$ the exact first-order certificate gives $B_1 \ge 1.306391$, $B_2 \le -1.306391$, $T_0(g) \in [-2.524087, -2.523870]$,
$t^* \in [-0.012289, 0.017693]$, $f(1) \le -1.049814$, free values at least $-1.003538$ and extended values at least $-1.019267$; its
margin is $30548429835746437/\allowbreak 1049814788771959394 > 0.02909$, and the lift uses $m = 0.029$.

\subsection{Three small primes, one rough count: $(1/20, 1/5)$}
Here $m^* = 3$, and $4\eta = \alpha'$: four small components have total at least $\alpha'$, so $h_4$ could live only at the single total
$\alpha'$, a null set, and $h_4 \equiv 0$. Moduli with four small primes exceed $x^\alpha$ because $\alpha < 1/5$ strictly. The forced
functions are carried only on vectors with exactly three rough components (the profile $K = \{3\}$), and the bins are $(1/5, 1/4]$,
$(1/4, 1/3]$, $(1/3, 5/12]$, $(5/12, 1/2)$. The certified diagonals satisfy $|B_j| \ge 0.825079$ with alternating signs,
$T_0(g) \in [-1.077245, -1.077243]$, $t^* \in [-0.012088, -0.007984]$, $f(1) \le -1.055341$, the free minimum is at least $-1.014557$ and
the extended minimum at least $-1.011449$. The margin is at least $40784885613599943/\allowbreak 1055341401115063442 > 0.03864$ at $M = 7200$, and the
lift uses $m = 0.038$. The separate implementation certifies the case at $M = 432{,}000$ with margin at least $0.01609$; some of its
extended classes are bounded on the coarser grid $\{n/72{,}000\}$ (\S\ref{ssec:firstorder}).

\subsection{Seven small primes, weighted profile: $(1/30, 1/4)$ and $(1/30, 4/15)$}
Here $m^* = 7$. The profile is weighted, $w_2 = 1$ and $w_3 = -1$, so the diagonal is the weighted one of Lemma~\ref{lem:Beff}. The
weights matter: the two-rough part alone has a minimum of about $0.14$ at $(1/30, 1/4)$, while the weighted diagonal is at least
$0.8704$. The bins of the largest rough component are $(\alpha', 1/3]$, $(1/3, 5/12]$, $(5/12, 1/2)$ in both cases.
\begin{itemize}
\item At $(1/30, 1/4)$, $8\eta > \alpha'$, so there is no level $8$. The certificate at $M = 7680$ gives $|B_j| \ge 0.8704$ at every
  level, $T_0(g) \in [-0.883325, -0.883323]$, $t^* \in [-0.009130, 0.015907]$, $f(1) \le -1.02811366$, free values at least
  $-1.01440047$ and extended values at least $-1.01192797$. The margin is
  \[
  2742639303632839/205622732434150043 > 0.013338,
  \]
  and the lift uses $m = 0.013$.
\item At $(1/30, 4/15)$, $8\eta = \alpha'$: level $8$ is a null level, $h_8 \equiv 0$, and moduli with eight small primes exceed $x^\alpha$
  only because $\alpha < 4/15$ strictly. The certificate at $M = 23{,}040$ gives $|B_j| \ge 0.5669$ at every level, with signs
  $(-1)^j$, $T_0(g) \in [-0.556040, -0.556039]$, $t^* \in [0.013941, 0.033589]$, $f(1) \le -1.02099183$, free values at least
  $-1.01477745$ and extended values at least $-1.01553199$; the extended class $(0, 1)$ binds. The margin is
  \[
  363989972040679/68066122248838481 > 0.005347,
  \]
  and the lift uses $m = 0.005$. On $\sigma \ge 1/5$ the three-rough part of the diagonal vanishes, and the remaining two-rough part
  satisfies $|B_j| \ge 1.277$. On the whole forcing range the certificate gives the uniform lower bound $|B_j| \ge 0.5669$; this is an
  enclosure, not a claim that the value is attained. The lift uses this separation from zero to choose $\eps$ small enough that the
  masked diagonals remain nonzero.
\end{itemize}
In both cases the free bound is the superset bound of \S\ref{sec:certificates}, labelled $(5,2,1)$. At $(1/30, 1/4)$ no vector of that
class carries $h$ (its small totals lie in $[1/3, 1/2)$), so the bound is conservative; the floating-point candidate for the actual
minimum is about $-1.0120$ (not certified). At $(1/30, 4/15)$ the bound equals that of the realisable class $(5,2,3)$.

\section{Parity forces primes from \texorpdfstring{$\nu = 0.116$}{nu = 0.116}}\label{sec:converse}
This section proves Theorem~\ref{thm:B}. We work with Ford and Maynard's parameters $P = (1/2, 0, \nu)$, except in
Lemma~\ref{lem:arith715} and in the derivation of \eqref{eq:Ag-divisors}, which allow general parameters $P = (\gamma, \theta, \nu)$;
the objects below are taken for the parameters in use. We use their notation: $|z|$ and $\dim z$ for the sum and the number of
components of a vector $z$, and $z_A$ for its subvector indexed by $A \subseteq [\dim z]$ \cite[Definitions~4.1 and~4.2]{FM};
$[k] = \{1, \dots, k\}$ and $\Omega(n)$ \cite[\S5.1]{FM};
$R = R(P)$ for the fundamental region and $C(R)$ for the set of coagulations of vectors of $R$ \cite[Definitions~4.3 and~4.5]{FM};
$v(n)$ and $v(m; n)$ for the vectors of the numbers $\log p/\log n$ over the prime factors $p$ of $n$, respectively of $m$, counted
with multiplicity and in increasing order \cite[Definition~5.1]{FM}; $P^-(n)$ and $P^+(n)$ for the smallest and the largest prime
factor of $n$, with $P^-(1) = \infty$ and $P^+(1) = 1$ \cite[\S5.1]{FM}; $\mathcal P$ for the set of primes in $(x/2, x]$ and
$n \sim x$ for $x/2 < n \le x$ \cite[\S7]{FM}; $\mathcal H(P)=\{z\in C(R(P)):\dim z\ge2,\ z_i\ge\nu\text{ for all }i\}$;
$G_1$ for the set of admissible weight vectors \cite[(7.1)]{FM}; ``admissible $g$'' for a function in their class of weight
functions supported on $G_1$ \cite[Definition~7.2]{FM}; $\mathcal N = \{x/2 < n \le x : n \text{ composite},\ v(n) \in C(R)\}$ \cite[(7.12)]{FM}; and, for $g$ on $G_1$, the
ordinary-divisor weight $A_g(n)$ of \cite[(7.13)--(7.14)]{FM} and the vector convolution $V_g = 1 \star g$ \cite[Definition~7.1]{FM}.
Numbered items cited from \cite{FM} carry Ford and Maynard's numbering; Lemma~\ref{lem:arith715},
Proposition~\ref{prop:sieve-parity} and Lemma~\ref{lem:par-star} are this paper's.

On squarefree $n\in\mathcal N$ with $P^-(n)\ge n^\nu$, the ordinary-divisor
weight $A_g(n)$ agrees with $V_g(v(n))$. On non-squarefree $n$ the weights
can differ, because ordinary divisors are counted once while the vector
convolution counts subvectors by index. For example, take
$P=(1/2,0,\nu)$ with $0<\nu<1/4$ and an admissible $g$ with
$g(\emptyset)=1$ and $g((1/2))=-1/2$; its support forces it to vanish on
vectors of sum $1$. If $x/2<p^2\le x$, then $p^2\in\mathcal N$ and
$P^-(p^2)>(p^2)^\nu$, but $A_g(p^2)=1+g((1/2))=1/2$, whereas
$V_g((1/2,1/2))=1+2g((1/2))=0$. Ford and Maynard identify the
ordinary-divisor weight with the corresponding vector convolution in
the second sentence after \cite[(7.14)]{FM}, beginning ``The above definition
of $H$ is equivalent'', and, with a roughness indicator, in
\cite[Lemma~7.18(a)]{FM} and the final sentence of the proof of part~(a).
The same counting issue occurs in the expansion over $J\subseteq[k]$
at the start of the proof of \cite[Proposition~7.22]{FM}, there for
$n\notin\mathcal P\cup\mathcal N$. For our application we need \cite[(7.15)]{FM} for the ordinary-divisor
weight, which is how it is stated; its printed proof needs
corrections, one of them at repeated prime factors, and
Lemma~\ref{lem:arith715} gives the argument in full. It follows the steps of the proofs of \cite[Lemma~7.21 and Proposition~7.22]{FM}, the latter with their parameters
$\sigma = \nu$ and $\lambda(d) = \mu(d)$.

\begin{lemma}\label{lem:arith715}
Let $(\gamma, \theta, \nu)$ satisfy Ford and Maynard's standing conditions \cite[(6.1)]{FM} with $\gamma \ge 1/2$ and
$\nu \le 1 - \gamma$, let $g$ be admissible, and let $A_g(n) = \sum_{d \mid n} G(d; n)$ be the weight of
\cite[(7.13)--(7.14)]{FM}. Let $A \ge 1$ and $\varpi \ge 1$. If $B$ is large enough in terms of
$A, \varpi, \gamma, \theta, \nu$ and $g$, and $(w_n)$ satisfies (w), (I) and (II), then
$\sum_{n \in \mathcal P \cup \mathcal N} w_n A_g(n) \ll_{g, A} x(\log x)^{-A}$.
\end{lemma}

\begin{proof}
All constants may depend on $\gamma, \theta, \nu$ and $g$, and $x$ is taken large in terms of these and of the logarithmic exponents
below. For $d \le x^\gamma$ put
\[
\Delta_d = \sup_{\text{interval } I}\, \Bigl| \sum_{\substack{dm \sim x \\ m \in I}} w_{dm} \Bigr|,
\]
so that (I) gives $\sum_{d \le x^\gamma} \tau(d)^{C} \Delta_d \le x(\log x)^{-B}$ for every $C \le B$. For a bounded function $h$ on
vectors, write $A_h(n) = \sum_{d \mid n} G_h(d; n)$, with $G_h$ defined as $G$ in \cite[(7.13)]{FM} with $h$ in place of $g$.

\emph{Boundary pieces.} Let $h$ be bounded and supported on vectors of a fixed dimension $j \ge 1$ that lie on a proper affine
hyperplane $c_1 t_1 + \dots + c_j t_j = c_0$, $(c_1, \dots, c_j) \ne 0$. A term of $A_h(n)$ comes from $d = m_1 m_2 \mid n$,
$d \le n^\gamma$, with $m_2 = p_1 \cdots p_j$, $p_i \ge n^\nu$, and $\sum_i c_i \log p_i = c_0 \log n$. If $c_0 \ne 0$, then
$m_2$ determines $n$, so for each $d \le x^\gamma$ at most $\tau(d)$ integers $n \sim x$ receive a term from $d$, and each $|w_n|$
is at most $\Delta_d$ (take $I$ to be the single cofactor). Hence $\sum_{n \sim x} |w_n A_h(n)| \ll \sum_{d \le x^\gamma} \tau(d) \Delta_d$.
If $c_0 = 0$, let $\mathcal D$ be the set of $m_2 \le x^\gamma$ whose $j$ prime factors are at least $P_0 = (x/2)^\nu$ and satisfy
$\sum_i c_i \log p_i = 0$. Choosing $i$ with $c_i \ne 0$, the other $j - 1$ primes determine $p_i$, so
$\sum_{m_2 \in \mathcal D} 1/m_2 \ll P_0^{-1} (\log x)^{j-1}$. With $S_d = \#\{m_2 \mid d : m_2 \in \mathcal D\}$ and
$\rho(n) = \sum_{d \mid n,\, d \le x^\gamma} S_d$ we have $|A_h(n)| \ll \rho(n)$,
\[
\sum_{n \sim x} \rho(n) \le x \sum_{d \le x^\gamma} \frac{S_d}{d} \ll x^{1 - \nu} (\log x)^{j}, \qquad
\Bigl| \sum_{n \sim x} \rho(n) w_n \Bigr| \le \sum_{d \le x^\gamma} \tau(d) \Delta_d,
\]
and, since $w_n \ge -x^{\nu/10}$ by (w), $\sum_{n \sim x} |w_n| \rho(n) \le |\sum_n \rho(n) w_n| + 2x^{\nu/10} \sum_n \rho(n)$. In both cases
$\sum_{n \sim x} |w_n A_h(n)| \ll x(\log x)^{-B} + x^{1 - 9\nu/10} (\log x)^{j}$, and the bound holds for the sum over any set of $n$.

\emph{Reduction to Lipschitz pieces.} Write the restriction of $g$ to ordered vectors as the finite sum of functions $g_a$ on polytopes $Q_a$ given by its definition, and
work with each summand separately. In ambient dimension $j \ge 1$, intersect $Q_a$ with $\{t_i \ge \nu,\ \sum_i t_i \le \gamma\}$, and
call the intersection $P_a$. This does not change any contributing term of $A_{g_a}$. If $P_a$ is full-dimensional, the bounded first
derivatives of $g_a$ on its interior give a bounded Lipschitz function there, which extends continuously to its closure. Restrict this
extension to $P_a$. Its difference from $g_a \mathbf 1_{P_a}$ is supported on the boundary of $P_a$, which is contained in a finite union of proper affine
hyperplanes. If $P_a$ is not full-dimensional, including when it is a point in $\mathbb R^j$ with $j \ge 1$, the whole piece is supported
on a proper affine hyperplane. The boundary estimate treats all these differences in absolute value, over any set of integers. Keep
the value $g(\emptyset)$ separately. By linearity it therefore suffices to handle a bounded Lipschitz function $\tilde g$ on a convex
polytope $\mathcal G$, multiplied by its indicator, and the term at $\emptyset$.

\emph{The full sum.} By linearity fix one Lipschitz piece and fix $m_1, m_2$ with $m_1 m_2 \le x^\gamma$. Write $m_2 = q_1 \cdots q_j$
with prime factors counted with multiplicity; for $m_2 = 1$ this is the empty list. The conditions $m_1 m_2 \le n^\gamma$,
$P^+(m_1) < n^\nu \le P^-(m_2)$ and $v(m_2; n) \in \mathcal G$ restrict $n \sim x$ to an interval, since
\[
v(m_2; n) = (\log q_1, \dots, \log q_j)/\log n
\]
moves along a ray. On this interval the Lipschitz bound gives $|\tilde g(v(m_2; t)) - \tilde g(v(m_2; t'))| \ll |t - t'|/(x \log x)$.
Its total variation, including the bounded endpoint jumps when extended by zero, is therefore $O(1)$. Partial summation within the
interval and (I) give
\[
\sum_{x/2 < n \le x} w_n A_{\tilde g \mathbf 1_{\mathcal G}}(n) \ll \sum_{d \le x^\gamma} \tau(d) \Delta_d \le x(\log x)^{-B}
\]
for each reduced Lipschitz piece $(\tilde g, \mathcal G)$, and likewise for the term at $\emptyset$. This is the Type I argument of \cite[Lemma~7.21]{FM}. It remains to bound their sum over
$n \notin \mathcal P \cup \mathcal N$.

\emph{The complementary sum: factorisation and polytopes.} Write uniquely
\[
n = a p_1 \cdots p_k, \qquad P^+(a) < n^\nu \le p_1 \le \dots \le p_k, \qquad 0 \le k \le 1/\nu.
\]
This is the factorisation of \cite[(7.13)]{FM}. Let $\mathcal U_1, \dots, \mathcal U_{J_0}$ be the complement polytopes
constructed below, in positive ambient dimension, for small vectors with positive coordinates less than $\nu$, including the empty vector. For $n \sim x$ with $\Omega(n) \ge 2$, the
condition $v(n) \notin C(R)$ is equivalent to $k = 0$ or $v(p_1 \cdots p_k; n) \in \bigcup_j \mathcal U_j$. For $k = 0$, all coordinates
of $v(n)$, and hence of every fragmentation of $v(n)$, are less than $\nu$; no such fragmentation lies in $R$
\cite[Lemma~5.6(i)]{FM}, so $v(n) \notin C(R)$. For $k \ge 1$, use the form verified below with the
small vector $v(a; n)$. In particular, if $t \in \mathcal U_j$ and $q$ is any vector, possibly empty, of positive coordinates less
than $\nu$ with $|q| = 1 - |t|$, then $(t, q) \notin C(R)$.
We use \cite[Lemma~5.8]{FM} only for small vectors $y$ whose coordinates are positive and less than $\sigma = \nu$, possibly
$y = \emptyset$, and we check this form directly, following its proof. As there, $(y, x) \in C(R)$ if and only if $x$ is a
coagulation of a vector $z$ of bounded dimension with positive coordinates and $(y, z) \in R$. If $y \ne \emptyset$, then for each
$J \subseteq [\dim z]$ the sums $|z_J| + y_1 + \dots + y_i$ $(0 \le i \le \dim y)$ increase from $|z_J|$ to $|z_J| + |y|$ in steps
less than $\nu$; using $y_1 < \nu$ when $J = \emptyset$, and $\theta + \nu < 1$ when $J = [\dim z]$, it follows that $(y, z) \in R$
if and only if $|y| + |z| = 1$, $z \in (0, 1 - \gamma)^{\dim z}$, and $|z_J| > \theta + \nu$ or $|z_J| < \theta - |y|$ for every
$J \subseteq [\dim z]$, a condition on $|y|$ alone. If $y = \emptyset$, the same holds with $J$ restricted to
$\emptyset \ne J \ne [\dim z]$, since the empty and the full subsum are not proper. With $\mathcal Q_\ell(\mathcal J)$ as in the proof
of \cite[Lemma~5.8]{FM}, define $\mathcal Q^0_\ell(\mathcal J)$ in the same way using only the proper nonempty subsets $J$ of
$[\ell]$. For $1 \le k \le \lfloor 1/\nu \rfloor$ and $k \le \ell \le k + \lfloor 2/(1-\gamma) \rfloor$, fix an ordered partition
$\pi = (I_1, \dots, I_k)$ of $[\ell]$ into nonempty parts and write $T_\pi(z) = (|z_{I_1}|, \dots, |z_{I_k}|)$. Each of the sets
\[
T_\pi(\mathcal Q_\ell(\mathcal J)) \cap [\nu, 1]^k \cap \{|x| < 1\}, \qquad
T_\pi(\mathcal Q^0_\ell(\mathcal J)) \cap [\nu, 1]^k \cap \{|x| = 1\}
\]
is a convex polytope with boundedly many constraints, each strict or not: $T_\pi$ is linear, and eliminating the
coordinates of $z$ (Fourier--Motzkin elimination, which applies to strict and non-strict inequalities alike) describes the image
by boundedly many such constraints, as at the end of the proof of \cite[Lemma~5.8]{FM}. Take their union over the finitely many choices of $\ell$, $\mathcal J$ and $\pi$.
Its intersection with $\{|x| = 1 - |y|\}$ is exactly the set of $x$ with $x_i \ge \nu$ and $(y, x) \in C(R)$: the first family
applies when $y \ne \emptyset$, and the second when $y = \emptyset$. For each $k$, subdivide the complement of this union in
$[\nu, 1]^k \cap \{|x| \le 1\}$ into disjoint convex polytopes. These are the $\mathcal U_j$. The number of pieces and of their
defining constraints is bounded in terms of the fixed parameters.

We split the sum according to the polytope, to the set
$\mathcal W = \{i : p_i = p_{i+1}\}$, and to the term of $A_g$: if $J$ runs over the subsets of $[k]$ that meet each maximal
block of equal primes in an initial segment, then $J \mapsto \prod_{j \in J} p_j$ is a bijection onto the divisors of
$p_1 \cdots p_k$, and
\[
A_g(n) = \sum_{u \mid a} \sum_{J} \mathbf 1\bigl(u \textstyle\prod_{j \in J} p_j \le n^\gamma\bigr)\, \mu(u)\,
g\bigl(v(\textstyle\prod_{j \in J} p_j; n)\bigr).
\]
There are $O(1)$ choices of $k$, $\mathcal W$, $J$ and a piece $(\tilde g, \mathcal G)$; the term at $\emptyset$ is the piece
$\mathcal G = \{\emptyset\}$, $\tilde g \equiv g(\emptyset)$, which occurs only with $J = \emptyset$, and a piece in $\mathbb R^j$ with
$j \ge 1$ occurs only with $|J| = j$. For $k \ge 1$ and each such choice,
let $\mathcal T'$ be the intersection of the selected complement polytope with $\{\nu \le t_1 \le \dots \le t_k\}$, with $t_i = t_{i+1}$ $(i \in \mathcal W)$ and
$t_i < t_{i+1}$ $(i \notin \mathcal W)$, and with $\{t : t_J \in \mathcal G\}$. It is a convex polytope with boundedly many
constraints, each strict or not, and it keeps the property just stated. For each $u \mid a$ write $v = a/u$, so that $a = uv$. For $k \ge 2$ the condition $\Omega(n) \ge 2$
is automatic; for $k \le 1$ it is $uv > 1$, which we keep. For $k = 0$ there is one empty equality pattern, $J = \emptyset$, and the
factor $g(\emptyset)$ is constant; no $\mathcal T'$ condition is imposed.

In the reductions below, fixed bounds for the separate coefficient functions are absorbed into the implied constants, so that these
functions may be taken $1$-bounded. When variables are grouped to apply \cite[Lemmas~7.9 and~7.17]{FM}, the coefficient arrays are
bounded by $|w_n| \tau(n)^C$ for a fixed $C$, and are set to zero off $n \sim x$. By (w) and the divisor bound,
\[
|w_n| \tau(n)^C \le x(\log x)^\varpi \tau(n)^C < x^2
\]
for sufficiently large $x$. Thus their coefficient hypotheses hold.

\emph{Prime decomposition ($k \ge 1$).} We apply the box and prime decomposition argument of \cite[Lemma~7.14]{FM} to the tuples
with $P^+(uv) < n^\nu \le p_1$, taking the first logarithmic box interval for $u$ and $v$ closed at zero, to include unit factors.
The argument needs only the following: for fixed $(u, v)$ the
conditions define a convex region in the coordinates $\log p_i/\log x$; $p_i \ge n^\nu > (x/2)^\nu$ gives the lower bound used
there; within each box the Lipschitz bound for $\tilde g$ applies, since $\mathcal T' \subseteq \{t : t_J \in \mathcal G\}$, and, as
$n > x/2$, each $\log p_i/\log n$ varies over a box by at most a constant times its side, also with the first interval closed at zero;
the factorisation of $n$ is unique, so the error of the box approximation is
$O((\log x)^{-D} \sum_n |w_n| \tau(n))$ with a fixed $D \ge A + \varpi + 2$, taking $B$ sufficiently large after $D$ is chosen; and
\cite[Lemma~7.12]{FM} applies to these regions, including the faces given by $\mathcal W$; with the first box interval closed at zero, the box condition for $u$ or $v$ is a
one-sided bound $u \le x^c$ or $v \le x^c$, which \cite[Lemma~7.9]{FM} removes as in the proof of \cite[Lemma~7.13]{FM}. From here on $\ell = 6\lceil 1/(1-\gamma)\rceil$, as in \cite[Lemma~7.12]{FM}.
In applying the prime decomposition here and in \S\ref{ssec:large-nu}, we make the following cutoff explicit. In the proof of \cite[Lemma~7.12]{FM} (in the notation of that proof), retain
$f_{h,j}^{r_h-1}\le x$ when separating the identity $d_{h,j}=f_{h,j}^{r_h-1}$.
This cutoff is automatic before separation, since $d_{h,j}\mid n\le x$, and is absorbed into the bounded coefficient of $f_{h,j}$ afterwards.
On its support the compared quantities $d_{h,j}$ and $f_{h,j}^{r_h-1}\pm\tfrac12$ lie in $[1/2,x+1/2]$, and their distance is at least $1/2$.
Off its support, use the constant functions $1/2$ and $3/2$ in place of $f_{h,j}^{r_h-1}-1/2$ and $f_{h,j}^{r_h-1}+1/2$, respectively; the coefficient there is zero.
The coefficient arrays there are sums over the remaining variables, so they are at most $\max_{n\le x}\tau_K(n)\sum_n|w_n|\tau(n)<x^2$ for a fixed $K$ and large $x$, by (w) and the divisor bound.
Thus the hypotheses of \cite[Lemma~7.9]{FM} hold uniformly in $r_h$, and the logarithmic losses and errors in the prime decomposition are unchanged.
The argument reduces the estimate, at the cost of a fixed power of $\log x$ and an error $O(x(\log x)^{-A-1})$, to sums over
$n = u v m_1 \cdots m_k \sim x$ with $m_h = d_{h,1} \cdots d_{h,\ell}$, $d_{h,j} < n/x^\gamma$, bounded coefficients depending on
one $d_{h,j}$ each, the coefficient $\mu(u) u^{it} v^{it'}$ for real $t, t'$, and the conditions
\[
\tilde y = \bigl(\log m_h/\log n\bigr)_{h \le k} \in \mathcal T', \qquad P^+(uv) < n^\nu, \qquad u \textstyle\prod_{h \in J} m_h \le n^\gamma.
\]
For $k = 0$ we skip this step: the sum is already a sum over $n = uv$ with the coefficient $\mu(u)$.

\emph{Splitting the small part.} Take $L = x^{\nu/3}$; for large $x$, $2 \le L \le (x/2)^{\nu/2}$. We apply the smooth
splitting of \cite[Lemma~7.17]{FM} in the form with $P^+(d) < (dm)^\nu$ in the input and $d_j < (dm)^\nu$ for every block in the
output. For this form of the smooth split, a composite canonical block $d_j$ satisfies $d_j \le L P^-(d_j) \le L d_j^{1/2}$, so
$d_j \le L^2 \le (x/2)^\nu < (dm)^\nu$, while for a prime block the two conditions coincide. By \cite[Lemma~7.16]{FM}, $\mu(u) u^{it}$
and $v^{it'}$ are splittable with respect to $L$. Applying this form to $u$ and then to $v$ gives, up to a fixed power of $\log x$
and $O(x^{-80})$, sums with $u = u_1 \cdots u_s$, $v = v_1 \cdots v_r$, $r, s \le 3/\nu + 2$, a bounded coefficient on each block,
and
\[
u_i, v_j < n^\nu, \qquad u_i > x^{\nu/3}\ (i < s), \qquad v_j > x^{\nu/3}\ (j < r), \qquad u_s, v_r \le x^{\nu/3}.
\]
Let $\mathcal I$ be the indicator of the coarse conditions
\[
u_i > x^{\nu/3}\ (i < s), \qquad v_j > x^{\nu/3}\ (j < r), \qquad u_s, v_r \le x^{\nu/3}, \qquad m_h > (x/2)^\nu\ (h \le k).
\]
The last conditions follow from $\tilde y_h \ge \nu$. Retain $u_i < n^\nu$ for $i < s$ and $v_j < n^\nu$ for $j < r$ as separate summation
conditions. The corresponding bounds for $u_s, v_r$ follow from their coarse upper bounds and $n > x/2$, for large $x$.

\emph{A Type II factor.} Form $z$ by taking $\log b/\log n$ for every entry $b$ of the indexed list
\[
(u_1, \dots, u_s, v_1, \dots, v_r, (d_{h,j})_{h,j}),
\]
omitting entries equal to $1$. Equal entries at different indices are retained.
The coordinates of $z$ are positive, sum to $1$, and are less than $1 - \gamma$, since $u_i, v_j < n^\nu \le n^{1-\gamma}$ and
$d_{h,j} < n/x^\gamma \le n^{1-\gamma}$. Let $q$ be the vector of $\log u_i/\log n$ and $\log v_j/\log n$ for those $u_i, v_j > 1$.
Its coordinates are less than $\nu$ and $|q| = 1 - |\tilde y|$. If $k \ge 1$ and $z \in R$, joining the $d$-coordinates belonging to each
$m_h$ gives $(\tilde y, q) \in C(R)$, contrary to the property of $\mathcal T'$. Hence, for $k \ge 1$, $z \notin R$, so it has a nonempty
proper subsum in $[\theta, \theta + \nu]$. If $k = 0$, every
coordinate of $z$ is less than $\nu$; adding coordinates until the sum reaches $\theta$ (or taking one coordinate if $\theta = 0$)
gives a positive subsum in $[\theta, \theta + \nu]$, proper since $\theta + \nu < 1$. In both cases the subsum lies in
\[
\mathcal K_n^* = \Bigl( \theta \frac{\log(x/2)}{\log n},\ (\theta + \nu) \frac{\log x}{\log n} \Bigr],
\]
because $n > x/2$ when $\theta > 0$, the subsum is positive when $\theta = 0$, and $n \le x$. Label all blocks, units included, as
$n_1, \dots, n_K$, where $n_i = u_i$ for $1 \le i \le s$, $n_{s+j} = v_j$ for $1 \le j \le r$, followed by the $d_{h,j}$
in lexicographic order; thus $K = k\ell + r + s$. For nonempty $E \subseteq [K]$, $\sum_{e \in E} \log n_e/\log n \in \mathcal K_n^*$ is
equivalent to $(x/2)^\theta < \prod_{e \in E} n_e \le x^{\theta + \nu}$, the range of (II), and this excludes products of units.
By inclusion--exclusion over the nonempty subsets of $[K]$ it suffices to treat sums with these conditions for every $E$ in a fixed
nonempty collection $\mathcal E$. We remove each condition $d_{h,j} < n/x^\gamma$, written as
$n/d_{h,j} > \lfloor x^\gamma \rfloor + 1/2$, by \cite[Lemma~7.9]{FM}; the twists it introduces depend on one block each and are
absorbed into the coefficients.

\emph{Removing the polytope conditions.} We treat $uv = 1$ and $uv > 1$ separately. If $uv = 1$, then every $u_i$ and $v_j$ is $1$,
these unit conditions are absorbed into the coefficients, $\mathcal I$ forces $r = s = 1$, and $k \ge 2$, since for $k \le 1$ we
kept $uv > 1$. On both branches we keep every constraint of $\mathcal T'$, the cutoff $u \prod_{h \in J} m_h \le n^\gamma$, and the strict
bounds $u_i < n^\nu$ $(i < s)$ and $v_j < n^\nu$ $(j < r)$ as separate conditions to be removed by \cite[Lemma~7.11]{FM}. Its designated blocks are the sets of variables whose products are the $m_h$, and the single
variables $u_i$ $(i < s)$ and $v_j$ $(j < r)$; on $\mathcal I$ each has product at least $x^{\nu/3}$, as that lemma requires with the
$\nu$ of (w). At least one exists, since $k = 0$ and $r = s = 1$ would give $n \le x^{2\nu/3}$. Each condition is a monomial
inequality $n_1^{c_1} \cdots n_K^{c_K} \le 1$ or $< 1$ with equal nonzero exponents on some designated block, as follows. For
$i < s$, the condition $u_i < n^\nu$ is $n_i^{1-\nu} \prod_{e \ne i} n_e^{-\nu} < 1$, with the designated singleton $\{i\}$; the same
argument applies to each $v_j$ with $j < r$ using its own index. The
cutoff has exponent $1 - \gamma$ on the variables of $u$ and of $m_h$ $(h \in J)$ and $-\gamma$ on the others, and every block is
wholly of one kind. A linear constraint $\sum_h e_h \tilde y_h \le e_0$ (or $< e_0$) of $\mathcal T'$ reads
$(uv)^{-e_0} \prod_h m_h^{e_h - e_0} \le 1$ (or $< 1$); if $e_h \ne e_0$ for some $h$, the block of $m_h$ serves. If $e_h = e_0$ for
every $h$, the constraint is a condition on $|\tilde y|$ alone, and $|\tilde y| = 1$ when $uv = 1$, $|\tilde y| < 1$ when $uv > 1$, so on each branch
it either always holds, and is dropped, or never holds, and the summation piece is empty. The constraints from $\mathcal W$ have
$e_0 = 0$ and nonzero exponents on the blocks of $m_i$ and $m_{i+1}$; an equality is written as two weak inequalities. After a
bounded positive rescaling the exponents lie in $[-D', -1] \cup \{0\} \cup [1, D']$ for a fixed $D'$. We apply \cite[Lemma~7.11]{FM} with $\phi_{\mathbf n}$
equal to the product of the coefficients, $\mathcal I$, the branch condition and the conditions indexed by $\mathcal E$; both sums
it produces have the same form, and its error term is $O(x^{1 - \nu/20})$. The block conditions
$\prod_{e \in \mathcal M} n_e \ge x^{\nu/3}$, one for each designated block $\mathcal M$, that remain in those sums are implied by $\mathcal I$, which is part of
$\phi_{\mathbf n}$, and are dropped.

\emph{Type II.} Every condition in $\mathcal I$ now compares an integer product $\Pi$ with a fixed threshold $\Xi$. Write a strict lower
condition as $\Pi > \lfloor \Xi \rfloor + 1/2$ and a weak upper condition as $\Pi \le \lfloor \Xi \rfloor + 1/2$. Apply \cite[Lemma~7.9]{FM}
to these conditions and, on the second branch, to $uv > 1$, written as $u_1 \cdots u_s v_1 \cdots v_r > 3/2$. The unit indicators on the
first branch remain in the separate coefficients. If $[K] \in \mathcal E$, the whole summation piece is empty for large $x$, since
$n > x/2 > x^{\theta + \nu}$, and is discarded. Otherwise every member of $\mathcal E$ is proper. Choose one $E \in \mathcal E$ and remove
the interval conditions indexed by the other members of $\mathcal E$ using the same half-integer thresholds. The gaps are at least
$1/2$ and both compared quantities lie in $[1/2, 2x]$, as \cite[Lemma~7.9]{FM} requires, and all twists factor into
one-variable coefficients. The remaining sum is
\[
\sum_{\substack{n' n'' \sim x \\ (x/2)^\theta < n' \le x^{\theta + \nu}}} Y_1(n') Y_2(n'') w_{n' n''},
\]
where $Y_1$ and $Y_2$ sum the coefficients over the factorisations of $n'$ into the blocks of $E$ and of $n''$ into the others, so
that $|Y_1(n')| \le \tau(n')^K$ and $|Y_2(n'')| \le \tau(n'')^K$. By (II) it is at most $x(\log x)^{-B}$ once $B \ge K$. All losses
were fixed powers of $\log x$ and power savings, so for $B$ large in terms of $A$ and $\varpi$ the complementary sum is $O(x(\log x)^{-A})$.
Subtracting the complementary sum from the full sum, and restoring the boundary pieces by their absolute-value estimate, proves the
lemma for the original $g$.
\end{proof}

We use Lemma~\ref{lem:arith715} for $A_g$ and, separately for the vector weight $V_g$, condition (b.2) as in the proof of \cite[Lemma~7.20]{FM};
Proposition~\ref{prop:sieve-parity} imposes an arithmetic sign condition on non-squarefree $n \in \mathcal N$ with $P^-(n) \ge n^\nu$ outside an
exceptional set with negligible absolute $w$-mass.

For any parameters $P = (\gamma, \theta, \nu)$, let $g$ be admissible and $n \in \mathcal N$. As in the proof of \cite[Lemma~7.18(a)]{FM},
the cutoff $d \le n^\gamma$ in $A_g(n)$ can be dropped. Indeed, let $d = m_1 m_2 \mid n$ with $P^+(m_1) < n^\nu \le P^-(m_2)$ and
$g(v(m_2; n)) \ne 0$, so that $v(m_2; n) \in G_1$. Since $m_1 m_2 \mid n$, the vector $(v(m_2; n), v(m_1; n))$ is a subvector of a
rearrangement of $v(n) \in C(R)$, and $C(R)$ is closed under rearrangement, because the parts of a coagulation may be listed in any
order; the coordinates of $v(m_1; n)$ are less than $\nu$. So the definitions of $\psi$ and $G_1$ in \cite[(7.1)]{FM} give
$|v(m_1; n)| \le \psi(v(m_2; n)) \le \gamma - |v(m_2; n)|$, that is, $d \le n^\gamma$. The divisors of $n$ are the products
$m_1 m_2$ of a divisor $m_1$ of $n$ with $P^+(m_1) < n^\nu$ and a divisor $m_2$ of $n$ with $P^-(m_2) \ge n^\nu$, each obtained
once, so $A_g(n) = \sum_{m_1} \mu(m_1) \sum_{m_2} g(v(m_2; n))$. The first sum is $\mathbf 1_{P^-(n) \ge n^\nu}$, and when it is $1$
every divisor of $n$ is an $m_2$. Hence
\[
A_g(n) = \mathbf 1_{P^-(n) \ge n^\nu} \sum_{m \mid n} g(v(m; n)) \qquad (n \in \mathcal N), \tag{$\ast$}\label{eq:Ag-divisors}
\]
the sum running over the ordinary divisors $m$ of $n$. In particular, $A_g(n) = 0$ for $n \in \mathcal N$ with $P^-(n) < n^\nu$, and
$A_g(n) = V_g(v(n))$ for squarefree $n \in \mathcal N$ with $P^-(n) \ge n^\nu$, whose divisors correspond to the subvectors of $v(n)$.

\subsection{A sieve bound with one parity term}
\begin{proposition}\label{prop:sieve-parity}
Let $P = (1/2, 0, \nu)$ with $R(P)$ nonempty, and let $g$ be admissible, extended by zero outside $G_1$, with $g(\emptyset) = 1$, and
such that its restriction to ordered vectors is a finite sum of functions each supported on a convex polytope and Lipschitz continuous
on it. For $c < 1$ put $\Phi(x) = V_g(x) + c\,(-1)^{\dim x}$. Let
$\mathcal N_r = \{n \in \mathcal N : P^-(n) \ge n^\nu\}$. Assume, in addition to Ford and Maynard's hypotheses, parity balance on the primes
and $\mathcal N_r$: $\bigl|\sum_{n \in \mathcal P \cup \mathcal N_r} \mu(n) w_n\bigr| \le x(\log x)^{-B}$. Suppose that $\Phi \le 0$ on
$\mathcal H(P)$, and that $A_g(n) \le 0$ on non-squarefree $n \in \mathcal N_r$ apart from an exceptional set $E_x$ such that
$\sum_{n \in E_x} |w_n| \le 2x(\log x)^{-B}$ for every pair in Ford and Maynard's class at exponent $B$ and every large $x$. Then
$C^-(1/2, 0, \nu)$, taken over the class with the parity condition on $\mathcal P \cup \mathcal N_r$ adjoined, satisfies
\[
C^- \;\ge\; 1 + \frac{1}{1 - c} \sum_{k \ge 2} \int_{\mathcal H(P) \cap \{x_1 \le \dots \le x_k\}} \frac{\Phi(x)}{x_1 \cdots x_k}\, dx .
\]
\end{proposition}

\begin{proof}
Put $F(n) = A_g(n) + c\,\mu(n)\mathbf 1_{P^-(n) \ge n^\nu}$. A vector of $R(P)$ has components in $(0, 1/2)$ and sum $1$, so it has at
least three components, each a proper subsum and hence greater than $\nu$; thus $\nu < 1/3$, and in particular
$\nu \le 1/2 = 1 - \gamma$, so Lemma~\ref{lem:arith715} applies. Together with the parity hypothesis it gives
$\sum_{\mathcal P \cup \mathcal N} w_n F(n) \ll_A x/\log^A x$ once $B \ge A$ is large enough. On primes $F = 1 - c$; on squarefree
$n \in \mathcal N_r$, $F = \Phi(v(n)) \le 0$, by \eqref{eq:Ag-divisors} and the hypothesis on $\Phi$; on non-squarefree
$n \in \mathcal N_r$, $F = A_g(n)$, which is $\le 0$ off $E_x$; and $F = 0$ on $\mathcal N \setminus \mathcal N_r$, where $A_g = 0$
by \eqref{eq:Ag-divisors}. On $\mathcal N_r$ we have $\Omega(n) \le 1/\nu$, so $|A_g(n)| \le \|g\|_\infty 2^{1/\nu}$ by
\eqref{eq:Ag-divisors}, and $F$ and $\Phi(v(n))$ are bounded there. Since $a_n \ge 0$, and the terms from $E_x$ are
$O(x(\log x)^{-B})$ by the hypothesis on $E_x$,
$(1 - c)\sum_p w_p \ge \sum_{n \in \mathcal N_r \setminus E_x} b_n F(n) - O_A(x/\log^A x)$.

The last sum is $(\sum_p b_p)$ times the sum of integrals in the statement, with error $O_g((\sum_p b_p)/B)$. Here $\mathcal N_r$ is the set of $n \sim x$ with
$P^-(n) \ge n^\nu$ and $v(n) \in \mathcal H(P)$, and $\mathcal H(P) \cap \mathbb R^k$ is the set of $x$ with $|x| = 1$ and every
$x_i \in (\nu, 1 - 2\nu) \cup (2\nu, 1 - \nu)$ \cite[Lemma~8.4]{FM}. So its ordered vectors form a finite disjoint union of convex
polytopes inside $C(R) \cap \{\nu \le x_1 \le \dots \le x_k\}$, where Ford and Maynard's condition (b.2) applies. For
$J \subseteq [k]$ and one of the functions of the hypothesis on $g$, Lipschitz on a convex polytope $\mathcal G$, the ordered $x$ of
one of these polytopes with $x_J \in \mathcal G$ form a convex set, on which that function of $x_J$ is Lipschitz. Applying (b.2) on
each such set, as in the proof of \cite[Lemma~7.20]{FM}, and summing over $J$ and the functions gives the part from
$V_g(v(n)) = \sum_{J \subseteq [k]} g(v(n)_J)$, with error $O_g((\sum_p b_p)/B)$; (b.2) with $f = 1$ on the same polytopes gives the
part from $c\,(-1)^k$. The faces with repeated coordinates are convex sets of projection measure zero, so (b.2) with $f = 1$, and
$b_n \ge 0$, bound their $b$-mass by $O_g((\sum_p b_p)/B)$. As $F$ and $\Phi(v(n))$ are bounded on $\mathcal N_r$, replacing $F(n)$
by $\Phi(v(n))$ at the non-squarefree $n \in \mathcal N_r$, including those in $E_x$, changes the sum by $O_g((\sum_p b_p)/B)$.
Finally, by (b.1) the error $O_A(x/\log^A x)$ is $o(\sum_p b_p)$ for $A > \varpi$; then use Ford and Maynard's quantifiers with $B$
arbitrarily large, as in the proof of \cite[Theorem~7.3]{FM}.
\end{proof}

\begin{lemma}\label{lem:par-star}
Let $P = (1/2, 0, \nu)$ with $0 < \nu < 1/3$. If $B$ is large enough in terms of $A$, $\varpi$ and $\nu$, then (w), (I) and (II) imply
$\sum_{n \notin \mathcal P \cup \mathcal N} \mu(n) w_n \ll x(\log x)^{-A}$. Hence global parity balance $(\mathrm{Par})$ at a large enough
logarithmic exponent implies parity balance on $\mathcal P \cup \mathcal N$ at any prescribed exponent.
\end{lemma}

\begin{proof}
Only squarefree integers contribute to the sum. First consider those
with $P^-(n)\le n^\nu$, retaining the boundary because the components
of $C(R)$ are strictly greater than $\nu$. Writing $n=pm$ with $p$ the
least prime factor, their contribution is
\[
-\sum_{\substack{pm\sim x,\ p\le x^\nu\ {\rm prime}\\
       P^-(m)>p,\ p^{(1-\nu)/\nu}\le m}}\mu(m)w_{pm}.
\]
Apply \cite[Lemma~7.10]{FM}, with designated block $\{m\}$ (on the sum $m > x^{1-\nu}/2 \ge x^{\nu/3}$), to the
monomial inequality $p^{(1-\nu)/\nu} m^{-1} \le 1$ and
\cite[Lemma~7.9]{FM} to $P^-(m)>p$, using the gap between an integer and
$p+1/2$ (as $m>1$ on the sum, the value $P^-(1)=\infty$ does not enter). The resulting separated sums are covered by (II).
Both parts of (w) supply the error bounds in those lemmas; the bounded
losses of logarithmic powers are absorbed by choosing $B$ sufficiently
large. The other squarefree composite $n$ have $P^-(n)>n^\nu$, so every
component of $v(n)$ lies in $(\nu,1-\nu)$. For $\nu\le1/4$ every such $n$ lies
in $\mathcal N$ by \cite[Lemma~8.4]{FM} (at $\nu=1/4$ a component $1/2$ cannot
occur in a squarefree composite), so this exhausts the contributing complement
of $\mathcal P\cup\mathcal N$.

If $1/4<\nu<1/3$, such an $n$ has two or three prime factors, since $4\nu>1$.
With three, each component is less than $1-2\nu$, as the other two exceed $\nu$,
so $n\in\mathcal N$; with two, $v(n)=(\beta,1-\beta)$ with
$\beta<1/2<2\nu$, which lies in $\mathcal H(P)$ if and only if
$\beta<1-2\nu$ \cite[Lemma~8.4]{FM}. So the remaining integers are semiprimes
$qr$, with $q<r$ and $q\ge(qr)^{1-2\nu}$. Let $q$ run over primes in
$[(x/2)^{1-2\nu},\sqrt x]$. For each $q$, the conditions
$qm\sim x$, $m>q$ and $m\le q^{2\nu/(1-2\nu)}$ are interval
conditions, so (I) bounds the sum over all such $m$. Subtract its
composite cofactors, written uniquely as $m=pr$ with
$p=P^-(m)$, $r\ge2$ and $P^-(r)\ge p$; here $p\le m^{1/2}\le (qm)^\nu\le x^\nu$ (as $r\ge p$), since $m\le q^{2\nu/(1-2\nu)}$ says
$m\le (qm)^{2\nu}$, and we keep $p\le x^\nu$ as a condition on $p$ alone.
\cite[Lemmas~7.10--7.11]{FM}, with designated block $\{q\}$ ($q \ge (x/2)^{1-2\nu} > x^{\nu/3}$; in the second condition the exponent $-2\nu/(1-2\nu)$ of $q$ is at most $-1$,
since $\nu > 1/4$), separate $q<pr$ and
$pr\le q^{2\nu/(1-2\nu)}$, and \cite[Lemma~7.9]{FM} separates
$P^-(r)\ge p$, using $p-1/2$ (here $r\ge2$, and the sum over $q$ is kept in the coefficient). After grouping $e=qr$, these are
(II) sums in $p,e$: since every such $q$ exceeds $x^{1/3}$ for
sufficiently large $x$, each $e\le x$ has at most two possible prime
divisors $q$, so the grouped coefficients are bounded. The resulting
logarithmic and power-saving errors are $O_A(x/\log^A x)$ for large
enough $B$. Subtraction leaves exactly the required semiprime sum.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:B}(a)}
Take $c = -1/2$, and let $g = h\,\mathbf 1_{G_1}$, where $h(\emptyset) = 1$, $h(y) = -1/2$ for $\dim y \in \{1, 2\}$ with
$|y| \le 1/2$, and $h = 0$ otherwise. Every component of a vector of $C(R)$
exceeds $\nu$ (see below), so $\psi \equiv 0$ and $G_1$ consists of the subvectors of vectors of $C(R)$ with sum at most $1/2$. For
$\nu < 1/4$ this gives $G_1 \cap \mathbb R^1 = \{(y) : \nu < y \le 1/2\}$, so that the single-component weight is $-1/2$ on
$(\nu, 1/2]$, closed at $1/2$, and
$G_1 \cap \mathbb R^2 = \{(y_1, y_2) : y_1, y_2 > \nu,\ y_1 + y_2 \le 1/2\}$: for $\nu < y < 1/2$ and for such $(y_1, y_2)$, the vectors $(y, (1 - y)/2, (1 - y)/2)$,
$(1/4, 1/4, 1/4, 1/4)$, which has the coagulation $(1/2, 1/2)$, and $(y_1, y_2, s, s)$ with $s = (1 - y_1 - y_2)/2$ lie
in $R$, since their components lie in $(\nu, 1/2)$ and sum to $1$, so that no proper subsum lies in $[0, \nu]$. For $1/4 \le \nu < 1/3$,
the composite vectors of $C(R)$ are the triples with all components in $(\nu, 1 - 2\nu)$ and the pairs $(\beta, 1 - \beta)$ with
$\nu < \beta < 1 - 2\nu$ \cite[Lemma~8.4]{FM}; a two-component subvector of such a triple has sum greater than $2\nu \ge 1/2$, and
the larger component of such a pair exceeds $2\nu \ge 1/2$, so $G_1 = \{\emptyset\} \cup \{(y) : \nu < y < 1 - 2\nu\}$. In each case $g$, on ordered vectors, is constant on finitely many convex
polytopes, so it is admissible and satisfies the Lipschitz hypothesis of Proposition~\ref{prop:sieve-parity}. Then
$\Phi = 1 - N_1/2 - N_2/2 - (-1)^k/2$ on a $k$-dimensional vector, where $N_1$ and $N_2$ count its subvectors of dimension $1$ and $2$ with sum
at most $1/2$, and $N_1 \ge k - 1$. Hence:
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
vector & $\Phi$ \\
\midrule
$k = 2$, unequal components & $0$ \\
$E = (1/2, 1/2)$, in $\mathcal H$ when $\nu < 1/4$ & $-1/2$ \\
$k = 3$, no component equal to $1/2$ & $0$ \\
$k = 3$, one component equal to $1/2$ & $-1/2$ \\
$k \ge 4$ & $\le 1 - 3/2 + 1/2 = 0$ \\
\bottomrule
\end{tabular}
\end{center}
So $\Phi \le 0$ on $\mathcal H(P)$. On non-squarefree $n \in \mathcal N_r$ with $\nu < 1/4$, $A_g(n) = 1 - (D_1(n) + D_2(n))/2$, where $D_1$
counts the distinct prime divisors up to $\sqrt n$ and $D_2$ the divisors $d \le \sqrt n$ with $\Omega(d) = 2$, squares included; this is
$\le 0$ except at prime squares and cubes, where it equals $1/2$. Indeed, if $\Omega(n) \ge 4$, the two least prime factors $p \le p'$ of
$n$, counted with multiplicity, satisfy $p \le n^{1/4}$ and $pp' \le n^{1/2}$, so $D_1(n), D_2(n) \ge 1$; if $n = p^2 q$ with primes
$p \ne q$, then $D_1(n) = 2$ unless $p \le n^{1/4}$, and in that case $p$ and $p^2$ are counted. Prime squares and cubes form the exceptional set: (I), applied with the modulus $p$ and the one-point
cofactor interval $\{p^{r-1}\}$, gives $\sum_{x/2 < p^r \le x} |w_{p^r}| \le x(\log x)^{-B}$ for $r = 2, 3$. (For $\nu \ge 1/4$, the only non-squarefree members of $\mathcal N$ are $p^2 q$ with $p \ne q$, where $A_g = 0$, and $p^3$, where
$A_g = 1/2$; see the description of $C(R)$ and $G_1$ above, and the proof of part~(b) below for these values of $A_g$, which also
hold at $\nu = 1/4$.)

In dimensions $4, 5, 6, 7, 8$, $\Phi$ is bounded below by $-3$, $-6$, $-10$, $-25/2$ and $-35/2$. In dimensions $5$ to $8$ this holds everywhere,
since $N_1 \le k$ and $N_2 \le \binom k2$; in dimension $4$ it holds off the hyperplanes $x_i + x_j = 1/2$, which have projection
measure zero (on them it can fail: $\Phi(1/4, 1/4, 1/4, 1/4) = -9/2$). In dimensions $2$ and $3$, $\Phi$
vanishes almost everywhere. Every vector of $\mathcal H(P) \cap \mathbb R^k$ has its components in $(\nu, 1 - \nu)$ \cite[Lemma~8.4]{FM}, and integration over
ordered vectors is $1/k!$ times integration over all orderings, so the integral of $1/(x_1 \cdots x_k)$ over the ordered vectors of
$\mathcal H(P) \cap \mathbb R^k$ is at most $I_k(\nu)$.
For $P = (1/2, 0, \nu)$, $\mathcal N_r = \mathcal N$: a vector of $R(1/2, 0, \nu)$ has no proper subsum in $[0, \nu]$, so every
component of a vector of $C(R)$ with at least two components exceeds $\nu$, and hence $P^-(n) > n^\nu$ for every $n \in \mathcal N$.
Ford and Maynard's class shrinks as $B$ grows. Given $\varpi$ and a constant below the right-hand side of
Proposition~\ref{prop:sieve-parity}, let $B'$ be an exponent that the proposition supplies, and take $B \ge B' + 1$ so large in
terms of $B'$, $\varpi$ and $\nu$ that Lemma~\ref{lem:par-star} applies with $A = B' + 1$. Since $\mathcal N_r = \mathcal N$, a pair
of the class at exponent $B$ that satisfies $(\mathrm{Par})$ then has
$\bigl|\sum_{n \in \mathcal P \cup \mathcal N_r} \mu(n) w_n\bigr| \le x(\log x)^{-B} + O(x(\log x)^{-B'-1}) \le x(\log x)^{-B'}$
for large $x$, so it lies in the class of Proposition~\ref{prop:sieve-parity} at exponent $B'$; the bound on $E_x$ holds at every
exponent, by (I) as above. Hence, for $1/9 \le \nu < 1/3$,
\[
C^-(1/2, 0, \nu \mid \mathrm{Par}) \ge 1 - 2I_4(\nu) - 4I_5(\nu) - \tfrac{20}{3} I_6(\nu) - \tfrac{25}{3} I_7(\nu) - \tfrac{35}{3} I_8(\nu),
\]
with $I_k$ as in Theorem~\ref{thm:B} ($I_k = 0$ once $k\nu \ge 1$, so dimensions $9$ and up do not occur, and $I_8 = 0$ for $\nu \ge 1/8$).

\subsection{The numbers}
Each $I_k(\nu)$ is non-increasing in $\nu$: as $\nu$ increases the domain of integration shrinks, and the integrand is positive and does not depend on
$\nu$. A separately written program, from the audit of this theorem, encloses the
$I_k(\nu)$ in exact integer arithmetic: $[0, 1]$ is cut into $N$ cells of length $1/N$, the density $\mathbf 1_{\nu < x < 1 - \nu}/x$ is
bounded almost everywhere on each cell from below and above by integers at scale $10^{18}$, the convolutions are formed as exact integer polynomial
products and divided by $k$ with outward rounding, the results are enclosed cell by cell with the support below $k\nu$ removed, and
$I_k(\nu)$ is enclosed at $1$. The program and its outputs are in the supplement's \texttt{thmB/} directory.
With $N = 16000$ at $\nu = 3/20$ and $N = 9800$ at $\nu = 1/7$ this gives
\begin{gather*}
C^-(1/2, 0, 3/20 \mid \mathrm{Par}) \ge \tfrac{132606075869165383}{187500000000000000} > 0.7072324046, \\
C^-(1/2, 0, 1/7 \mid \mathrm{Par}) \ge \tfrac{232429204005956881}{375000000000000000} > 0.6198112106,
\end{gather*}
and with $N = 8000$ at $\nu = 1/8$ it gives the lower bound
$\tfrac{144641353317676797}{500000000000000000} > 0.2892827066$ there, with $I_7(1/8) \le 9.15 \cdot 10^{-7}$. Below $\nu = 1/8$ the term
$I_8$ enters. A copy of the program that adds it to the bound, with its enclosure arithmetic unchanged, gives with $N = 32000$ at
$\nu = 0.116$ the lower bound $\tfrac{26309423794885631}{750000000000000000} > 0.0350792317$ there, with $I_8(0.116) \le 8.49 \cdot 10^{-10}$; with the term $I_8$ set to zero, the copy reproduces the stored exact outputs at $3/20$, $1/7$ and
$1/8$ byte for byte. By monotonicity the bound is positive on the whole range $0.116 \le \nu < 1/3$, at least $0.0350$ throughout, at
least $0.2892$ for $\nu \ge 1/8$, at least $0.6198$ for $\nu \ge 1/7$ and at least $0.7072$ for
$\nu \ge 3/20$. A floating-point integral recurrence, computed in the same audit, gives the underlying values $0.70749$ at $3/20$ and
$0.62035$ at $1/7$; the same recurrence with the term $I_8$, run with the copy after the audit, gives $0.03551$ at $0.116$. This proves
Theorem~\ref{thm:B}(a). \qed

\subsection{Proof of Theorem~\ref{thm:B}(b)}
Let $1/4 < \nu < 1/3$. As in the proof of part~(a), the composite vectors of $C(R)$ are the triples with all components in $(\nu, 1 - 2\nu)$, and the pairs $(\beta, 1 - \beta)$ with $\nu < \beta < 1 - 2\nu$ \cite[Lemma~8.4]{FM}; moreover $\psi \equiv 0$ and
$G_1 = \{\emptyset\} \cup \{(y) : \nu < y < 1 - 2\nu\}$. Take $g(\emptyset) = 1$, $g((y)) = -1/2$ for the one-component vectors of $G_1$,
and $c = -1/2$. On squarefree $n \in \mathcal P \cup \mathcal N$ we have $A_g(n) - \mu(n)/2 = 1 - N_1(n)/2 - \mu(n)/2$, where $N_1(n)$
counts the prime factors $p$ of $n$ with $(\log p/\log n) \in G_1$; for a prime, a pair and a triple, $(N_1, \mu) = (0, -1), (1, 1), (3, -1)$, so
this is $\tfrac32 \mathbf 1_{\mathcal P}(n)$. The only non-squarefree members of $\mathcal N$ are $p^2 q$ with $p \ne q$ and $p^3$. Their
ordinary divisors $m$ with $v(m; n) \in G_1$ are $1, p, q$ and $1, p$ respectively, so $A_g(p^2 q) = 0$ and $A_g(p^3) = 1/2$, and $\mu = 0$ at both.
Lemma~\ref{lem:arith715}, together with $(\mathrm{Par})$ and Lemma~\ref{lem:par-star},
gives $\sum_{n \in \mathcal P \cup \mathcal N} w_n (A_g(n) - \mu(n)/2) \ll_A x(\log x)^{-A}$, that is,
\[
\tfrac32 \sum_{x/2 < p \le x} w_p + \tfrac12 \sum_{x/2 < p^3 \le x} w_{p^3} \ll_A x(\log x)^{-A}.
\]
The sum over cubes is $O(x(\log x)^{-B})$ by (I), applied with intervals that isolate the cofactor $p^2$, as in part~(a). Hence
$\sum_{x/2 < p \le x} (a_p - b_p) \ll_A x(\log x)^{-A}$ once $B$ is large enough, which is the first assertion of part~(b). Since $\sum_p b_p \ge x(\log x)^{-\varpi}$ by (b.1), taking
$A > \varpi$ gives $C^-(1/2, 0, \nu \mid \mathrm{Par}) \ge 1$. The pair $a_n = b_n = 1$ on $(x/2, x]$ has $w = 0$, so it satisfies
(w), (I), (II) and $(\mathrm{Par})$, and (b.1) and (b.2) hold for it by \cite[Lemma~4.6]{FM} with $q = 1$, $y = x/2$
(\S\ref{sec:setting}); as $\sum_p a_p = \sum_p b_p$ for it, $C^-(1/2, 0, \nu \mid \mathrm{Par}) \le 1$. \qed

\subsection{The remaining range}\label{ssec:large-nu}
Let $1/3 \le \nu \le 1$. We show directly that (w), (I) and (II), with $\gamma = 1/2$ and $\theta = 0$, imply
$\sum_{x/2 < p \le x} w_p \ll_A x(\log x)^{-A}$ when $B$ is sufficiently large. For $x/2 \le t \le x$, put
\[
\Pi(t) = \sum_{x/2 < p \le t} w_p \frac{\log p}{\log x}.
\]
Apply \cite[Lemma~7.12]{FM} with $k = 1$ (its $\ell = 6\lceil 1/(1-\gamma)\rceil$ is $12$, as $\gamma = 1/2$), with
$\psi_{u,v} = \mathbf 1_{u = v = 1}$ and $\mathcal T_{1,1} = [\log(x/2)/\log x, \log t/\log x]$; the other regions may be empty, and
the sum of that lemma is then $\Pi(t)$. Its hypotheses are (w) and (I), with $B$
sufficiently large, and the indicated region is convex. Its implied constant depends only on $k$ and the fixed parameters, not on the region, so it gives, uniformly in $t$,
\[
|\Pi(t)| \ll (\log x)^{12} \sup_{|\beta_i| \le 1} |S_{\boldsymbol\beta}(t)| + x(\log x)^{-B+1}, \qquad
S_{\boldsymbol\beta}(t) = \sum_{\substack{x/2 < n = d_1 \cdots d_{12} \le t\\ d_i < n/\sqrt x\ (1 \le i \le 12)}} w_n \prod_{i=1}^{12} \beta_i(d_i).
\]
Every tuple in this sum has at least three factors greater than $1$. Indeed, the factors greater than $1$ have product $n > 1$ and are
each less than $n/\sqrt x < n$, so there are at least two of them; if there were exactly two, we would have
$n < (n/\sqrt x)^2 = n \cdot n/x \le n$, a contradiction. The least factor greater than $1$ is therefore at
most $n^{1/3} \le x^\nu$. Partition the tuples by the first index $j$ for which $1 < d_j \le x^\nu$. For $i < j$, the conditions
$d_i = 1$ or $d_i > x^\nu$ depend on one variable only and are absorbed into its coefficient.

For each $j$, remove the conditions $d_i < n/\sqrt x$ and $n \le t$ using \cite[Lemma~7.9]{FM}. Write them as
\[
\frac{n}{d_i} > \lfloor \sqrt x \rfloor + \frac12, \qquad n < \lfloor t \rfloor + \frac12.
\]
The compared quantities are positive, are bounded by $2x$, and have gaps at least $1/2$. For the condition on $d_i$, the two variables of that
lemma are $n/d_i$, the product of the other eleven factors, and $d_i$, with the threshold as a constant function; for the last
condition one may group the variables by their total product and use a dummy second variable equal to $1$. Constant unimodular
factors of the twists are taken out of the absolute value. The grouped coefficient arrays have absolute value
at most $|w_n| \tau(n)^C < x^2$ for a fixed $C$ and large $x$, by (w) and the divisor bound. Thus all the hypotheses of
\cite[Lemma~7.9]{FM} hold. Its twists, $(n/d_i)^{it_i}$ and $n^{it_0}$, factor into one-variable coefficients of unchanged absolute
value. After these thirteen separations, at a cost $O((\log x)^{13})$ and a negligible error, the sums have the form
\[
\sum_{\substack{x/2 < mr \le x\\ 1 < m \le x^\nu}} \xi(m) \kappa(r) w_{mr}, \qquad |\xi(m)| \le 1, \quad |\kappa(r)| \le \tau(r)^{12},
\]
where $m = d_j$ and $\kappa(r)$ sums over the ordered factorisations of $r$ into the other eleven factors, so that
$|\kappa(r)|$ is at most their number $\tau_{11}(r) \le \tau(r)^{10}$ \cite[Lemma~7.7]{FM}. Condition (II) bounds each
sum by $x(\log x)^{-B}$ for $B \ge 12$. Consequently $\sup_t |\Pi(t)| \ll_A x(\log x)^{-A}$ once $B \ge A + 26$ is also large enough
for the preceding lemmas. Partial summation with the bounded function $\log x/\log t$, whose total variation on $[x/2, x]$ is
bounded, gives $\sum_{x/2 < p \le x} w_p \ll_A x(\log x)^{-A}$. Taking $A > \varpi$ and using (b.1), we get
$C^-(1/2, 0, \nu) \ge 1$ for $1/3 \le \nu \le 1$, and adjoining $(\Hoo_\alpha)$ can only increase $C^-$ (\S\ref{sec:setting}). For
$0.116 \le \nu < 1/3$, part~(a) applies, since $(\Hoo_\alpha)$ implies $(\mathrm{Par})$. This proves the final assertion of
Theorem~\ref{thm:B}. \qed

\section{Limits of the construction}\label{sec:limits}

The certified cases stop at $4/15$ for a computational reason. Past $1/3$ the family \eqref{eq:free} meets a structural obstruction, and
we conjecture that it cannot pass $1/3$; how close to $1/3$ it can get is not known. In floating-point experiments the obstruction
appears to belong to the family rather than to the problem: on three of the four grids we could compute, a discretised version of the
problem with fully free data (Type~I rows up to and including level $1/2$, values at most $4$ times the baseline; see below) gets
past $1/3$, while for richer data that see the largest small component and $\eta \le 1/36$ the values at the least level computed
at or past $1/3$ on each grid lie within $0.05$ of $-1$ (below it on two of the four grids under both boundary conventions
tested, with the other two unresolved under the tested conventions and boxes), and at the next grid point between $-0.96$ and $-0.78$. We keep the proved, measured and conjectural parts apart.

\subsection*{The next case}
An uncertified numerical candidate occurs at the natural next case, $(\eta, \alpha') = (1/36, 17/60)$, which has $m^* = 10$ forced
levels: with the profile $w_2 = 1$, $w_3 = -2$, constants designed on a grid of step $1/1800$ and checked on grids of step $1/1440$ and
$1/2160$, after re-forcing the functions and adjusting two class constants to impose $T_0 = 0$, give a positive numerical
margin $1 - \min f / f(1)$ of a few hundredths (between $0.03$ and $0.05$ at the two resolutions; floating point, from one design code, not
independently recomputed; the supplement holds the constants but not the design code or its evaluation logs). We do not claim this case. With the second-order engine of \S\ref{sec:certificates}
as it stands, a certificate is out of reach at affordable cost, for two reasons. First, affected one-step couplings (the terms $C_{j,1}$
of \eqref{eq:row}) have a first-order enclosure loss when a threshold window straddles the jump of the rough kernel at $\alpha'$; at
fixed block width this loss is not removed by increasing $M$, and increasing the number of blocks reduces it in the measured runs. A
control run at $(1/30, 4/15)$ shows no comparable loss. The likely reason, which we have not proved, is that such cells occur only when
$2\alpha' - 1/2 > \eta$, while at $(1/30, 4/15)$, $2\alpha' - 1/2 = \eta$ exactly. Second, the widths produced by the second-order
engine compound down the forcing chain, by a measured factor of about $3$ per level from level $6$ to level $1$: at $M = 3600$ the width
of $h_1$ is about $3.6$, against a margin of a few hundredths. Between $M = 3600$ and $5400$ the widths at levels $3$ to $5$ shrank
approximately as $M^{-1.5}$; assuming a quadratic rate would be optimistic, and we do not supply a cost projection. The measurements
suggest treating the jump exactly and reducing the propagated enclosure widths; they do not establish that these changes are
necessary or sufficient. The certified cases currently end at $4/15$.

\subsection*{The obstruction past $1/3$}
The construction of \S\ref{sec:construction} adds to Ford and Maynard's class constants one forced function $h_j$ for each number $j$ of
small components, a function of their total size. We conjecture that such constructions cannot pass twisted level $1/3$
(Conjecture~\ref{conj:wall} below). The proved part is the following.

\begin{lemma}[Rows that the forced functions cannot reach]\label{rem:dead}
Let $1/3 \le \alpha' < 1/2$, and let $s$ be a tuple of small components with total $\sigma \in [1 - 2\alpha', \alpha']$, an interval
that is nonempty exactly when $\alpha' \ge 1/3$.
\begin{enumerate}
\item[(a)] Every free vector that contains the components of $s$ has at most one rough component, and its small total exceeds $1/2$.
\item[(b)] Let $g$ be a bounded function on free vectors that vanishes on those with small total greater than $1/2$. Then the extension of
  $g$ by (6.3) vanishes at every vector that contains the components of $s$, and so $T_t(g)(s) = 0$.
\end{enumerate}
In particular, for free data \eqref{eq:free} the functions $h_j$ do not enter the twisted rows $T_t(f)(s)$ at these tuples: only the class
constants do.
\end{lemma}

\begin{proof}
(a) Let $u$ be a free vector that contains the components of $s$, and let $z$ consist of its other components. They total
$1 - \sigma \in [1 - \alpha', 2\alpha']$, and each lies in $[\eta, 1/2)$, so each is small or rough. Two rough components of $z$ would
total more than $2\alpha' \ge 1 - \sigma$, so $z$ has at most one. If $z$ had no small component, it would be a single rough component
of size $1 - \sigma \ge 1 - \alpha' > 1/2$, which is impossible. So the small total of $u$ is $1$ if $z$ has no rough component, and
$1 - r > 1/2$ if it has one, $r$.

(b) By (a), $g$ vanishes at every free vector that contains the components of $s$. A vector that contains them and is not free is not
$E$, whose components are $1/2 > \alpha'$, so it has exactly one large component $a$. Relation (6.3) expresses its value through the
free values at the vectors obtained by fragmenting $a$ into components below $1/2$. Each of these is a free vector that still contains
the components of $s$, so the extension of $g$ vanishes there as well. The functional $T_t(\cdot)(s)$ integrates the values at the
vectors $(s, z)$, all of which contain the components of $s$, so $T_t(g)(s) = 0$. For the last statement, apply (b) to the forced part
$\mathbf 1[1 \le j \le m^*,\ \tau \le \alpha']\, w_k h_j(\tau)$ of \eqref{eq:free}, which vanishes when $\tau > \alpha'$, and use the
linearity of the extension and of $T_t$.
\end{proof}

The class constants enter these rows through smoothing kernels, so for the free data \eqref{eq:free} the rows of Lemma~\ref{rem:dead}
are linear conditions on the finitely many constants alone, one for each $\sigma$ in an interval. (In the grid programmes below,
the rows at $\sigma = 1 - 2\alpha'$ also contain the added function of their own label, through the closure node with two rough
components equal to $\alpha'$; see the README.) The rest of this section reports floating-point experiments. Except for the rigorous certificates named below, every value in it is
a floating-point solution of a finite linear programme: evidence, not proof. In the experiments on families, the programme minimises
$f(1)$ over the class constants and the added functions, tabulated on a grid of step $1/N$, subject to the twisted rows and to
$f \ge -1$ at every generated non-prime grid point, including the closure-labelled free nodes and the extended points described
in the README, except at $E$ read as a rough component plus a large one (there is no upper positivity condition). The problem itself restricts the data
only through $f \ge -1$ and boundedness, so each programme carries an explicit box, which we state and vary: the class constants lie in
$[-1, U]$ and the added functions are bounded by $C$ in absolute value. For $\alpha' \ge 1/3$, allowing the constants of the classes
whose free vectors all carry added data to go down to $-L < -1$ adds nothing to the family itself. Adding a constant $\delta_j$ to $c[j, 2, b]$
for every bin $b$ and subtracting $\delta_j$ from the added function of level $j$ leaves $f$ unchanged at every free vector, and the same holds for
the classes with one rough component. So that box gives no more than the box with $U + L - 1$ and $C + L - 1$ in place of $U$ and $C$.
On the grid this fails at least at the nodes where the one rough component equals $1/2$ and at the $G_j$ columns that the README
lists as omitted, which carry quadrature weight but no added variable; for $c[j, 2, b]$ the exchange is exact on the grids we
checked ($\alpha' = 24/72$ and $25/72$). We therefore bound every constant below by $-1$. Unless stated otherwise, the family
programmes below use $U = 4$, with $C = 50$ for the richer families. All the families below have free data of the form
\begin{equation}\label{eq:freeM}
f(u) = c[j, k, b] + \mathbf 1[\tau \le \alpha']\, H_j(\tau, \mathfrak m) + \mathbf 1[k = 1]\, G_j(\tau, \mathfrak m),
\end{equation}
with $j$, $k$, $b$ and $\tau$ as in \eqref{eq:free} and $\mathfrak m$ the largest small component: the forced family \eqref{eq:free} with
$w_k = 1$ is the case where $H_j$ does not depend on $\mathfrak m$ and $G_j = 0$, and the family with $G_j$ the case where neither
depends on $\mathfrak m$. The values are tabulated at the grid points $i/N$, and every integral in the rows and in (6.3) is a composite trapezoid sum over
the grid points of its closed range, so that a component equal to $\alpha'$ counts half as small and half as rough, and a component
equal to $1/2$ half as rough and half as large. The kernels of (6.3) are evaluated at the endpoint $a = 1/2$ of the large component
by their limits from above, for the class constants and the added functions alike, so that each programme depends on the data only
through the values of $f$ at the grid points. The remaining grid conventions of these programmes (closure points, the vector $E$, and
the added functions they leave out) are listed in the supplement's experiments README, under ``Conventions of the family
programmes''. Coefficients of absolute value below $10^{-9}$
are deleted from the matrices; on the resulting matrices the rows of Lemma~\ref{rem:dead} have right-hand-side tolerance $10^{-9}$, and
the other twisted rows are equalities. Accepted solves have status Optimal, equality residuals, positivity violations and box
violations at most $10^{-7}$, and residuals of the rows of Lemma~\ref{rem:dead} at most $10^{-9} + 10^{-10}$. A value below $-1$ is
quoted as a numerical prime-free candidate only if it passes these checks; on the matrices before the deletion, the residuals of the retained twisted rows and the generated positivity violations are at most $5 \cdot 10^{-6}$ in every
retained-row case quoted. In the explicitly stated comparison without the rows of Lemma~\ref{rem:dead}, those rows are exempt from the
residual requirement. In every solution quoted, $f \ge -1 - 10^{-9}$ at every free grid point, the end points of the intervals included. Each value comes with a binary64 weak-duality lower bound
for its programme, computed on the matrices before the deletion. A value above $-1$ whose bound is also above $-1$ is numerical evidence that the programme has no candidate.
A separate check in an earlier discretisation of the forced family, on grids of step $1/360$ and $1/720$, agrees with the lemma: at
the points checked, the coefficients of the forced functions in the rows
of Lemma~\ref{rem:dead} are at most $4 \cdot 10^{-16}$, which is binary64 rounding, except within three grid steps of the endpoint
$\sigma = 1 - 2\alpha'$, where the discretisation leaves errors of the order of the grid step.

For the forced family \eqref{eq:free} with the profile $w_k = 1$ at $\eta = 1/36$, on a grid of step $1/72$, with two bins for the
rough component (split at $30/72$ for $\alpha' \le 1/3$ and at $31/72$ past $1/3$) and the forced functions bounded by $10^4$, the best
$f(1)$ is $-0.910$, $-0.778$, $-0.168$ and $-0.004$ at $\alpha' = 23/72$, $1/3$, $25/72$ and $13/36$ for $U = 4$; for
$U = 1000$ each value changes by less than $2 \cdot 10^{-4}$. Without the rows of Lemma~\ref{rem:dead} the values at $25/72$ and
$13/36$ are $-0.949$ and $-0.964$ ($U = 4$). On this grid, retaining those rows raises the objective sharply at the two
tested points past $1/3$; this does not prove a bound for the continuum family. With bins
of one grid step the values at $25/72$ and $13/36$ are $-0.258$ and $-0.186$ for $U = 4$, and $-0.265$ and
$-0.187$ for $U = 1000$: the collapse persists, but its size depends on the bins. On a grid these values depend on the
conventions at the boundaries, which are load-bearing there: the twisted rows include $\sigma = \alpha'$; Type~I enters only through
(6.3), so there is no condition at a modulus of size exactly $x^{1/2}$; the positivity row at $E$ read as a rough component plus a
large one is dropped; and a component equal to $\alpha'$ or $1/2$ is weighted half on each side. $E$ read as two rough
components is the only vector of its class, whose constant enters only $T_0$, with coefficient $1/(2N)$. That constant is bounded
below by $-1$ like every other, and the bound is active at every optimum reported in this section, so the parity row reads
$T_0'x = 1/(2N)$, where $T_0'$ is $T_0$ without that term. Fixing the constant at $0$, so that $T_0'x = 0$, raises the values
by $0.0029$ to $0.0033$ at the five points
we tested ($25/72$ for the forced family, for the family with $G_j$ at two boxes and for the richer family, and $1/3$ for the
richer family; see the README). These boundary conventions can materially affect the finite
programmes. The runs reported here do not bound the change produced by another convention, or the error in locating a continuum
obstruction. Under the stated conventions, the two tested forced-family values past $1/3$ remain far above $-1$.

\begin{conjecture}\label{conj:wall}
Let $0 < \eta < \alpha' < 1/2$, fix finitely many bins, and let $f$ be the extension by (6.3) of free data of the form \eqref{eq:free},
with any profile $(w_k)$, any $m^*$, any class constants and any bounded measurable functions $h_j$ on $[j\eta, \alpha']$. Then there is
no $\alpha \in (1/3, \alpha']$ such that $f$ satisfies \eqref{eq:target} for some $m > 0$, $T_0(f) = 0$, and $T_t(f)(s) = 0$ for every
$t \ge 1$ and every tuple $s$ with $s_i \ge \eta$ and $|s| \le \alpha$.
\end{conjecture}

Theorem~\ref{thm:lift} uses \eqref{eq:target} only at vectors with no subsum equal to $1/2$; the conjecture is stated for the full
form, which is the form the experiments test.

The conjecture rests on Lemma~\ref{rem:dead} and on the experiments above, which cover $\eta = 1/36$, one grid, $\alpha = \alpha'$ at
two points, and the bins stated. The profile is no restriction there: for $\alpha' \ge 1/3$ a free vector with small total at most
$\alpha'$ has exactly two rough components and small total below $1 - 2\alpha'$, so only $w_2$ and the values of $h_j$ on
$[j\eta, 1 - 2\alpha')$ enter. The lemma applies to any bounded added data that vanish on
free vectors with small total above $1/2$, not only to \eqref{eq:free}. It does not apply to data that vary with the small total on
vectors with exactly one rough component $r$, where $\tau = 1 - r > 1/2$: completing a tuple of Lemma~\ref{rem:dead} by one rough
component $r$ leaves small mass $1 - \sigma - r > 0$, so such data can enter those rows when the remaining mass
admits a completion by small components, and then only through smoothing kernels. The class constants $c[j,1,b]$ are data of this
kind, constant on each bin of $r = 1 - \tau$. Since Conjecture~\ref{conj:wall} allows any finite partition into bins, it covers such
data when they are step functions of $\tau$ with finitely many steps, and no others.

Two richer families of this kind were tried, at $\eta = 1/36$ on a grid of step $1/72$ unless stated otherwise. Adding free functions
$G_j(\tau)$ on vectors with exactly one rough component, which still see the small primes only through their number and total size,
gives $-0.272$ at $\alpha' = 25/72$ for $U = 4$, $C = 50$, and $-0.410$ for $U = C = 50$, $200$, $1000$ and $5000$ (these programmes
omit $G_j$ at small total exactly $1/2$ and some additional feasible high-$j$ columns, as specified in the README; these are
restrictions, and the value also depends on the treatment of $E$). As functions of $\tau$ these contain the finite step functions that Conjecture~\ref{conj:wall} covers with finer bins; the
programme treats $G_j$ as values at grid points, a different discretisation from the forced family with bins of one grid step
reported above, which gives $-0.265$ at the same point for $U = 1000$, $0.15$ higher. For such data the
rows of Lemma~\ref{rem:dead} are an integral equation of the first kind, with smoothing kernels; that is consistent with values well above
$-1$, but proves nothing. Free data that also see the largest small component $\mathfrak m$, through functions $H_j(\tau, \mathfrak m)$ for
$\tau \le \alpha'$ and $G_j(\tau, \mathfrak m)$ on vectors with one rough component (on some grids with omitted $G_j$ columns as
above; see the README), were computed at the ten points of Table~\ref{tab:richer}, for $U = 4$ and $C = 50$, and on the grid of
step $1/72$ also for $U = C = 1000$. For $\eta \le 1/36$, at the least level computed at or past $1/3$ on each grid ($1/3$ for
$\eta = 1/36$, $31/90$ for $\eta = 1/45$, $17/48$ for $\eta = 1/48$; no run was made at $1/3$ for the last two), the values lie within
$0.05$ of $-1$: below it, with either treatment of $E$, on the grid of step $1/108$ at $\eta = 1/36$ and at $\eta = 1/45$, and within
$0.003$ of it on the other two grids. At $\eta = 1/48$ the value changes side when $E$'s constant is fixed at $0$. On the grid of
step $1/72$ at $\eta = 1/36$, for $U = 4$, $C = 50$ both displayed values exceed $-1$, but the original weak-duality bound lies below
$-1$; for $U = C = 1000$, fixing $E$'s constant at $0$ changes the value from below $-1$ to above it. At the next grid
point the values lie between $-0.96$ and $-0.78$. By the acceptance rule above, the two values below $-1$ with either treatment of
$E$ are numerical prime-free candidates of this family on their grids. We draw no conclusion from them.

\begin{table}[ht]
\centering\small
\begin{tabular}{cccrrr}
$\eta$ & grid step & $\alpha'$ & best $f(1)$ & weak-duality bound & with $E$'s constant at $0$\\
\hline
$1/36$ & $1/72$ & $1/3$ & $-0.9999986^\dagger$ & $-1.0000349$ & $-0.9970$\\
$1/36$ & $1/72$ & $25/72$ & $-0.9025$ & $-0.9027$ & \\
$1/36$ & $1/108$ & $1/3$ & $-1.0139$ & $-1.0141$ & $-1.0119$\\
$1/36$ & $1/108$ & $37/108$ & $-0.9483$ & $-0.9484$ & \\
$1/45$ & $1/90$ & $31/90$ & $-1.0415$ & $-1.0417$ & $-1.0391$\\
$1/45$ & $1/90$ & $32/90$ & $-0.9578$ & $-0.9580$ & $-0.9555$\\
$1/48$ & $1/96$ & $17/48$ & $-1.0004^\dagger$ & $-1.0006$ & $-0.9981$\\
$1/48$ & $1/96$ & $35/96$ & $-0.7828$ & $-0.7831$ & \\
$1/30$ & $1/90$ & $1/3$ & $-0.8847$ & $-0.8848$ & \\
$1/27$ & $1/108$ & $1/3$ & $-0.7973$ & $-0.7974$ & \\
\end{tabular}
\caption{The family whose free data also see the largest small component, for $U = 4$, $C = 50$ (floating
point; the last column fixes the constant of $E$ read as two rough components at $0$, so that $T_0'x = 0$; values are rounded up
and bounds down). $^\dagger$On the grid of
step $1/96$, the two treatments of $E$ give values on opposite sides of $-1$. On the grid of step $1/72$, for $U = 4$, $C = 50$,
both values are above $-1$, but the original weak-duality bound is below it. At the latter grid point with $U = C = 1000$, the
value is $-1.0000649$, and $-0.9971$ with $E$'s constant at $0$.}
\label{tab:richer}
\end{table}

In a discretised version of the whole problem, every factorisation shape on a grid of step $1/K$ (a partition of $K$ into parts of at
least $\eta K$) carries its own value, subject to the Type~I rows at level $1/2$, with the level closed ($|v| \le K/2$, i.e.\ Type~I at moduli of size exactly $x^{1/2}$;
on a grid these rows include the one that couples the vector $E$ to the other shapes with a part $K/2$, which the family programmes
above do not carry), and the twisted rows up to level $\alpha$, with values
between $0$ and $4$ times the baseline. On three of the four grids we computed, this problem has prime-free solutions past $1/3$; on the fourth, $K = 30$, it has one at $1/3$
and none at the next grid point. At
$\eta = 1/36$ it has one at $\alpha = 13/36$ and none at $14/36$ for $K = 36$, and one at $26/72 = 13/36$ and none at $27/72$ for
$K = 72$; at $\eta = 1/30$ it has one at $1/3$ and none at $11/30$ for $K = 30$, and one at $21/60$ and none at $22/60$ for $K = 60$. Each ``none'' is
stated for Type~I at $|v| \le K/2$ (closed) and values at most $4$ times the baseline; both are load-bearing. For
$K = 36$, with the Type~I level open ($|v| < K/2$) and values at most $4$ times the baseline, the problem has a floating-point
prime-free solution at $14/36$ and a certified ``none'' at $15/36$; for $K = 60$, values up to $100$ times the baseline give one
at $22/60$ (below). These comparisons do not give a uniform grid-step error bound, and the other grids were not recomputed
under either change.
For $K = 36$ and $K = 72$ at $\eta = 1/36$ and $\alpha = 13/36$, prime-free solutions exist exactly: each of these two programmes has a
rational solution whose value at the prime is exactly $0$, certified by separately written checkers in exact
integer and outward-rounded arithmetic, from data that the supplement's scripts regenerate. The other two prime-free solutions, at $\eta = 1/30$, are floating-point solutions with row
residuals below $3 \cdot 10^{-15}$. Each ``none'' carries a rigorous certificate:
a dual solution whose weak-duality bound over all shapes is evaluated in integer arithmetic, with a rigorous allowance for the final
rounding, computed by the programme that found the dual solution; the dual vectors are not included in the supplement and the bound was not recomputed
by separate code. These statements are for values at most $4$ times the baseline: with values up to $100$ times the baseline, at
$\eta = 1/30$ and $K = 60$, the problem has a prime-free solution at $22/60$ as well (floating point, row residuals below
$3 \cdot 10^{-16}$, values up to about $99$ times the baseline). At $(\eta, \alpha) = (1/36, 13/36)$, letting the values depend on the small parts only through their number and total, and
on the other parts only through the number of rough parts, the largest rough part and the large part (a family that contains the grid
analogue of \eqref{eq:free}), raises the least weight on the primes to about $0.83$ times the baseline for $K = 36$ and $0.81$ for
$K = 72$.
Resolving the largest small part as well lowers these to $0.41$ and $0.45$, and resolving the two largest to $0.03$ and $0.096$; with
the three largest the value is exactly zero for both $K = 36$ and $K = 72$, since the exact solutions above take one value per class of
this family. Whether a bounded number of largest small parts
suffices as the grid is refined is open. These grid results are consistent with Conjecture~\ref{conj:wall}, and they
suggest that the obstruction at $1/3$ belongs to the families rather than to the problem; neither is shown.

Conjecture~\ref{conj:wall} concerns this family of constructions. It says nothing about whether Hooley's condition, with Type~I
information at level $1/2$ and a small Type~II range, forces primes at any level not covered by Theorem~\ref{thm:A}; for instance, for
$\nu < 1/30$ that question is open at every $\alpha \in [4/15, 1/2]$; above $1/2$ we take no position (\S\ref{sec:intro}).

\section{Consequences for Goldbach}\label{sec:goldbach}

Let $N$ be a large even integer and $L = \log N$. The Goldbach count is $G(N) = \sum_{m < N} \Lambda(m)\Lambda(N - m)$, and the
conjectured size is $G(N) \sim \mathfrak S(N) N$, where
\[
\mathfrak S(N) = 2C_2 \prod_{p \mid N,\ p > 2} \frac{p - 1}{p - 2}, \qquad C_2 = \prod_{p > 2}\Bigl(1 - \frac{1}{(p - 1)^2}\Bigr).
\]
Read as a sum over $m$, $G(N)$ pairs the von Mangoldt function with the sequence $m \mapsto \Lambda(N - m)$. The constructions of the
previous sections reflect to this setting. We replace $\Lambda(N - m)$ by a nonnegative sequence that agrees with a local model of
$\Lambda(N - m)$ in a list of statistics, but vanishes on all large primes $m$. The listed statistics, with Hooley's twisted condition at the
levels of Theorem~\ref{thm:A}, therefore do not by themselves force a Goldbach-scale count.

\subsection{The local model}
Put $S = \mathfrak S(N)$, $w = \exp(\sqrt L)$ and $P_w = \prod_{p \le w,\ p \nmid 2N} p$, and define, for $1 \le m < N$,
\[
b'_m = K_w\, \mathbf 1_{(m, N) = 1}\, \mathbf 1_{(N - m, P_w) = 1} \prod_{p \mid m,\ p > w} \frac{p - 1}{p - 2},
\qquad K_w = S \prod_{p \le w,\ p \nmid 2N} \frac{p - 1}{p - 2} \sim e^{\gamma}\sqrt L .
\]
This is a presieved Euler model of $\Lambda(N - m)$: its masses in intervals and in residue classes to small moduli are those of
$\Lambda(N - m)$.

\begin{lemma}[Class masses of $b'$]\label{lem:classmass}
Fix $A, C_0 > 0$. Uniformly for intervals $I \subseteq [1, N)$, integers $1 \le q \le L^{C_0}$ and residues $r$,
\[
\sum_{m \in I,\ m \equiv r \bmod q} b'_m = \frac{|I|}{\varphi(q)}\, \mathbf 1_{(N - r, q) = 1} + O_{A, C_0}(N L^{-A}).
\]
\end{lemma}
For $\Lambda(N - m)$ in place of $b'_m$ the same estimate is the Siegel--Walfisz theorem; in the classes with $(N - r, q) > 1$ only
powers of primes dividing $q$ occur, and they contribute $O(L^2)$.

We use upper and lower sieve weights of dimension~$1$ in the form of the fundamental lemma of sieve theory \cite[Lemma~6.3]{IK},
\cite[\S6.5]{FIOpera}. Let $D = \exp(L^{3/4})$. There are real numbers $\lambda_e^\pm$, chosen once from $D$ and $w$, with
$\lambda_1^\pm=1$, $|\lambda_e^\pm|\le1$ and $\lambda_e^\pm=0$ for $e\ge D$,
such that
$\sum_{e\mid n}\lambda_e^-\le\mathbf1_{n=1}\le\sum_{e\mid n}\lambda_e^+$
for every squarefree $n$ whose prime factors are at most $w$, and such that, for large $N$, for every set $\mathcal P$ of primes $p \le w$ and every multiplicative
function $g$ with $0 \le g(p) < 1$ that satisfies the dimension condition $\prod_{y_1 \le p < y_2,\ p \in \mathcal P}(1 - g(p))^{-1} \le
(\log y_2/\log y_1)(1 + K/\log y_1)$ for all $2 \le y_1 < y_2$,
\begin{equation}\label{eq:FL}
\sum_{e \mid P} \lambda^\pm_e\, g(e) = \bigl(1 + O_K(e^{-L^{1/4}})\bigr) \prod_{p \in \mathcal P}\bigl(1 - g(p)\bigr), \qquad
P = \prod_{p \in \mathcal P} p,
\end{equation}
since $\log D/\log w = L^{1/4}$. We use $g(p) = 1/p$, and $g(p) = 1/(p - 1)$ on sets of odd primes; both satisfy the dimension
condition with an absolute $K$. For a product $P$ of primes $p \le w$ put $\theta^\pm_P(n) = \sum_{e \mid (n, P)} \lambda^\pm_e$, so that
$\theta^-_P(n) \le \mathbf 1_{(n, P) = 1} \le \theta^+_P(n)$.

\begin{proof}[Proof of Lemma~\ref{lem:classmass}]
Let $P(w) = \prod_{p \le w} p$. Every prime $p \le w$ with $p \mid 2N$ divides $N$, since $N$ is even, and for such $p$ the conditions
$p \nmid m$ and $p \nmid N - m$ coincide. Hence $\mathbf 1_{(m, N) = 1}\mathbf 1_{(N - m, P_w) = 1} = \mathbf 1_{(N - m, P(w)) = 1}$ unless
$m$ has a prime factor $p \mid N$ with $p > w$. At most $L/\log w = \sqrt L$ primes $p > w$ divide $N$, so at most $\sqrt L\, N/w$
integers $m < N$ are of this kind. Every $m < N$ has at most $\sqrt L$ prime factors $p > w$, so the last product in $b'_m$ is
$1 + O(\sqrt L/w)$. As $K_w \ll \sqrt L$,
\[
\sum_{m \in I,\ m \equiv r \bmod q} b'_m = K_w M + O(NL/w), \qquad
M = \#\{n \in N - I : n \equiv N - r \bmod q,\ (n, P(w)) = 1\}.
\]
Every prime factor of $q$ is at most $L^{C_0} < w$, so $M = 0$ if $(N - r, q) > 1$. Otherwise the condition $(n, P(w)) = 1$ only concerns
the primes $p \le w$ with $p \nmid q$; let $P$ be their product. By the Chinese remainder theorem an interval of length $|I|$ contains
$|I|/(qe) + O(1)$ integers $n \equiv N - r \pmod q$ with $e \mid n$, for every $e \mid P$. So $M$ lies between the two numbers
\[
\frac{|I|}{q} \sum_{e \mid P} \frac{\lambda^\pm_e}{e} + O(D) = \frac{|I|}{q} \prod_{\substack{p \le w\\ p \nmid q}} \Bigl(1 - \frac1p\Bigr)
\bigl(1 + O(e^{-L^{1/4}})\bigr) + O(D),
\]
by \eqref{eq:FL} with $g(p) = 1/p$. The product is $\frac{q}{\varphi(q)} V(w)$, where $V(w) = \prod_{p \le w}(1 - 1/p)$. Since
$2(1 - \frac12) = 1$ and $\bigl(1 - \frac{1}{(p - 1)^2}\bigr)\frac{p - 1}{p - 2}\bigl(1 - \frac1p\bigr) = 1$ for $p > 2$, the factors at the
primes $p \le w$ cancel, and
\[
K_w V(w) = \prod_{p > w}\Bigl(1 - \frac{1}{(p - 1)^2}\Bigr) \prod_{p \mid N,\ p > w} \frac{p - 1}{p - 2} = 1 + O(\sqrt L/w).
\]
Hence $K_w M = \frac{|I|}{\varphi(q)}\mathbf 1_{(N - r, q) = 1} + O(N e^{-L^{1/4}} + \sqrt L\, e^{L^{3/4}})$, and every error term is
$O_A(N L^{-A})$.
\end{proof}

If every prime factor of $m$ exceeds some $y \ge w$, the last product in $b'_m$ is $1 + O(L/(y \log y))$. So on integers without small
prime factors, $b'$ is $K_w(1 + O(L/(y\log y)))$ times the constant baseline $b = 1$ of \S\ref{sec:setting}, times
$\mathbf 1_{(m, N) = 1}$ and a presieve condition on $N - m$ with small moduli. The proof below transfers the estimates of \S\ref{sec:lift} through that presieve.

\subsection{The reflected sequences}
\begin{proposition}\label{prop:G}
Let $(\eta, \alpha')$ be one of the constructions of Table~\ref{tab:goldbach} below. Fix $0 \le \alpha < \alpha'$, $0 < \nu < \eta$ and
$C > 0$. For every large even $N$ there is a sequence $a_m \ge 0$ on $[1, N)$, depending only on the construction, $\alpha$, $\nu$, $C$
and $N$, that has the following properties for all $A, B > 0$. Implied constants depend only on the construction and on $\alpha$, $\nu$,
$A$, $B$ and $C$.
\begin{enumerate}
\item[(G0)] $a_m = 0$ for every prime $m \ge N/L^C$. Moreover, $\sum_m a_m \Lambda(m) \ll S N L^{-C} + N^{1/2} L$.
\item[(G1)] (Type I at the Bombieri--Vinogradov level, with interval maxima)
\[
\sum_{d \le N^{1/2} L^{-C/2}} \tau(d)^{B} \max_{I} \Bigl|\sum_{m \in I,\ d \mid m} (a_m - b'_m)\Bigr| \ll N L^{-A},
\]
the maximum over intervals $I \subseteq [1, N)$.
\item[(G2)] (Type II on small factors) For all real coefficients $\xi_\ell$ and $\kappa_k$,
\[
\sum_{1 < \ell \le N^\nu}\ \sum_{k < N/\ell} \xi_\ell\, \kappa_k\, (a - b')_{\ell k} = 0 .
\]
\item[(G3)] (Hooley's condition at level $\alpha$)
\[
\sum_{q \le N^\alpha} \Bigl|\sum_{m < N,\ q \mid m} \mu(m)(a_m - b'_m)\Bigr| \ll N L^{-A}.
\]
\item[(G4)] (Parity, on every interval) For $f \in \{\mu, \lambda\}$, uniformly in intervals $I \subseteq [1, N)$,
\[
\sum_{m \in I} (a_m - b'_m) f(m) \ll N L^{-A}.
\]
\item[(G5)] (Roughness comparisons) For every $z \le (N/(2L^C))^{\eta}$, the sums in (G4) restricted to the $z$-rough $m$, those all of
whose prime factors are at least $z$, equal the unrestricted ones.
\end{enumerate}
\end{proposition}

For even $N$, $S \ge 2C_2 > 1$, so $N^{1/2} L \le S N L^{-C}$ for large $N$, and (G0) gives $\sum_m a_m \Lambda(m) \ll S N L^{-C}$. This
contradicts, for large $N$, every lower bound of the form $\sum_m a_m \Lambda(m) \ge \eps\, \mathfrak S(N) N$ with fixed $\eps > 0$. Hence no
argument that proves such a lower bound for every nonnegative sequence satisfying (G1)--(G5) relative to $b'$ exists. Since
$\Lambda(N - m)$ satisfies neither (G2) nor (G5) as stated (\S\ref{ssec:goldbach-scope}), the conclusion applies to arguments that use
$\Lambda(N - m)$ only through (G1), (G3) and (G4), through bilinear estimates over factors in $(1, N^\nu]$, measured against $b'$, which
(G2) implies, and through bounds for the sums of (G4) restricted to the $z$-rough $m$, $z \le (N/(2L^C))^\eta$, which (G4) and (G5)
imply.

\emph{Construction.} Fix $\alpha_*$ and $\nu_*$ with $\alpha < \alpha_* < \alpha'$ and $\nu < \nu_* < \eta$, and let $\eps > 0$ and
$F_\eps$ be given by Theorem~\ref{thm:lift} for the construction and the pair $(\nu_*, \alpha_*)$; neither depends on $N$. Put
$T = N/L^C$, $x_j = N/2^j$ for $0 \le j \le J = \lfloor C\log_2 L\rfloor$, and $B_j = (x_j/2, x_j] \cap [T, N)$. These sets partition
$[T, N)$. The last one, $B_J = [T, x_J]$, is in general a proper subinterval of $(x_J/2, x_J]$, since $x_J/2 < T \le x_J$. Put
\[
a_m = b'_m\,\bigl(1 + F_\eps(v(m))\bigr) \quad (T \le m < N), \qquad a_m = b'_m \quad (1 \le m < T),
\]
where $F_\eps(v(m))$ is read as $0$ unless $m$ is squarefree and $\eta$-rough. Then $a \ge 0$, because $F_\eps \ge -1$. For large $N$,
$N^\alpha \le x_j^{\alpha_*}$ and $N^\nu \le x_j^{\nu_*}$ in every block, since $x_j \ge N/L^C$. Put $R = (N/(2L^C))^\eta$. For large $N$,
$N^\nu < R$ and $R > w$, and the support of $a - b'$ consists of squarefree $m \ge T$ all of whose prime factors exceed $R$: if
$m \in B_j$, its prime factors are at least $m^\eta > (x_j/2)^\eta \ge R$.

The only new analytic step is the passage from the baseline $b = 1$ of Theorem~\ref{thm:lift} to the presieved weight $b'$.

\begin{lemma}[Transfer through the presieve]\label{lem:transfer}
Let $B_j$ be a block of the construction and $x = x_j$, and let $\mathcal Q$ be the set of squarefree $q \le x^{1/2}$ whose prime factors
all exceed $R$ (so $1 \in \mathcal Q$). For $q \in \mathcal Q$, an interval $I \subseteq B_j$ and $f \in \{1, \mu\}$ put
\[
\Sigma_f(q, I) = \sum_{\substack{m \in I\\ q \mid m}} f(m)\,(a_m - b'_m) = \sum_{\substack{m \in I\\ q \mid m}} f(m)\, b'_m\, F_\eps(v(m)),
\qquad
\Sigma^\flat_f(q, I) = \sum_{\substack{m \in I\\ q \mid m}} f(m)\, F_\eps(v(m)).
\]
There is a number $c_N = \mathfrak S(N)\bigl(1 + O(e^{-L^{1/4}})\bigr)$, depending only on $N$, such that for all fixed $A, B > 0$ and
uniformly in the block
\[
\sum_{q \in \mathcal Q} \tau(q)^B \max_{I \subseteq B_j} \bigl|\Sigma_f(q, I) - c_N\, \Sigma^\flat_f(q, I)\bigr| \ll x L^{-A}.
\]
\end{lemma}

\begin{proof}
Let $\mathcal S$ be the set of squarefree $\eta$-rough $m \in B_j$, and $C' = \sup |F_\eps|$. Every $m \in \mathcal S$ has at most $1/\eta$
prime factors, all exceeding $R > w$, and for $q \in \mathcal Q$ at most $x/q$ elements of $\mathcal S$ are multiples of $q$. We use
$\sum_{q \le x} \tau(q)^B/q \ll L^{2^B}$, $K_w \ll \sqrt L$ and $\mathfrak S(N) \ll \log L$ throughout.

\emph{Step 1: the Euler factor and $(m, N) = 1$.} On $\mathcal S$, $\prod_{p \mid m,\ p > w}\frac{p - 1}{p - 2} = 1 + O_\eta(R^{-1})$. At most
$2/\eta$ primes $p > R$ divide $N$, and on $\mathcal S$ we have $\mathbf 1_{(m, N) = 1} = 1$ unless $m$ is a multiple of one of them. So,
uniformly in $I$, with an additive error,
\[
\Sigma_f(q, I) = K_w\, \Sigma^+_f(q, I) + O\Bigl(\frac{K_w x}{qR} + K_w \sum_{p \mid N,\ p > R} \Bigl(\frac{x}{[q, p]} + 1\Bigr)\Bigr),
\]
where $\Sigma^+_f(q, I) = \sum_{m \in I,\ q \mid m} f(m)\, F_\eps(v(m))\, \mathbf 1_{(N - m, P_w) = 1}$. Weighted by $\tau(q)^B$ and summed over
$\mathcal Q$, the error is $\ll x L^{O_B(1)} R^{-1} + x^{1/2} L^{O_B(1)} \ll x N^{-\eta/2}$.

\emph{Step 2: the presieve.} With the weights of \eqref{eq:FL} for the primes dividing $P_w$, write $\theta^\pm = \theta^\pm_{P_w}$. Since
$0 \le \theta^+ - \mathbf 1_{(\cdot, P_w) = 1} \le \theta^+ - \theta^-$ and $|F_\eps| \le C'$,
\[
\Sigma^+_f(q, I) = \sum_{e \mid P_w} \lambda^+_e\, \Sigma^\flat_f(q, I; e)
+ O\Bigl(C' \sum_{e \mid P_w} (\lambda^+_e - \lambda^-_e)\, \#\{m \in \mathcal S : q \mid m,\ m \equiv N \bmod e\}\Bigr),
\]
where $\Sigma^\flat_f(q, I; e)$ is $\Sigma^\flat_f(q, I)$ restricted to $m \equiv N \pmod e$. As $e \mid P_w$ is coprime to $2N$ and to every
element of $\mathcal S$, this is a reduced residue class.

\emph{Step 3: the Bombieri--Vinogradov theorem in the largest prime.} Let $\psi$ be either $m \mapsto f(m)\, F_\eps(v(m))$ or the
indicator function of $\mathcal S$. We show that for every fixed $A_1$
\begin{equation}\label{eq:transfer-bv}
\sum_{q \in \mathcal Q} \tau(q)^B \sum_{\substack{e \mid P_w\\ e < D}} \max_{I \subseteq B_j}
\Bigl|\sum_{\substack{m \in I,\ q \mid m\\ m \equiv N \bmod e}} \psi(m) - \frac{1}{\varphi(e)} \sum_{\substack{m \in I\\ q \mid m}} \psi(m)\Bigr|
\ll x L^{-A_1}.
\end{equation}
Let $m \in \mathcal S$ with $q \mid m$. As $m > x/2 > q$, the cofactor $m/q$ exceeds $1$; write $m = qhP$ with $P$ the largest prime factor
of $m/q$. This factorisation is unique, $P > R$, and $m \equiv N \pmod e$ if and only if $P \equiv N\overline{qh} \pmod e$, again a reduced
class. Fix $q$, $h$ and a dyadic range $Y < P \le 2Y$. For real $t \in (Y, 2Y]$ let $v_t$ be the increasingly ordered vector of the numbers
$\log p/\log(qht)$, $p \mid qh$, and $\log t/\log(qht)$. Between the $O_\eta(1)$ values of $t$ at which $t$ passes a prime factor of $q$, the
order of the coordinates is fixed and $v_t$ moves monotonically along a line segment (its coordinates are affine in $1/\log(qht)$), by
$O(1/\log x)$ in all. By Lemma~\ref{lem:L2}, $F_\eps$ is in each dimension a finite sum of functions supported and Lipschitz on convex
polytopes, and the conditions $qht \in I$, $t > P^+(h)$ (the largest prime factor of $h$) and the $\eta$-roughness of $qht$ cut out
intervals of $t$. The sign $f(qhP)$ does not depend on $P$. So $t \mapsto \psi(qht)$, with the squarefree condition dropped, has total
variation $O(1)$ on $(Y, 2Y]$, uniformly in $q$, $h$ and $I$, and partial summation bounds the difference between the sum of $\psi(qhP)$
over the primes $P \equiv c \pmod e$ in the range and $1/\varphi(e)$ times its sum over all primes in the range by
\[
\ll \max_{y \le 2Y} \Bigl|\pi(y; e, c) - \frac{\pi(y)}{\varphi(e)}\Bigr|.
\]
The $O(1)$ primes $P \mid q$, excluded by the squarefree condition, change this by $O(1)$ for each $e$, hence by $O(D)$ after summing over
$e$. By the Bombieri--Vinogradov theorem \cite{Bombieri65}, \cite{Vinogradov65}, \cite[Chapter~17]{IK}, in the form for $\pi(y; e, c)$,
which follows from the form for $\psi(y; e, c)$ by partial summation, for every $A_2$ there is $B_2$ with
\[
\sum_{e \le Y^{1/2}(\log Y)^{-B_2}} \max_{(c, e) = 1} \max_{y \le 2Y} \Bigl|\pi(y; e, c) - \frac{\pi(y)}{\varphi(e)}\Bigr|
\ll_{A_2} Y (\log Y)^{-A_2},
\]
and $D \le Y^{1/2}(\log Y)^{-B_2}$ for $Y \ge R/2$ and large $N$. For fixed $q$ and $Y$ there are at most $x/(qY)$ values of $h$. Summing
over $h$, over the $O(L)$ dyadic ranges and over $q \in \mathcal Q$ with the weight $\tau(q)^B$ gives \eqref{eq:transfer-bv} with
$A_1 = A_2 - 1 - 2^B$, plus $O(D\, x L^{O(1)}/R)$ from the excluded primes, which is $\ll x N^{-\eta/2}$.

\emph{Step 4: assembly.} The density $1/(p - 1)$ at the primes $p \mid P_w$, all of which are at least $3$, satisfies the dimension
condition, so by \eqref{eq:FL} $\sum_e \lambda^\pm_e/\varphi(e) = \bigl(1 + O(e^{-L^{1/4}})\bigr)\prod_{p \mid P_w}\bigl(1 - \frac{1}{p - 1}\bigr)$,
and $K_w \prod_{p \mid P_w}\bigl(1 - \frac{1}{p - 1}\bigr) = \mathfrak S(N)$ by the definition of $K_w$. Put
$c_N = K_w \sum_e \lambda^+_e/\varphi(e)$. Inserting \eqref{eq:transfer-bv}, for both choices of $\psi$, into Step~2 gives, uniformly in
$I$,
\[
K_w\, \Sigma^+_f(q, I) = c_N\, \Sigma^\flat_f(q, I) + O\Bigl(\mathfrak S(N)\, e^{-L^{1/4}}\, \frac{x}{q}\Bigr) + K_w\, \mathcal E_q,
\qquad \sum_{q \in \mathcal Q} \tau(q)^B\, \mathcal E_q \ll x L^{-A_1}.
\]
With Step~1 and $A_1 = A + 1$, this proves the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:G}]
We use the notation of Lemma~\ref{lem:transfer}, with $x = x_j$ in the block $B_j$. Lemma~\ref{lem:L3} and its proof hold with
$(x/2, x]$ replaced by any subinterval $(cx, c'x]$, $1/2 \le c \le c' \le 1$, because \cite[Lemma~5.11]{FM}, on which the proof rests, is
uniform in $c$ and $c'$; the integral of Lemma~\ref{lem:L3} (in its variable $w$ and with its $\lambda = \lambda_1 + \dots + \lambda_t$;
these are not the presieve level and the sieve weights of this section) then runs over
$[1 - \lambda + \log c/\log x,\ 1 - \lambda + \log c'/\log x]$, and the integrand is still zero. The same holds for the case $d = 1$ treated in Step~4 of \S\ref{sec:lift}, with $\Li(c'x) - \Li(cx)$ in place of
$\Li(x) - \Li(x/2)$. Every block, the truncated $B_J$ included, has the form $(cx_j, c'x_j] \cap \mathbb Z$ with $1/2 \le c \le c' \le 1$, and
so has every interval contained in a block.
\begin{itemize}
\item \emph{(G0).} A prime $p$ is squarefree and $\eta$-rough with $v(p) = (1)$, and $F_\eps(1) = -1$, so $a_p = 0$ for primes $p \ge T$.
  On proper prime powers $F_\eps(v(m))$ is read as $0$, so there $a_m = b'_m \le K_w(1 + O(1/w)) \ll \sqrt L$; as
  $\sum_{p^k < N,\ k \ge 2}\log p \ll N^{1/2}$, they contribute $\ll N^{1/2} L$. For the primes $w < p < T$,
  $a_p = b'_p \le K_w(1 + O(1/w))\mathbf 1_{(N - p, P_w) = 1}$. With the weights $\lambda^+_e$ and the Bombieri--Vinogradov theorem at
  level $D \le T^{1/2} L^{-B_2}$,
  \begin{align*}
  \#\{w < p < T : (N - p, P_w) = 1\} &\le \sum_{e \mid P_w} \lambda^+_e\, \pi(T; e, N) + O(wD)
  = \pi(T)\sum_{e \mid P_w} \frac{\lambda^+_e}{\varphi(e)} + O(T L^{-2})\\
  &= \frac{\mathfrak S(N)}{K_w}\,\pi(T)\bigl(1 + o(1)\bigr) + O(T L^{-2}).
  \end{align*}
  The primes $p \le w$ contribute $O(K_w w \log w)$. Hence $\sum_{p < T} a_p \log p \ll \mathfrak S(N)\, N L^{-C}$, and (G0) follows.
\item \emph{(G1).} Let $d \le N^{1/2}L^{-C/2}$ and let $I \subseteq [1, N)$ be an interval. The terms with $m < T$ vanish, so
  $\sum_{m \in I,\ d \mid m}(a_m - b'_m) = \sum_j \Sigma_1(d, I \cap B_j)$. This is $0$ unless $d$ is squarefree with all prime factors
  greater than $R$, and then $d \in \mathcal Q$ for every $j$, since $x_j \ge N/L^C$ gives $d \le x_j^{1/2}$. By Lemma~\ref{lem:transfer}
  with $f = 1$, and since $c_N \ll \log L$, it suffices to show
  $\sum_{d \le x_j^{1/2}} \tau(d)^B \max_I |\Sigma^\flat_1(d, I \cap B_j)| \ll x_j L^{-A - 1}$. Here $\Sigma^\flat_1(d, \cdot)$ is the Type~I
  sum of the sequence $w_n = F_\eps(v(n))$ of Theorem~\ref{thm:lift} at scale $x_j$, over the multiples of $d$ in an interval of
  $(x_j/2, x_j]$. Condition (I) of Theorem~\ref{thm:lift}, with $\max(A + 2, B)$ in place of its $B$, gives the bound, since
  $\log x_j \ge L/2$. Summing over the $J + 1 \ll \log L$ blocks gives (G1).
\item \emph{(G2).} Every element of the support of $a - b'$ has all its prime factors greater than $R > N^\nu$. So no $\ell \in (1, N^\nu]$
  divides an element of the support, and every term of the sum in (G2) vanishes.
\item \emph{(G3).} Let $q \le N^\alpha$. As in (G1), $\sum_{m < N,\ q \mid m}\mu(m)(a_m - b'_m) = \sum_j \Sigma_\mu(q, B_j)$, and this is $0$
  unless $q \in \mathcal Q$: a non-squarefree $q$ gives $0$ through $\mu$, and a $q$ with a prime factor at most $R$ divides no element of
  the support. Let $q = p_1 \cdots p_t \in \mathcal Q$. Then $t \le m^* = \max\{j : j\eta < \alpha'\}$: otherwise
  $t\eta \ge (m^* + 1)\eta \ge \alpha'$, and $q > R^t \ge (N/(2L^C))^{\alpha'} > N^\alpha$ for large $N$, because $\alpha < \alpha'$
  strictly. (At $(1/18, 1/6)$, $(1/20, 1/5)$ and $(1/30, 4/15)$, $(m^* + 1)\eta = \alpha'$ exactly, so these cases use the strictness.)
  Also $q \le N^\alpha \le x_j^{\alpha_*} \le x_j^{1/2}$ in every block. By Lemma~\ref{lem:transfer} with $f = \mu$ and $I = B_j$ (the
  weight $\tau(q)^B \ge 1$ may be dropped), and since $c_N \ll \log L$, it suffices to show
  $\sum_q |\Sigma^\flat_\mu(q, B_j)| \ll x_j e^{-(\log x_j)^{1/5}}$, the sum over $q \in \mathcal Q$ with $q \le N^\alpha$. In the block of
  scale $x = x_j$, every element of the support has all prime factors at least $(x/2)^\eta$, so $\Sigma^\flat_\mu(q, B_j)$ is $0$ unless
  every $p_i \ge (x/2)^\eta$. In that case, for $t \ge 1$, $\Sigma^\flat_\mu(q, B_j)$ is the sum $S^\mu_q$ of Lemma~\ref{lem:L3} at scale $x$,
  with $\alpha_*$ in place of $\alpha$, restricted to $B_j$, and Lemma~\ref{lem:L3} in the subinterval form above gives
  $\ll (x/q)\, e^{-(\log x)^{1/5}}$, because $T_t(F_\eps)$ vanishes at every $t$-tuple with total at most $\alpha'$. For $q = 1$ the case
  $d = 1$ of Step~4 of \S\ref{sec:lift}, in the subinterval form, gives $(\Li(c'x) - \Li(cx))\, T_0(F_\eps) + O(x e^{-(\log x)^{1/5}})$, and
  $T_0(F_\eps) = 0$. Summing over $q$ costs at most a factor $\sum_{t \le m^*}\bigl(\sum_{R < p \le N} 1/p\bigr)^t \ll 1$, since
  $\sum_{R < p \le N} 1/p = \log(1/\eta) + o(1)$. Summing over the blocks gives (G3).
\item \emph{(G4).} Let $I \subseteq [1, N)$ be an interval. As in (G1), $\sum_{m \in I}(a_m - b'_m)\mu(m) = \sum_j \Sigma_\mu(1, I \cap B_j)$. By
  Lemma~\ref{lem:transfer} with $q = 1$ and $f = \mu$ it suffices that $\Sigma^\flat_\mu(1, (cx_j, c'x_j]) \ll x_j e^{-(\log x_j)^{1/5}}$
  uniformly for $1/2 \le c \le c' \le 1$. This is the subinterval form of the case $d = 1$: the sum is
  $(\Li(c'x_j) - \Li(cx_j))\, T_0(F_\eps) + O(x_j e^{-(\log x_j)^{1/5}})$, and $T_0(F_\eps) = 0$. So (G4) holds for $f = \mu$; and $a - b'$ is
  supported on squarefree integers, where $\lambda = \mu$.
\item \emph{(G5).} The support of $a - b'$ consists of integers whose prime factors all exceed $R$. They are $z$-rough for every $z \le R$,
  so restricting the sums in (G4) to $z$-rough $m$ changes nothing. \qedhere
\end{itemize}
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{@{}lllc@{}}
\toprule
Construction $(\eta, \alpha')$ & Twisted level & Type II range & Separate implementations \\
\midrule
$(1/11, 1/10)$ & $\alpha < 1/10$  & $\nu < 1/11$ & 1 \\
$(1/14, 1/8)$  & $\alpha < 1/8$   & $\nu < 1/14$ & 1 \\
$(1/18, 1/6)$  & $\alpha < 1/6$   & $\nu < 1/18$ & 2 \\
$(1/20, 1/5)$  & $\alpha < 1/5$   & $\nu < 1/20$ & 2 \\
$(1/30, 1/4)$  & $\alpha < 1/4$   & $\nu < 1/30$ & 1 \\
$(1/30, 4/15)$ & $\alpha < 4/15$  & $\nu < 1/30$ & 1 \\
\bottomrule
\end{tabular}
\caption{The cases of Proposition~\ref{prop:G}. Each uses the certified function of the stated construction and its lift
(Theorem~\ref{thm:lift}). The last column is the number of separately written implementations that certify the construction
(\S\ref{ssec:status}).}\label{tab:goldbach}
\end{table}
The base case $(1/11, 1/11)$ of Remark~\ref{rem:base} needs no row: its ranges $\alpha < 1/11$ and $\nu < 1/11$ lie inside those of
$(1/11, 1/10)$, so it follows as a corollary of that case, without a separate certificate.

The reflection argument for each case was audited independently, in an earlier written form: the audit reconstructed the passage from the
certified function and its lift to (G0)--(G5), confirmed it, and required corrections, which the proof above incorporates; for
$(1/20, 1/5)$ it also covered the cap computation below. These audits check the reflection, not the constructions. The constructions'
certification is that of \S\ref{ssec:status}: $(1/18, 1/6)$ and $(1/20, 1/5)$ are certified by two separately written implementations
each and the others by one; for $(1/30, 1/4)$ and $(1/30, 4/15)$ that one is the second-order engine, whose code was audited, and no
second certificate exists.

\subsection{What the proposition does and does not say}\label{ssec:goldbach-scope}
\begin{itemize}
\item \emph{Strict ranges only.} Each case holds for every fixed $\alpha$ below its level and every fixed $\nu$ below its $\eta$. No endpoint
  is claimed. No threshold beyond the last case is asserted, and none follows from Conjecture~\ref{conj:wall}, which concerns a family of
  constructions, not Goldbach's problem.
\item \emph{Type II is stronger than the truth's.} (G2) is an exact identity for arbitrary coefficients, and the true sequence fails that
  form. Take a prime $\ell\le2L$ with $\ell\nmid N$. Such a prime exists for
  large $N$: otherwise $\prod_{p\le2L}p$ divides $N$, whereas its logarithm
  is $2L+o(L)>L$ by the prime number theorem. Set
  $\xi = \mathbf 1_{\{\ell\}}$, and $\kappa_k = \operatorname{sgn}(\Lambda(N - \ell k)
  - b'_{\ell k})$ for $N/2 < \ell k < N$, $\kappa_k = 0$ otherwise. The sum is then $\sum_{N/2 < \ell k < N} |\Lambda(N - \ell k) -
  b'_{\ell k}| \asymp N/\ell$, by the prime number theorem in progressions and Lemma~\ref{lem:classmass}, so the true sequence fails even Ford and Maynard's bounded-coefficient form (II) with $\theta = 0$ on the block
  $(N/2, N)$, for every $\nu > 0$. So (G2) is not an input that the truth provides. What it shows is that every weaker small-factor bilinear
  bound measured against $b'$ also holds for the reflected sequence, whatever coefficient class the true sequence satisfies, because the
  reflected sums vanish for all coefficients.
\item \emph{Type I is shared only up to a common level.} (G1) reaches $d \le N^{1/2}L^{-C/2}$. For $\Lambda(N - m)$, the sums over the
  multiples of $d$ are controlled by the Bombieri--Vinogradov theorem (the weight $\tau(d)^B$ is removed by the Cauchy--Schwarz
  inequality; for $(d, N) > 1$ only powers of primes dividing $(d, N)$ occur, as after Lemma~\ref{lem:classmass}) only for
  $d \le N^{1/2}L^{-B'}$, with some $B' = B'(A, B)$. That $b'$ satisfies the matching estimate,
  $\sum_{d \le N^{1/2}} \tau(d)^B \max_I \bigl|\sum_{m \in I,\ d \mid m} b'_m - \mathbf 1_{(d, N) = 1}|I|/\varphi(d)\bigr| \ll N L^{-A}$,
  follows from the fundamental lemma as in the proof of Lemma~\ref{lem:classmass}, with the Euler factor of $b'_m$ expanded as a divisor
  sum; we do not write this out. The two sequences are therefore compared on $d \le \min(N^{1/2}L^{-C/2}, N^{1/2}L^{-B'})$; when $C < 2B'$ the longer
  range of the reflected sequence is an extra property, like (G2) and (G3).
\item \emph{Hooley's condition and the parity sums are granted.} (G3) is not known for $\Lambda(N - m)$ at any fixed power level, and (G4)
  is not known for it at the precision $N L^{-A}$, even on $[1, N)$ with $f = \mu$. There the $b'$-part $\sum_{m < N} b'_m \mu(m)$ is
  $\ll N L^{-A}$ (by the presieve weights of \eqref{eq:FL}, with the Euler factor of $b'_m$ expanded as a divisor sum, and the
  Bombieri--Vinogradov theorem for $\mu$ to the moduli below $D$; we omit the details), so (G4) amounts to a bound for the M\"obius
  function on the shifted primes $N - p$. What is known for the true sequence is weaker and recent. L\"u, Wang and Wu give
  $\sum_{p \le x} \mu(p + 2) = o(\pi(x))$ \cite{LWW}. Guo deduces from their arguments $\sum_{p < N} \mu(N - p) = o(\pi(N))$, and the same
  for $\lambda$, with the rate $O(\pi(N)/\sqrt{\log\log N})$ \cite{Guo}. He assumes their arguments as written and, for general $N$, a
  zero-free region for Dirichlet $L$-functions; when $\operatorname{rad}(N) \le (\log N)^{O(1)}$ he does not need the second assumption.
  Both works are recent preprints. (G5) is, like (G2), an exact identity for the reflected sequence, and the true sequence fails it as written:
  for $f=\lambda$, let $2^k$ be the largest power of two strictly below
  $N$, set $m=N-2^k$, and take $I=\{m\}$ and $z=3\le R$. Then
  $0<m\le N/2$ is even, $b'_m=0$, and $\Lambda(N-m)=\log2>0$.
  The unrestricted singleton sum is nonzero, while its restriction to
  $z$-rough integers is zero. Including (G3)--(G5) only strengthens the conclusion.
\item \emph{Huang and Li's criterion is untouched.} Their twisted
  hypothesis concerns the true Goldbach sequence, subtracts the full
  initial-interval sum divided by $\varphi(q)$, and takes maxima over
  initial intervals and reduced residue classes. Its level is
  $N^{1-\theta}$, paired with prime Elliott--Halberstam at
  $N^\theta(\log N)^{2A+8}$, in their notation (\S\ref{sec:intro}). In the specialization where the latter is
  supplied by Bombieri--Vinogradov, $\theta<1/2$, so the twisted level
  exceeds $1/2$. Proposition~\ref{prop:G} grants (G3) only below $4/15$,
  measured against $b'$, and establishes no version of their criterion.
\item \emph{Plain and switching versions.} The proposition asserts no explicit cap $a_m \le K b'_m$; the bound $|F_\eps| \le C'$ of
  \S\ref{sec:lift}, Step~3, gives one only with an inexplicit $K$. Explicit caps matter for Chen-type switching arguments. They need an
  upper enclosure of $f$, and the certificates of \S\ref{sec:certificates} bound $f$ on non-prime vectors only from below.
  For $(1/20, 1/5)$, an upper-bound pass added to the code of the certificate of record and run at its settings ($M = 7200$; its
  lower-bound outputs agree with the stored certificate field by field) gives, in exact rational arithmetic,
  $f(u) \le 2011282180584704051/(5\cdot 10^{17}) < 4.022565$ for every non-prime $\eta$-rough vector $u \ne E$. With
  $|f(1)| \ge 527670700557531721/(5\cdot 10^{17})$, this gives $F \le 2011282180584704051/527670700557531721 < 3.811624$. Since
  $f_\eps = f + O(\eps)$ off the mask and $f_\eps = 0$ on it (\S\ref{sec:lift}, Step~3), $F_\eps < 4$ for $\eps$ small enough, and then the
  reflected sequence satisfies $a_m \le 5b'_m$. The same computation gives $F > 3.8$ on an open region of two-component vectors. Take an
  open box $\mathcal V$ inside it whose closure contains no vector with a component $1/2$; for small $\eps$, $\mathcal V$ is unmasked and
  $F_\eps > 3$ on it. The reflected indices meet $\mathcal V$ with positive $b'$-mass for every large $N$: Steps~1--4 of the proof of
  Lemma~\ref{lem:transfer}, with $q = 1$, $f = 1$ and $F_\eps$ replaced by the indicator function of $\mathcal V$ (a convex polytope, so
  Step~3 applies unchanged), give $\sum b'_m = c_N\, \#\{m\} + O(N L^{-2})$ over the squarefree $m \in B_0$ with $v(m) \in \mathcal V$,
  and there are $\gg N/L$ such $m$. So $a_m \le 4b'_m$ fails for this function. The pass is one
  implementation; an independent audit read its code and reran it at $M = 3600$ and $7200$ (\S\ref{sec:computations}). No cap is
  claimed for the other cases.
\end{itemize}

\section{Computations}\label{sec:computations}

The theorems cite stored outputs. Each margin in Table~\ref{tab:rungs} comes from a certificate of record, run by the author at the
resolution given there (for $(1/18, 1/6)$ and $(1/20, 1/5)$ there are two, from separate implementations; the full runs of both
separate implementations were repeated with corrected programs, each reproducing every printed line apart from timings,
\S\ref{ssec:audits}). Its output is part of the
supplement, with the logs that the supplement's \texttt{README.md} lists. Each JSON output records the enclosures of $T_0(c)$, $T_0(g)$, $t^*$ and $f(1)$, the two positivity bounds, the margin as an exact
fraction, the verdict and the SHA-256 of the input function. The first-order JSON outputs also record the range of each diagonal and
each forced function. The second-order outputs record the SHA-256 of the engine and of the arithmetic module; their diagonal bounds are
printed in the logs, rounded to the nearest fourth decimal, and the bound $0.825079$ for $(1/20, 1/5)$ is taken from the audit's replay
(\texttt{audit/p5/p5\_diagnostics\_M7200.json}). The separate implementations write text outputs, with enclosures rounded outward to
five or six decimals and the margin as a binary64 number; they read their constants from the TSV files beside them and record no hash.
The supplement is the \texttt{anc/} directory of the paper's record; its \texttt{README.md} describes every directory, and
\texttt{SHA256SUMS.txt} lists every file. Single-threaded,
the second-order runs take about $15$ seconds for $(1/18, 1/6)$, five minutes for $(1/20, 1/5)$, $4.6$ hours for $(1/30, 1/4)$ and nearly $18$ hours for $(1/30, 4/15)$;
Table~\ref{tab:runs} lists the full runs of record, together with the upper-bound run of \S\ref{sec:goldbach}. A reader can check a
certificate by rerunning it in full, or more cheaply by checking the code against the text and running the small-resolution consistency
runs below.
Of the other certificate runs whose margins \S\S\ref{sec:certificates} and~\ref{sec:rungs} quote, only the small-resolution
consistency runs below have stored outputs in the supplement; the others (the margins of $(1/11, 1/10)$ at $M = 26{,}400$ and
$52{,}800$, those of the exact first-order certificate of $(1/18, 1/6)$ at $M = 108{,}000$ and $144{,}000$, and the variant of
$(1/14, 1/8)$ with $12$ constants) are reported for context, as is the binary64 computation with FFT convolutions. The audit's replay
of $(1/30, 1/4)$ at $M = 1920$, whose margin is negative (\S\ref{ssec:audits}), is not in the supplement either.

What the supplement provides for each certificate of record (Table~\ref{tab:runs}) is:
\begin{itemize}
\item the code, the input function and the stored outputs, with SHA-256 hashes;
\item the exact command and environment of the full run, its elapsed time (rounded) and peak memory where it was recorded;
\item a consistency run at small resolution, single-threaded, with the settings of the full run: the exact first-order certificates at
  $M = 13{,}200$, $53{,}760$ and $7200$ for $(1/11, 1/10)$, $(1/14, 1/8)$ and $(1/18, 1/6)$; the second-order engine at $M = 3600$ for
  $(1/20, 1/5)$, together with its upper-bound pass, and at $M = 960$ for $(1/30, 1/4)$ and $(1/30, 4/15)$; and the separate implementations
  at $M = 144{,}000$ for $(1/18, 1/6)$ and at $M = 36{,}000$, with the coarse resolution equal to $M$, for $(1/20, 1/5)$. A supplied script
  compares its outputs field by field with stored small-resolution outputs. The second-order run of $(1/18, 1/6)$ takes about $15$
  seconds and has no small-resolution run; \texttt{run\_all.sh.txt} and \texttt{compare.py} do not cover it. It is checked by
  rerunning in full the command that the supplement's \texttt{README.md} gives and comparing the output with the stored one, which
  it reproduces in every value field.
\end{itemize}
The consistency runs take about an hour and a quarter in all on one core. They check that the code and inputs as shipped reproduce the
stored computation. They are not what the theorems cite: at these resolutions several margins are negative, and the theorems rest on the
full runs of Table~\ref{tab:runs}. They are the author's own reproduction of the computations against stored outputs, not an
independent audit; in particular, the run for $(1/30, 4/15)$ at $M = 960$ runs that certificate end to end with the settings of its full
run, which no independent audit did (\S\ref{ssec:audits}). Every code requires $\eta$, $\alpha'$ and every bin edge to lie on the
grid $\{n/M\}$, and the second-order engine requires $M$ even. The exact $(1/18, 1/6)$ certificate also requires $36 \mid M$ and both
block counts to divide $M/9$ ($900 \mid M$ with $50$ blocks); the separate $(1/18, 1/6)$ implementation requires $36 \mid M$ and its
block parameter $Q$ to divide $M/18$ ($72 \mid M$ at the value $Q = 4$ used); the separate $(1/20, 1/5)$ implementation requires
$60 \mid M$ and $60 \mid M_c \mid M$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}llrrr@{}}
\toprule
Case & Implementation & $M$ & elapsed time & peak memory \\
\midrule
$(1/11, 1/10)$ & exact integer, first order & $79{,}200$ & about 20 s$^\dagger$ & 514 MiB \\
$(1/14, 1/8)$ & exact integer, first order & $107{,}520$ & about 2 min & 1085 MiB \\
$(1/18, 1/6)$ & exact integer, first order & $216{,}000$ & about 14 min & 2199 MiB \\
$(1/18, 1/6)$ & validated binary64, first order (separate) & $288{,}000$ & about 11 min & 813 MiB \\
$(1/18, 1/6)$ & second order & $1800$ & about 15 s & not recorded \\
$(1/20, 1/5)$ & second order & $7200$ & about 5 min & not recorded \\
$(1/20, 1/5)$ & validated binary64, first order (separate) & $432{,}000^*$ & about 2.4 h$^\ddagger$ & 3606 MiB \\
$(1/20, 1/5)$ & second order, upper-bound pass (\S\ref{sec:goldbach}) & $7200$ & about 4 min & not recorded \\
$(1/30, 1/4)$ & second order & $7680$ & about 4.6 h & 509 MiB \\
$(1/30, 4/15)$ & second order & $23{,}040$ & about 17.8 h & 889 MiB \\
\bottomrule
\end{tabular}
\caption{The full runs of record, single-threaded, on the machine that produced the stored outputs. Elapsed times are wall-clock times as
recorded by the run (by GNU \texttt{time} where available, otherwise by the script's own timer), rounded: that machine's wall clock is unreliable over
short runs: the long runs' wall-clock and CPU times, where both were recorded, agree to about ten per cent (the run marked $^\ddagger$ apart), but in the run of
$(1/11, 1/10)$ the script's time stamps are not monotone and the recorded $21$ s of wall-clock time is less than its $34$ s of CPU time. Peak memory is the maximum resident set size, where it was recorded. $^*$Some extended classes on
the coarser grid $\{n/72{,}000\}$ (\S\ref{ssec:firstorder}). $^\dagger$As recorded; the run used $34$ s of CPU time. $^\ddagger$CPU time; the run's own elapsed time, $3.2$ h,
includes a period in which the machine paused the job.}\label{tab:runs}
\end{table}

\paragraph{The second-order runs.} Each takes the resolution $M$, the number $NB$ of threshold blocks and the function, with the profile,
the parity direction and the block parameters set through the environment: \texttt{KPROF} and \texttt{KW} set the profile and its weights,
\texttt{GBIN} or \texttt{GVEC} the parity direction $g$, \texttt{T0ADJ} and \texttt{F1ADJ} switch on the adjoint enclosures of $T_0$ and
$f(1)$, \texttt{NBQ} and \texttt{NBQLO} are the block counts of \S\ref{sec:certificates}, \texttt{QOUTER} selects block-by-block
evaluation, and \texttt{QADAPT} gives, for one extended class, the target, the splitting factor and the depth of the adaptive partition.
The runs of record are:
\begin{itemize}
\item $(1/18, 1/6)$: $M = 1800$, $NB = 10$, engine \texttt{cert2\_v2.py} (\texttt{045cc3ae}), with its defaults (all profiles,
  refined blocks, $g = e_{(0,3,1)}$); the lift uses the exact first-order margin of this case, not this run.
\item $(1/20, 1/5)$: \texttt{KPROF=3}, $M = 7200$, $NB = 40$, engine \texttt{cert2\_v2.py} (\texttt{045cc3ae}); the parity direction is
  $g = e_{(0,3,4)}$, the engine's default for this case, in which \texttt{GBIN} is the number of bins, $4$.
\item $(1/30, 1/4)$: \texttt{KW=2:1,3:-1 GVEC=2:1,3:1 T0ADJ=1 NBQ=32 NBQLO=64}, $M = 7680$, $NB = 80$, development engine
  \texttt{5c779c07}.
\item $(1/30, 4/15)$: engine \texttt{cert2\_f2.py} (\texttt{0ba72980}), $M = 23{,}040$, $NB = 80$, with
  \texttt{KW=2:1,3:-1 GVEC=2:1,3:1 T0ADJ=1 F1ADJ=1} \texttt{NBQ=32 NBQLO=64 QOUTER=1} \texttt{QADAPT=2,1:-1.0147:8:2}.
\end{itemize}
All four use the same exact arithmetic module (\texttt{dpl.py}, \texttt{b7f331da}). The inputs of the $(1/30, 4/15)$ run were hashed and
frozen before it was launched.

\paragraph{The first-order runs.} Each takes the resolution $M$ and the input function; the certificates of record for
$(1/11, 1/10)$ and $(1/14, 1/8)$ also take the list of nonzero classes and the parity direction on the command line, and that of
$(1/18, 1/6)$ the numbers of threshold and $\sigma_\beta$ blocks ($50$ and $50$). Their exact commands are in the supplement. The separate
implementations use the arithmetic of \S\ref{ssec:firstorder}. The separate $(1/20, 1/5)$ run is \texttt{p5rig.py 432000 cert 1 72000 16}:
the fine resolution is $M = 432{,}000$, and the extended strata with $j_\beta \in \{1, 2\}$ and $k_\beta \in \{1, 2\}$, which carry no parity
term, are computed at the coarser resolution $M_c = 72{,}000$, with $\sigma_\beta$ split into $16$ groups. The program's default is
$M_c = M$, so $M_c$ must be given.

\paragraph{The upper-bound run of \S\ref{sec:goldbach}.} For $(1/20, 1/5)$, \texttt{cert2\_caps.py} (\texttt{081b0528}) is
\texttt{cert2\_v2.py} with an upper-bound pass that mirrors every lower-bound step in the same arithmetic. Run on the function of record at
the settings of record (\texttt{KPROF=3}, $M = 7200$, $NB = 40$), it reproduces every lower-bound field of the certificate of record.
It adds $\sup f \le 2011282180584704051/(5\cdot 10^{17}) < 4.022565$, enclosed in the extended class $(0,1)$, and the free bound
$f < 3.037643$. With $|f(1)| \ge 527670700557531721/(5\cdot 10^{17})$ these give the ratio quoted in \S\ref{sec:goldbach}. Its audit read
the added code against the text and replayed the run at $M = 7200$ (every output field equal) and at $M = 3600$.

\paragraph{Theorem~\ref{thm:B}} Its bounds come from exact-integer cell-convolution computations at $\nu = 3/20$, $1/7$ and $1/8$ (mesh $1/16{,}000$, $1/9800$ and $1/8000$), made during the audit of that theorem
with separately written scripts (\S\ref{ssec:audits}), and at $\nu = 0.116$ (mesh $1/32{,}000$), made after the
audit by \texttt{independent\_p1\_k8.py}, a copy of the audit's program with the term in $I_8$ added; with that term set to
zero the copy reproduces the stored exact outputs at $3/20$, $1/7$ and $1/8$ byte for byte. The scripts and their outputs, together with the
exact computation behind Remark~\ref{rem:base}, are in the supplement's \texttt{thmB/}, and the supplement's \texttt{README.md} gives the
commands that produced them. The run at $\nu = 3/20$ with mesh $1/8000$, also in \texttt{thmB/}, is by the same program and gives a
weaker bound; no exact computation of the bounds at $\nu = 3/20$, $1/7$ and $1/8$ by a second, separately written program is
reported here. At $\nu = 0.116$ a second, separately written program, \texttt{k8\_bound.py}, also written and run after the
original audit, applies the same scheme with mesh $1/1{,}024{,}000$ and gives a lower bound of at least $0.0354$.
A floating-point integral recurrence agrees at $\nu = 3/20$, $1/7$ and $0.116$ (\S\ref{sec:converse}).

\appendix
\section{The class constants and the certified bounds}\label{app:constants}
Each case uses the class constants $c$ below, at their exact binary64 values, shown to six decimals and given exactly as
C99 hexadecimal floating-point literals, with $c = 0$ on every other class. These are the input constants. The certified
function uses $c^* = c + t^* g$, where $g$ is the parity direction of Table~\ref{tab:rungs} and $t^*$ is the exact solution of
$T_0(c + t g) = 0$; the certificate encloses $t^*$ in the interval given in \S\ref{sec:rungs} and bounds $f$ on the whole
segment of constants $c + t g$ over that interval. Every coefficient of $g$ is $1$, so the constant on each class of $g$ is
$c + t^*$. Below each table are the exact bounds of the certificate of record: $U$ is the upper bound for $f(1)$, $L_{\rm free}$
and $L_{\rm ext}$ are the lower bounds on free and on extended non-prime vectors, and the margin is $1 - \min(L_{\rm free},
L_{\rm ext})/U$.

\subsection*{P3a, case $(1/11, 1/10)$: 11 constants}
{\footnotesize\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}lr@{\quad}lr@{\quad}lr@{}}
class & value & class & value & class & value \\ \hline
$(0,3,3)$ & $-1.000000$ & $(0,4,2)$ & $-1.000000$ & $(0,4,3)$ & $-1.000000$ \\
$(0,5,1)$ & $-1.000000$ & $(0,5,2)$ & $-0.512163$ & $(0,5,3)$ & $0.850519$ \\
$(0,6,1)$ & $0.092611$ & $(0,6,2)$ & $-0.185014$ & $(0,6,3)$ & $0.016115$ \\
$(1,2,3)$ & $-0.490802$ & $(2,3,3)$ & $-1.000000$ &  &  \\
\end{tabular}}

\smallskip\noindent{\scriptsize\raggedright Exact values, in the order of the table: \texttt{-0x1.0000000000000p+0}, \texttt{-0x1.0000000000000p+0}, \texttt{-0x1.0000000000000p+0}, \texttt{-0x1.0000000000000p+0}, \texttt{-0x1.063a49c5bb725p-1}, \texttt{0x1.b3773feddc956p-1}, \texttt{0x1.7b55643d2ae8dp-4}, \texttt{-0x1.7ae8c1012ff98p-3}, \texttt{0x1.08066072f729bp-6}, \texttt{-0x1.f694cdd1717c1p-2}, \texttt{-0x1.0000000000000p+0}.\par}

\smallskip\noindent{\footnotesize Certificate of record at $M = 79{,}200$:\\[2pt]
\begin{tabular}{@{}ll@{}}
$U$ & $-547562092911977041/500000000000000000$ \\
$L_{\rm free}$ & $-501134667639647357/500000000000000000$ \\
$L_{\rm ext}$ & $-1006101272505629611/1000000000000000000$ \\
margin & $89022913318324471/1095124185823954082$
\end{tabular}}

\subsection*{P3b, case $(1/14, 1/8)$: 19 constants}
{\footnotesize\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}lr@{\quad}lr@{\quad}lr@{}}
class & value & class & value & class & value \\ \hline
$(0,3,1)$ & $-0.877983$ & $(0,4,1)$ & $-1.000000$ & $(1,2,1)$ & $-0.608128$ \\
$(1,3,1)$ & $-0.608128$ & $(1,4,1)$ & $0.185643$ & $(2,2,1)$ & $0.278103$ \\
$(2,3,1)$ & $-0.993094$ & $(2,4,1)$ & $0.745909$ & $(3,2,1)$ & $-1.000000$ \\
$(3,3,1)$ & $0.518544$ & $(3,4,1)$ & $-0.509728$ & $(4,2,1)$ & $0.723092$ \\
$(5,5,1)$ & $4.000000$ & $(8,3,1)$ & $4.000000$ & $(10,2,1)$ & $4.000000$ \\
$(11,1,1)$ & $-1.000000$ & $(12,0,0)$ & $-1.000000$ & $(12,1,1)$ & $-1.000000$ \\
$(13,0,0)$ & $-1.000000$ &  &  &  &  \\
\end{tabular}}

\smallskip\noindent{\scriptsize\raggedright Exact values, in the order of the table: \texttt{-0x1.c1870110dd9d1p-1}, \texttt{-0x1.0000000000000p+0}, \texttt{-0x1.375c8443d49bap-1}, \texttt{-0x1.375c8443d49bbp-1}, \texttt{0x1.7c32556af388cp-3}, \texttt{0x1.1cc6fab346f22p-2}, \texttt{-0x1.fc76d155926d7p-1}, \texttt{0x1.7de7d416055e5p-1}, \texttt{-0x1.0000000000000p+0}, \texttt{0x1.097e9100b3268p-1}, \texttt{-0x1.04fb0f9f6ab84p-1}, \texttt{0x1.7239188c58910p-1}, \texttt{0x1.0000000000000p+2}, \texttt{0x1.0000000000000p+2}, \texttt{0x1.0000000000000p+2}, \texttt{-0x1.0000000000000p+0}, \texttt{-0x1.0000000000000p+0}, \texttt{-0x1.0000000000000p+0}, \texttt{-0x1.0000000000000p+0}.\par}

\smallskip\noindent{\footnotesize Certificate of record at $M = 107{,}520$:\\[2pt]
\begin{tabular}{@{}ll@{}}
$U$ & $-538687099033821133/500000000000000000$ \\
$L_{\rm free}$ & $-1004526547095420909/1000000000000000000$ \\
$L_{\rm ext}$ & $-507637385794574409/500000000000000000$ \\
margin & $2822701203567884/48971554457620103$
\end{tabular}}

\subsection*{P4, case $(1/18, 1/6)$: 13 constants}
{\footnotesize\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}lr@{\quad}lr@{\quad}lr@{}}
class & value & class & value & class & value \\ \hline
$(0,3,1)$ & $-0.926504$ & $(0,4,1)$ & $-1.000000$ & $(2,2,1)$ & $-0.912216$ \\
$(2,3,1)$ & $-0.373099$ & $(2,4,1)$ & $-0.912216$ & $(3,2,1)$ & $-0.929777$ \\
$(3,3,1)$ & $-0.543236$ & $(4,1,1)$ & $-1.000000$ & $(4,2,1)$ & $-0.654841$ \\
$(5,1,1)$ & $-0.786825$ & $(5,2,1)$ & $0.543837$ & $(6,1,1)$ & $0.519211$ \\
$(6,2,1)$ & $-0.225199$ &  &  &  &  \\
\end{tabular}}

\smallskip\noindent{\scriptsize\raggedright Exact values, in the order of the table: \texttt{-0x1.da5eae936606bp-1}, \texttt{-0x1.0000000000000p+0}, \texttt{-0x1.d30e035d98884p-1}, \texttt{-0x1.7e0da01ee8c8bp-2}, \texttt{-0x1.d30e035d98898p-1}, \texttt{-0x1.dc0bb0aad550ep-1}, \texttt{-0x1.1622ffda543eep-1}, \texttt{-0x1.0000000000000p+0}, \texttt{-0x1.4f4757419d8f2p-1}, \texttt{-0x1.92daaa78634dfp-1}, \texttt{0x1.1671dac592bb2p-1}, \texttt{0x1.09d6001989713p-1}, \texttt{-0x1.cd355ef3df17fp-3}.\par}

\smallskip\noindent{\footnotesize Certificate of record at $M = 216{,}000$:\\[2pt]
\begin{tabular}{@{}ll@{}}
$U$ & $-524907394385979697/500000000000000000$ \\
$L_{\rm free}$ & $-100353758199060953/100000000000000000$ \\
$L_{\rm ext}$ & $-1019266358936212957/1000000000000000000$ \\
margin & $30548429835746437/1049814788771959394$
\end{tabular}}

\subsection*{P5, case $(1/20, 1/5)$: 32 constants}
{\footnotesize\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}lr@{\quad}lr@{\quad}lr@{}}
class & value & class & value & class & value \\ \hline
$(0,3,3)$ & $-1.000000$ & $(0,3,4)$ & $-0.163554$ & $(0,4,2)$ & $-1.000000$ \\
$(1,2,3)$ & $-1.000000$ & $(1,2,4)$ & $-0.849365$ & $(2,2,3)$ & $-1.000000$ \\
$(2,2,4)$ & $-1.000000$ & $(2,3,1)$ & $-1.000000$ & $(2,3,2)$ & $-1.000000$ \\
$(3,2,2)$ & $-1.000000$ & $(3,2,3)$ & $-0.145241$ & $(3,2,4)$ & $-0.547640$ \\
$(3,3,2)$ & $-1.000000$ & $(3,3,3)$ & $-1.000000$ & $(4,1,3)$ & $-1.000000$ \\
$(4,1,4)$ & $-1.000000$ & $(4,2,2)$ & $-0.155968$ & $(4,2,3)$ & $-1.000000$ \\
$(4,2,4)$ & $0.329228$ & $(4,3,1)$ & $-1.000000$ & $(5,1,2)$ & $-1.000000$ \\
$(5,1,3)$ & $0.387196$ & $(5,1,4)$ & $-1.000000$ & $(5,2,2)$ & $-1.000000$ \\
$(5,2,3)$ & $-0.540169$ & $(5,2,4)$ & $0.000336$ & $(6,1,3)$ & $2.657027$ \\
$(6,1,4)$ & $-0.388139$ & $(6,2,1)$ & $-0.150240$ & $(6,2,2)$ & $1.396150$ \\
$(6,2,3)$ & $-0.936310$ & $(7,1,2)$ & $-1.000000$ &  &  \\
\end{tabular}}

\smallskip\noindent{\scriptsize\raggedright Exact values, in the order of the table: \texttt{-0x1.0000000000000p+0}, \texttt{-0x1.4ef5850c272f8p-3}, \texttt{-0x1.0000000000000p+0}, \texttt{-0x1.0000000000000p+0}, \texttt{-0x1.b2e001e3f73f0p-1}, \texttt{-0x1.0000000000000p+0}, \texttt{-0x1.0000000000000p+0}, \texttt{-0x1.0000000000000p+0}, \texttt{-0x1.0000000000000p+0}, \texttt{-0x1.0000000000000p+0}, \texttt{-0x1.2974459faaba9p-3}, \texttt{-0x1.186440d333e64p-1}, \texttt{-0x1.0000000000000p+0}, \texttt{-0x1.0000000000000p+0}, \texttt{-0x1.0000000000000p+0}, \texttt{-0x1.0000000000000p+0}, \texttt{-0x1.3f6c3524b727ap-3}, \texttt{-0x1.0000000000000p+0}, \texttt{0x1.51213cd470a6bp-2}, \texttt{-0x1.0000000000000p+0}, \texttt{-0x1.0000000000000p+0}, \texttt{0x1.8c7d0241f459ep-2}, \texttt{-0x1.0000000000000p+0}, \texttt{-0x1.0000000000000p+0}, \texttt{-0x1.1490fea960ef7p-1}, \texttt{0x1.5fe2a04cdb06bp-12}, \texttt{0x1.5419799beb1b8p+1}, \texttt{-0x1.8d74343d7c585p-2}, \texttt{-0x1.33b0fc77e9eb1p-3}, \texttt{0x1.656a14697c327p+0}, \texttt{-0x1.df640e9553692p-1}, \texttt{-0x1.0000000000000p+0}.\par}

\smallskip\noindent{\footnotesize Certificate of record at $M = 7{,}200$:\\[2pt]
\begin{tabular}{@{}ll@{}}
$U$ & $-527670700557531721/500000000000000000$ \\
$L_{\rm free}$ & $-1014556515501463499/1000000000000000000$ \\
$L_{\rm ext}$ & $-252862019809166663/250000000000000000$ \\
margin & $40784885613599943/1055341401115063442$
\end{tabular}}

\subsection*{P6, case $(1/30, 1/4)$: 45 constants}
{\footnotesize\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}lr@{\quad}lr@{\quad}lr@{}}
class & value & class & value & class & value \\ \hline
$(0,3,2)$ & $-0.309434$ & $(0,3,3)$ & $-0.930000$ & $(1,2,2)$ & $-0.134473$ \\
$(1,2,3)$ & $-1.871514$ & $(2,2,1)$ & $-0.995000$ & $(2,2,2)$ & $-0.995000$ \\
$(2,2,3)$ & $-0.995000$ & $(2,3,1)$ & $-0.780040$ & $(2,3,2)$ & $-0.780040$ \\
$(3,1,1)$ & $-0.995000$ & $(3,1,2)$ & $-0.995000$ & $(3,1,3)$ & $-0.995000$ \\
$(3,2,1)$ & $-0.728878$ & $(3,2,2)$ & $-0.311136$ & $(3,2,3)$ & $-0.758914$ \\
$(3,3,1)$ & $-0.475173$ & $(4,1,1)$ & $-0.995000$ & $(4,1,2)$ & $-0.995000$ \\
$(4,1,3)$ & $-0.995000$ & $(4,2,1)$ & $-0.808188$ & $(4,2,2)$ & $-0.808188$ \\
$(4,2,3)$ & $-0.808188$ & $(5,0,0)$ & $-0.995000$ & $(5,1,1)$ & $-0.995000$ \\
$(5,1,2)$ & $-0.995000$ & $(5,1,3)$ & $-0.340671$ & $(5,2,1)$ & $-0.563416$ \\
$(5,2,2)$ & $-0.154190$ & $(5,2,3)$ & $-0.101685$ & $(6,0,0)$ & $1.810431$ \\
$(6,1,2)$ & $-0.562839$ & $(6,2,2)$ & $0.469814$ & $(6,2,3)$ & $0.361605$ \\
$(7,0,0)$ & $-0.995000$ & $(7,1,1)$ & $-0.995000$ & $(7,1,2)$ & $-0.995000$ \\
$(7,1,3)$ & $0.065048$ & $(7,2,3)$ & $0.481914$ & $(8,0,0)$ & $-0.828270$ \\
$(8,1,1)$ & $-0.022034$ & $(8,1,2)$ & $-0.995000$ & $(10,0,0)$ & $1.289040$ \\
$(10,1,3)$ & $0.058522$ & $(11,0,0)$ & $1.078571$ & $(12,0,0)$ & $0.301125$ \\
\end{tabular}}

\smallskip\noindent{\scriptsize\raggedright Exact values, in the order of the table: \texttt{-0x1.3cdc443914f48p-2}, \texttt{-0x1.dc28f5c28f5c3p-1}, \texttt{-0x1.136694898f606p-3}, \texttt{-0x1.df1b8aa00192ap+0}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{-0x1.8f61672324c83p-1}, \texttt{-0x1.8f61672324c83p-1}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{-0x1.752f7f498c3b1p-1}, \texttt{-0x1.3e9a6f826edabp-2}, \texttt{-0x1.84906034f3fd9p-1}, \texttt{-0x1.e693c03bc4d23p-2}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{-0x1.9dcad14a0a0f5p-1}, \texttt{-0x1.9dcad14a0a0f5p-1}, \texttt{-0x1.9dcad14a0a0f5p-1}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{-0x1.5cd8dbcec84f9p-2}, \texttt{-0x1.20780fdc1615fp-1}, \texttt{-0x1.3bc7f77af6406p-3}, \texttt{-0x1.a0807357e670ep-4}, \texttt{0x1.cf7867f0aa21ap+0}, \texttt{-0x1.202c6ef3d3a1dp-1}, \texttt{0x1.e116ebd4cfd09p-2}, \texttt{0x1.724894c447c31p-2}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{0x1.0a6fc58ab92c0p-4}, \texttt{0x1.ed7add15f02c5p-2}, \texttt{-0x1.a8130164840e1p-1}, \texttt{-0x1.69014b599aa61p-6}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{0x1.49fe86833c600p+0}, \texttt{0x1.df69878316a05p-5}, \texttt{0x1.141d3aa369fcfp+0}, \texttt{0x1.345a1cac08312p-2}.\par}

\smallskip\noindent{\footnotesize Certificate of record at $M = 7{,}680$:\\[2pt]
\begin{tabular}{@{}ll@{}}
$U$ & $-205622732434150043/200000000000000000$ \\
$L_{\rm free}$ & $-50720023282629301/50000000000000000$ \\
$L_{\rm ext}$ & $-1011927969250662981/1000000000000000000$ \\
margin & $2742639303632839/205622732434150043$
\end{tabular}}

\subsection*{P7, case $(1/30, 4/15)$: 49 constants}
{\footnotesize\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}lr@{\quad}lr@{\quad}lr@{}}
class & value & class & value & class & value \\ \hline
$(0,3,2)$ & $-0.399106$ & $(0,3,3)$ & $-0.930000$ & $(1,2,2)$ & $-1.606746$ \\
$(1,2,3)$ & $-1.849730$ & $(2,1,3)$ & $-0.968353$ & $(2,2,1)$ & $-0.995000$ \\
$(2,2,2)$ & $-0.995000$ & $(2,2,3)$ & $-0.995000$ & $(2,3,1)$ & $-0.677161$ \\
$(2,3,2)$ & $-0.677161$ & $(3,1,1)$ & $-0.995000$ & $(3,1,2)$ & $-0.995000$ \\
$(3,1,3)$ & $-0.995000$ & $(3,2,1)$ & $-0.699634$ & $(3,2,2)$ & $-0.579943$ \\
$(3,2,3)$ & $-0.699634$ & $(4,1,1)$ & $-0.995000$ & $(4,1,2)$ & $-0.995000$ \\
$(4,1,3)$ & $-0.995000$ & $(4,2,1)$ & $-0.812334$ & $(4,2,2)$ & $-0.812334$ \\
$(4,2,3)$ & $-0.812334$ & $(4,3,1)$ & $0.842426$ & $(5,0,0)$ & $-0.995000$ \\
$(5,1,1)$ & $-0.995000$ & $(5,1,2)$ & $-0.995000$ & $(5,1,3)$ & $-0.920991$ \\
$(5,2,1)$ & $-0.995000$ & $(5,2,2)$ & $-0.298363$ & $(5,2,3)$ & $-0.995000$ \\
$(6,1,1)$ & $-0.428380$ & $(6,1,2)$ & $-0.583524$ & $(6,1,3)$ & $-0.028459$ \\
$(6,2,1)$ & $-0.995000$ & $(6,2,2)$ & $1.573511$ & $(6,2,3)$ & $-0.849436$ \\
$(7,0,0)$ & $-0.995000$ & $(7,1,1)$ & $-0.905487$ & $(7,1,2)$ & $-0.995000$ \\
$(7,1,3)$ & $1.539724$ & $(7,2,1)$ & $-0.971748$ & $(8,0,0)$ & $-0.262985$ \\
$(8,1,1)$ & $-0.995000$ & $(8,1,2)$ & $-0.995000$ & $(8,1,3)$ & $1.357521$ \\
$(9,0,0)$ & $-0.988371$ & $(10,0,0)$ & $-0.917609$ & $(11,0,0)$ & $0.865323$ \\
$(12,0,0)$ & $0.318982$ &  &  &  &  \\
\end{tabular}}

\smallskip\noindent{\scriptsize\raggedright Exact values, in the order of the table: \texttt{-0x1.98af3e468cac5p-2}, \texttt{-0x1.dc28f5c28f5c3p-1}, \texttt{-0x1.9b53b4b2fa93bp+0}, \texttt{-0x1.d987e7c06e19cp+0}, \texttt{-0x1.efcbf6e3f78bcp-1}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{-0x1.5ab4d8ba40d91p-1}, \texttt{-0x1.5ab4d8ba40d91p-1}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{-0x1.66366d7a56de3p-1}, \texttt{-0x1.28ee49f51697fp-1}, \texttt{-0x1.66366d7a56de3p-1}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{-0x1.9fea3df6db941p-1}, \texttt{-0x1.9fea3df6db941p-1}, \texttt{-0x1.9fea3df6db941p-1}, \texttt{0x1.af5275ee99a63p-1}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{-0x1.d78c21e1d2179p-1}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{-0x1.318611fd5885dp-2}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{-0x1.b6a93f290abb4p-2}, \texttt{-0x1.2ac3a860dcb9bp-1}, \texttt{-0x1.d245b291b823dp-6}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{0x1.92d19dece5711p+0}, \texttt{-0x1.b2e9468017119p-1}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{-0x1.cf9bfdf7e8039p-1}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{0x1.8a2b5a20ddc62p+0}, \texttt{-0x1.f188f42fe8251p-1}, \texttt{-0x1.0d4bf0995aaf8p-2}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{-0x1.fd70a3d70a3d7p-1}, \texttt{0x1.5b867f0aa21a7p+0}, \texttt{-0x1.fa0bc382a12f9p-1}, \texttt{-0x1.d5d0d8cb07d0bp-1}, \texttt{0x1.bb0b9dc2f405fp-1}, \texttt{0x1.46a337a80cf9ep-2}.\par}

\smallskip\noindent{\footnotesize Certificate of record at $M = 23{,}040$:\\[2pt]
\begin{tabular}{@{}ll@{}}
$U$ & $-204198366746515443/200000000000000000$ \\
$L_{\rm free}$ & $-253694362299242313/250000000000000000$ \\
$L_{\rm ext}$ & $-101553198415196703/100000000000000000$ \\
margin & $363989972040679/68066122248838481$
\end{tabular}}

\section{Kernels and rows}\label{app:kernels}

Unless a second argument is written, the functions below are functions of one variable on $[0, 1]$, a total size; $\rho$ and $M_j$
take two (a subset sum $\varsigma$ and a total $\tau$), and $XS_k$ and $\Lambda^{(j)}_k$ carry a second argument as shown. Put
$s(u) = 1/u$ on $[\eta, \alpha']$ and $r(u) = 1/u$ on $(\alpha', 1/2)$, both zero elsewhere, and
\[
S_j = s^{*j}/j!, \qquad R_k = r^{*k}/k!, \qquad S_0 = R_0 = \delta_0 .
\]
$R_{k,b}$ is the part of $R_k$ whose largest component lies in bin $b$, and $D_{j,k,b} = S_j * R_{k,b}$. ``tr'' marks multiplication by
$\mathbf 1_{[1/2, 1]}$.

\paragraph{Fragmentation kernels.} A large component $a \ge 1/2$ of an extended vector is fragmented as in Lemma~\ref{lem:K}. Summing
Lemma~\ref{lem:K} over the fragmentations of $a$ into $j$ small and $k$ rough fragments, $j + k \ge 2$, with $B$ running over all
sub-collections of the fragments ($b_s$ small and $b_r$ rough members), gives
\[
\Lambda_{j,k}(a) = \sum_{b_s = 0}^{j} \sum_{b_r = 0}^{k} (-1)^{j + k + 1 + b_s + b_r}
\bigl((S_{b_s} * R_{b_r})\mathbf 1_{[1/2, 1]} * S_{j - b_s} * R_{k - b_r}\bigr)(a), \qquad a \ge 1/2;
\]
the boundary term of Lemma~\ref{lem:K} at $a = 1$ integrates to zero. For a fragment type $y = (j_y, k_y, b_y)$ of the large component,
$\Lambda_y$ is the part of $\Lambda_{j_y, k_y}$ whose largest rough fragment lies in bin $b_y$ ($\Lambda_y = \Lambda_{j_y, 0}$ when
$k_y = 0$), and $c_y := c[j_y, k_y, b_y]$. These are the kernels of the constant part and of $f(1)$ below. The terms with $b_r = 0$,
sub-collections made only of small fragments, are nonzero as soon as the small fragments can total at least $1/2$, and for $k = 0$ they
are the whole kernel.

The forced part meets only fragmentations whose small fragments total at most $\alpha' < 1/2$. There no sub-collection without a rough
fragment reaches $1/2$, and the rough fragments can be resolved by number: for $k \ge 1$ rough fragments and a threshold $\vartheta > 0$,
put
\[
XS_k(t; \vartheta) = (-1)^k \sum_{b_r = 1}^{k} (-1)^{b_r} \bigl(R_{b_r} \mathbf 1_{[\vartheta, \infty)} * R_{k - b_r}\bigr)(t).
\]
With no small fragment, $\Lambda^0_k(a) = -XS_k(a; 1/2) = \Lambda_{0,k}(a)$ for $a \ge 1/2$; $\Lambda^0_1 \equiv 0$ there, since a
fragmentation has at least two pieces. With $j$ small fragments of total $\tau \le \alpha'$,
\[
\Lambda^{(j)}_k(a; \tau) = (-1)^{j-1} \int M_j(\varsigma, \tau)\, XS_k(a - \tau; 1/2 - \varsigma)\, d\varsigma, \qquad M_j = \rho^{*j}/j!,
\]
where $\rho(\varsigma, \tau) = s(\tau)[\delta(\varsigma) - \delta(\varsigma - \tau)]$ is the signed measure of one small fragment on (subset
sum $\varsigma$, total $\tau$), and the convolution power is taken in both variables; equivalently
$M_j(\varsigma, \tau) = \sum_{b = 0}^{j} (-1)^b S_b(\varsigma) S_{j - b}(\tau - \varsigma)$. The kernels with bins are resolved by the bin
of the largest rough fragment. When every rough part exceeds $1/4$, $\Lambda^0_2 = -R_2$ and $\Lambda^0_3 = 2R_3$ on $[1/2, 1]$.

\paragraph{The rows.} Consider a modulus with $j_D$ small prime factors of total $\sigma$ ($j_D = 0$, $\sigma = 0$ for $d = 1$), and put
$t = 1 - \sigma$. Every vector in the row carries the sign $(-1)^{\dim}$ of its whole dimension.
\begin{itemize}
\item The constant part is
\begin{multline*}
\sum_{(j', k', b')} (-1)^{j_D + j' + k'} c[j_D + j', k', b']\, D_{j',k',b'}(t) \\
+ \sum_{w} (-1)^{1 + j_D + j_w + k_w} \sum_{y} c[j_D + j_w + j_y,\ k_w + k_y,\ \max(b_w, b_y)]\, (D_w * \Lambda_y\,\mathrm{tr})(t),
\end{multline*}
  where $w = (j_w, k_w, b_w)$ runs over the free remainders, the empty one included ($D_\emptyset = \delta_0$) except in $T_0$ (below),
  and $y$ over the fragment types of the large component.
\item The forced part, for $h_J(\tau)$ with $J = j_D + d_j$ and $u = \tau - \sigma$, has free completions and extended completions. The
  free completion with $d_j = 0$ and $k$ rough parts gives the diagonal term $(-1)^{j_D + k} w_k R_k(t)$; free completions with
  $d_j \ge 1$ give $(-1)^{J + k} w_k S_{d_j}(u) R_k(1 - \tau)$. Extended completions, with $j_w + j_y = d_j$, $k_w + k_y = k$, $k_y \ge 1$
  and sign $(-1)^{1 + j_D + j_w + k_w}$, give four kinds of terms: $(R_{k_w} * \Lambda^0_{k_y}\mathrm{tr})(t)$,
  $S_{j_w}(u)(R_{k_w} * \Lambda^0_{k_y}\mathrm{tr})(1 - \tau)$, $(R_{k_w} * \Lambda^{(j_y)}_{k_y}(\cdot; u)\mathrm{tr})(t)$, and
  $\int S_{j_w}(v - \sigma)\,(R_{k_w} * \Lambda^{(j_y)}_{k_y}(\cdot; \tau - v)\mathrm{tr})(1 - v)\, dv$, each with weight $w_k$.
\item The diagonal is the sum of the terms with $d_j = 0$:
  $B_{j_D}(\sigma) = \sum_k w_k \bigl[(-1)^{j_D + k} R_k(t) + \sum_{k_w + k_y = k,\ k_y \ge 1} (-1)^{1 + j_D + k_w}
  (R_{k_w} * \Lambda^0_{k_y}\mathrm{tr})(t)\bigr]$. Lemma~\ref{lem:Beff} evaluates it for the weighted profile.
\item $T_0$ is the row with $j_D = 0$. Every forced term in it has $d_j = J \ge 1$; on extended vectors these terms come with every
  nonempty leftover vector, including those with no rough part. The prime vector, whose single component $1$ is the large component with
  empty remainder, contributes $-f(1)$; this term is written separately and counted once, so in $T_0$ the sum over $w$ runs over nonempty
  remainders only.
\item $f(1) = \sum_y c_y \Lambda_y(1) + \sum_J \int h_J(\tau)\, \Lambda^{(J)}_k(1; \tau)\, d\tau$, summed over the profile with weights $w_k$.
\end{itemize}
The untwisted rows, the same sums without the signs, vanish identically for any free data, since every row has $\sigma \le \alpha' < 1/2$,
where (6.2) applies (\S\ref{sec:setting}); the certificates check this, to the extent stated in
\S\ref{sec:certificates}, as a test of the machinery.

\section{Proofs of the enclosure lemmas}\label{app:enclosures}

We use the notation of \S\ref{ssec:enclosures}: $M$ is the resolution, $x_n = n/M$, $K_n = [x_n, x_{n+1}]$ and $K_n^\circ$ is its interior.
A cellwise affine function $F$ has end values $a_n = F(x_n+)$ and $b_n = F(x_{n+1}-)$ on $K_n$ and vanishes outside $[0, 1)$. Its
distributional derivative is
\[
F' = \sum_n M\,\Delta a_n\, \mathbf 1_{K_n} + \sum_n J^F_n\, \delta_{x_n}, \qquad \Delta a_n = b_n - a_n, \quad J^F_n = a_n - b_{n-1},
\]
with $b_{-1} = 0$, and $J^F_M = -b_{M-1}$ the jump at $1$. We use the interpolation remainder: if $\varphi$ is continuous on $K_k$ and twice
differentiable on $K_k^\circ$, and $\ell$ is its chord on $K_k$, then for every $x \in K_k$ there is $\xi \in K_k^\circ$ with
\begin{equation}\label{eq:chord}
\varphi(x) - \ell(x) = -\tfrac12 (x - x_k)(x_{k+1} - x)\, \varphi''(\xi), \qquad 0 \le (x - x_k)(x_{k+1} - x) \le \frac{1}{4M^2}.
\end{equation}
It follows from Rolle's theorem applied twice to $t \mapsto \varphi(t) - \ell(t) - c\,(t - x_k)(t - x_{k+1})$, with $c$ chosen so that this
function vanishes at $x$.

\begin{proof}[Proof of Lemma~\ref{lem:enc-kernel}]
On $K_i$, $1/u$ is decreasing, which gives the first pair of bounds, and convex, so it lies below its chord $\ell_i$. Its second derivative
is $2/u^3 \le 2M^3/i^3$ on $K_i$, so by \eqref{eq:chord} $1/u \ge \ell_i(u) - \frac{1}{8M^2}\cdot\frac{2M^3}{i^3} = \ell_i(u) - \frac{M}{4i^3}$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:enc-conv}]
$F$ and $G$ are bounded with bounded support, so $s = F * G$ is continuous. (a) Only pairs of cells with $n + m = k - 1$ contribute to
$s(x_k)$. Put $y = x_n + \theta/M$ with $\theta \in [0, 1]$; then $x_k - y$ lies in $K_m$ at relative position $1 - \theta$, and
\[
\int_{K_n} F(y)\, G(x_k - y)\, dy = \frac1M \int_0^1 \bigl(a_n + \Delta a_n\theta\bigr)\bigl(d_m - \Delta c_m\theta\bigr)\, d\theta
= \frac{1}{6M}\bigl(a_n c_m + b_n d_m + 2a_n d_m + 2b_n c_m\bigr).
\]
(b) We have $s'' = F' * G'$. The term $M^2 \Delta a_n \Delta c_m\, \mathbf 1_{K_n} * \mathbf 1_{K_m}$ is a hat function: it is affine on
$K_{n+m}$, rising from $0$ to $M\Delta a_n\Delta c_m$, and affine on $K_{n+m+1}$, falling back to $0$. The term
$M J^F_n \Delta c_m\, \delta_{x_n} * \mathbf 1_{K_m} = M J^F_n\Delta c_m\, \mathbf 1_{K_{n+m}}$ is constant on $K_{n+m}$, and likewise
$M\Delta a_n J^G_m\,\mathbf 1_{K_{n+m}}$. The terms $J^F_n J^G_m\,\delta_{x_{n+m}}$ are carried by grid points. So $s''$ is affine on $K_k^\circ$;
at $x_k+$ the hats with $n + m = k - 1$ contribute their peaks and those with $n + m = k$ contribute $0$, and at $x_{k+1}-$ the reverse.
This gives $M X^-_k$ and $M X^+_k$. Jumps at $1$ act only on cells beyond $1$. (c) $s$ is continuous on $K_k$ and, by (b), twice
differentiable on $K_k^\circ$ with $s''$ affine there, so the extreme values of $s''$ on $K_k^\circ$ are its one-sided end values. By
\eqref{eq:chord}, $s - s_k \ge -\frac{1}{8M^2}\max(0, MX^-_k, MX^+_k)$ and $s - s_k \le \frac{1}{8M^2}\max(0, -MX^-_k, -MX^+_k)$.
For the correlation $r(x) = \int F(u)\, G(u - x)\, du$ the same computation, with $u = x_n + \theta/M$ and $u - x_k$ at relative position
$\theta$ in $K_{n-k}$, gives the stated knot values, and two integrations by parts give $r'' = -\int F'(u)\, G'(u - x)\, du$; for
$0 \le x < 1$ the jump of $F$ at $1$ meets $G$ at $1 - x \in (0, 1]$, so it is included. Finally, if $0 \le F^- \le f \le F^+$ and
$0 \le G^- \le g \le G^+$ on open cells, then $F^- * G^- \le f * g \le F^+ * G^+$ everywhere, since the integrands are ordered almost
everywhere; (c) applied to the two outer convolutions encloses $f * g$, and outward rounding of the knot values and of the slack keeps it
enclosed.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:enc-sign}]
Fix an open cell. If both end values of $F^-$ are $\ge 0$, then $F^- \ge 0$ on the cell, so $f^+ = f \ge F^-$; otherwise $f^+ \ge 0$ is
the claimed lower bound. Next, $f^+ = \max(f, 0) \le \max(F^+, 0)$, and $\max(F^+, 0)$ is convex on the cell, being the maximum of two affine
functions, so it lies below its chord. The statements for $f^- = (-f)^+$ follow from these, applied to $-F^+ \le -f \le -F^-$. Since
$f = f^+ - f^-$ with $f^\pm \ge 0$, a product or convolution of signed functions is a signed sum of four products or convolutions of
nonnegative functions, each enclosed by Lemma~\ref{lem:enc-conv} or~\ref{lem:enc-cell}; its lower bound uses the lower enclosures of
the terms with sign $+$ and the upper enclosures of the terms with sign $-$, and its upper bound the reverse.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:enc-cell}]
Fix $\tau \in [0, 1]$. (a) The map $(p, q) \mapsto pq$ is affine in each variable, so on the box $[p^-(\tau), p^+(\tau)] \times
[q^-(\tau), q^+(\tau)]$ its extreme values are taken at corners. Each corner function $r = p^{\pm} q^{\pm}$ is quadratic in $\tau$ with
$r'' = 2\Delta p^\pm \Delta q^\pm$, so by \eqref{eq:chord} (in the variable $\tau$, with cell length $1$) it lies within
$|\Delta p^\pm\Delta q^\pm|/4$ of its chord. Hence $pq \le \max_r(\ell_r + \sigma_r)$, where $\ell_r$ is the chord of $r$ and $\sigma_r$ its
slack. The right side is a maximum of affine functions of $\tau$, hence convex, hence below its own chord, which is the chord through
the end values $\max_r(r(0) + \sigma_r)$ and $\max_r(r(1) + \sigma_r)$. The lower bound is symmetric: a minimum of affine functions is
concave, so it lies above its chord. (b) If $q^- > 0$ throughout the closed cell or $q^+ < 0$ throughout it, then on the box the map $(p, q) \mapsto -p/q$ is monotone
in $p$ and in $q$, so again its extreme values are at corners. For a corner $r = -p/q$ with $p$, $q$ affine in $\tau$,
$r' = -(\Delta p\, q - p\, \Delta q)/q^2$ and $\Delta p\, q - p\,\Delta q = \Delta p\, q_0 - p_0\, \Delta q$ is constant, so
$r'' = 2\Delta q\,(\Delta p\, q_0 - p_0\,\Delta q)/q^3$. As $q$ is affine and, by the hypothesis, does not vanish on the closed cell, $|q| \ge \min(|q_0|, |q_1|)$ there, which
gives the stated bound, and the argument of (a) applies with the slack $\max|r''|/8$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:enc-adjoint}]
(a) By induction downwards from $j = m^*$: the coupling terms $C_{j,i}[h_{j+i}]$ with $i \ge 1$ involve only levels already enclosed, and
they are built from convolutions, correlations, cell products and block bounds of enclosed functions (Lemmas~\ref{lem:enc-kernel}
to~\ref{lem:enc-cell} and~\ref{lem:enc-blocks}). So the numerator of $h_j = -(A_j\cdot c + \sum_{i \ge 1} C_{j,i}[h_{j+i}])/B_j$ is
enclosed on every cell, and Lemma~\ref{lem:enc-cell}(b) encloses the quotient, because the enclosure of $B_j$ excludes zero on the
closed cell. (b) Write
$\langle u, v\rangle = \int u v$ over the forcing range and let $C^*_{j,i}$ be the transpose of $C_{j,i}$, so that
$\langle \lambda, C_{j,i}[g]\rangle = \langle C^*_{j,i}[\lambda], g\rangle$ (Fubini; all functions are bounded with bounded support).
The recursion says $B_m\lambda_m + \sum_{j < m} C^*_{j,m-j}[\lambda_j] = \kappa_m$ for every $m$, and the forcing says
$B_j h_j + \sum_{i \ge 1} C_{j,i}[h_{j+i}] = -A_j\cdot c$ for every $j$. Hence
\begin{align*}
\sum_m \langle \kappa_m, h_m\rangle &= \sum_m \langle B_m\lambda_m, h_m\rangle + \sum_{j < m} \langle C^*_{j,m-j}[\lambda_j], h_m\rangle
= \sum_j \Bigl\langle \lambda_j,\ B_j h_j + \sum_{i \ge 1} C_{j,i}[h_{j+i}]\Bigr\rangle\\
&= -\sum_j \langle \lambda_j, A_j\cdot c\rangle .
\end{align*}
The recursion runs upwards from $m = 1$, and each step is enclosed as in (a), with the enclosure of $B_m$ excluding zero on every
closed cell; so the exact $\lambda_m$
are enclosed, and then so is the right side. The left side is also enclosed directly from the enclosures of $h_m$. Both enclosures
contain the exact value, so their intersection does.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:enc-blocks}]
(a) For $\tau_0 \le \tau \le \tau_1$, $\mathbf 1_{[1/2 - \tau_0, 1/2)} \le \mathbf 1_{[1/2 - \tau, 1/2)} \le \mathbf 1_{[1/2 - \tau_1, 1/2)}$,
and integrating against a nonnegative factor preserves the order. (b) The difference $X_\tau(x) - X_{\tau_0}(x)$ is the integral of
$r(1/2 - t)\, g(x - 1/2 + t)$ over $t \in [\tau_0, \tau]$, and $r \ge 0$; replacing $g$ by its minimum and its maximum over the arguments that
occur gives the bounds. When the correction is integrated against a signed function $H$, the bounds are applied separately to the
integrals against $H^+$ and $H^-$ (Lemma~\ref{lem:enc-sign}), since $g$ depends on the integration variables. (c) is immediate.
Under the additional hypotheses stated in the lemma, bounded integrated
density proves the rate in (a), and the Lipschitz range bound proves it in
(c). In (b), bounded $r$ gives $\rho(\tau)=O(\tau_1-\tau_0)$ and the
Lipschitz bound gives variation $O(\tau_1-\tau_0+1/M)$ on the window.
Multiplying proves the stated additional block loss. These rate arguments
are not used on windows crossing a jump.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:enc-pos}]
(a) On the cell, $a\,\Phi(a) \ge a\,L(a) =: q(a)$, as $a > 0$, and $q$ is quadratic with $q'' = 2M(L_1 - L_0)$. If $L_1 \le L_0$, $q$ is concave
and its minimum is at an end of the cell. Otherwise \eqref{eq:chord} gives $q \ge \ell - \frac{1}{8M^2}\cdot 2M(L_1 - L_0)$, and the chord $\ell$
of $q$ is at least the smaller of its end values $x_n L_0$ and $x_{n+1}L_1$. (b) For fixed $a$, minimising over $t$ and over the interval for $f_g$
uses its four corners. Replacing $f_c$ by $L_c$ gives the stated minimum
of affine functions, hence a concave function above its end chord.
(c) Pass to the limit from within a cell. The assertion about the assigned
point value then follows from the stated convention; it does not follow
without that convention. The remaining collapsed strata are checked
directly from the class constants and the support of the forced terms.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:enc-binary64}]
(a) Round to nearest returns a binary64 number $y$ with $|y - z| \le \frac12 \mathrm{ulp}$ for the exact result $z$, where the unit in the
last place is that of the binade in which the rounding takes place, unless the operation overflows. So $z$ lies between the neighbours of
$y$ below and above. For (b), expand each computed term and each addition along its path to the
final sum as multiplication by factors $1+\delta$, with $|\delta|\le u$.
A path has at most $k-1+r$ factors, and the standard product bound \cite[Lemma~3.1]{Higham} gives
$|\prod(1+\delta)-1|\le\gamma_{k-1+r}$ when $(k-1+r)u<1$.
Taking absolute values and summing proves the claim. For additions of
binary64 inputs an exact subnormal result is representable, so such an
addition is exact; the relative-error hypothesis holds for products and
quotients with normal results. Source-specific removal of true-zero terms in the raw nonnegative accumulators is described after
the lemma. Individually widened operations instead use part (a), including for subnormal results. (c) Write $x = k\,2^e$ with integers $|k| < 2^{53}$ and $e \ge -1074$. Then
$x\,2^S = k\,2^{e + S}$ with $e + S \ge -1074$ and $|x\,2^S| < 2^{52}$, so it is a binary64 number and the multiplication is exact. The
integers $\lfloor x2^S\rfloor$ and $\lceil x2^S\rceil$ have absolute value at most $2^{52}$, so they are exactly representable, and they
bound $x2^S$ below and above. Convolutions of such integer images are exact integer polynomial products.
\end{proof}


\end{document}